\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,microtype}
\usepackage[a4paper,margin=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,68,117}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=5pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}

\newcommand{\cN}{\mathcal N}

\newcommand{\cT}{\mathcal T}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\id}{\mathrm{Id}}

\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\ol}[1]{\overline{#1}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Rea}{Re}

\DeclareMathOperator{\Lip}{Lip}
\newcommand{\coeff}{\mathfrak c}
\newcommand{\un}{\mathsf U}
\newcommand{\rot}{\mathsf S}
\newcommand{\op}{\mathrm{op}}
\newcommand{\free}{\mathrm f}

\newcommand{\old}{\mathrm o}

\newcommand{\wt}{\widetilde}
\newcommand{\wh}{\widehat}

\newcommand{\Vnorm}{\mathsf Y}

\newcommand{\vphi}{\varphi}

\title[Ill-posedness in $L^2$ for the cubic NLS on the square torus]%
{Ill-posedness in $L^2$ for the defocusing cubic\\
nonlinear Schr\"odinger equation on the square torus}
\author{Xi Chen}
\address{Department of Mathematics and Computer Science, University of Basel}
\email{xi01.chen@unibas.ch}
\date{}
\hypersetup{pdftitle={Ill-posedness in L2 for the defocusing cubic nonlinear Schrödinger equation on the square torus},pdfauthor={Xi Chen}}

\begin{document}
\raggedbottom
\begin{abstract}
We construct arbitrarily small data in $L^2$ on the square two-torus
at which the smooth defocusing cubic Schr\"odinger flow has no
continuous extension on any positive time interval. Two sequences
of smooth data converge strongly to the same datum. Their solutions
stay a positive distance apart at each of a sequence of fixed times
decreasing to zero. Along a common subsequence they converge in
$C_tL^2_x\cap L^4_{t,x}$ on every compact time interval to distinct
global mass-conserving distributional solutions. For a second datum we find
two subsequences of dyadic resolutions that yield the same pair
of distinct limits for heat smoothing, Fourier disk truncation
and Fourier square truncation. At each observation time the set of limit
values has the cardinality of the continuum. The construction
transmits a perturbation between unstable angular modes of the
continuous resonant equation. We compare one frequency scale at a
time with the Schr\"odinger flow by introducing independent circle
variables.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

We consider the defocusing cubic nonlinear Schr\"odinger equation
\begin{equation}\label{NLS}
  i\partial_t u+\Delta u=|u|^2u,\qquad
  (t,x)\in\R\times\T^2,\qquad \T=\R/(2\pi\Z).
\end{equation}
We use normalized Haar measure on tori and write $\|\cdot\|_2$
for the $L^2$ norm on $\T^2$. Let $\Phi_t(f)$ denote the solution
with smooth initial value $f$. Since $\|\Phi_t(f)\|_2=\|f\|_2$, the flow is continuous at zero in
$L^2$, uniformly in time. We ask whether, for a fixed small
$f\in L^2(\T^2)$, smooth approximations to $f$ determine the
solution even for a short time. We will construct an $f$ for which
the answer is negative. The ambiguity can be seen by observing a
single scalar component of the solution at a time fixed before
passing to the limit.

The Euclidean scaling $u(t,x)\mapsto r u(r^2t,rx)$ preserves
the $L^2$ norm in two dimensions. On $\R^2$, Dodson \cite{Dod}
proved global well-posedness and scattering for all $L^2$ data.
On the square torus Bourgain \cite{Bour} proved local well-posedness
in $H^s$ for $s>0$. Global results below the energy space include
the ranges $s>2/3$ of De Silva, Pavlovi\'c, Staffilani and Tzirakis
\cite{DPST} and $s>3/5$ of Schippa \cite{Sch}. Herr and Kwak proved
global well-posedness for every $s>0$, first for data small in
$L^2$ \cite[Theorem~1.4]{HK1} and then for arbitrary data in the
defocusing case \cite[Theorem~1.1]{HK2}.

At $s=0$, Kishimoto \cite{K1} showed that the first nonlinear
iterate precludes a $C^3$ extension at zero. The corresponding
obstruction for the mass-critical quintic equation on the circle
is to $C^5$ regularity. Herr and Kwak
\cite[Corollary~1.6 and Proposition~8.3]{HK2} proved failure of
uniform continuity on every $L^2$ neighborhood of zero. For
arbitrarily small $\epsilon>0$ they constructed smooth data $g_n$ with
$\|g_n\|_2\to\epsilon$ and numbers $\delta_n,s_n\to0$ such that
\[
 \|\Phi_{s_n}((1+\delta_n)g_n)-\Phi_{s_n}(g_n)\|_2\to2\epsilon .
\]
To test continuity at an individual datum one needs both
approximations to converge strongly to that datum.

The distinction matters even for dispersive equations with a
global flow. On the line, Christ, Colliander and Tao \cite{CCT1}
proved failure of uniform continuity for the defocusing cubic
Schr\"odinger equation in $H^s$ for $s<0$ and for the real
defocusing modified KdV equation in $H^s$ for $-1/4<s<1/4$.
Harrop-Griffiths, Killip and Vi\c{s}an \cite{HKV} proved that for
both equations the Schwartz flow extends to a jointly continuous
global flow in $H^s(\R)$ for $s>-1/2$. For \eqref{NLS} we will
obtain discontinuity at a common strong limit, already for the
map taking data to the solution at a single time.

\subsection{Main results}
With Fourier characters $e^{ik\cdot x}$, $k\in\Z^2$, we have
$\|v\|_2=\|\wh v\|_{\ell^2}$. For $\sigma\ge0$ let
$\mathcal L^\sigma$ be the space of $v\in L^2(\T^2)$ for which
\[
  \|v\|_{\mathcal L^\sigma}
  =\left(\sum_{k\in\Z^2}\big(\log(2+|k|)\big)^{2\sigma}
                       |\wh v(k)|^2\right)^{1/2}<\infty .
\]
In particular $\mathcal L^0=L^2$. Write
\[
  \mathcal X^\sigma_{\rm loc}
   = C_{\rm loc}(\R,\mathcal L^\sigma)
                    \cap L^4_{\rm loc}(\R\times\T^2)
\]
with strong convergence in both norms on $[-A,A]$ for every
$A>0$. A global solution below satisfies \eqref{NLS} in
distributions, with the ordinary cubic in $L^{4/3}_{\rm loc}$.
Conservation of mass means $\|u(t)\|_2^2=\|u(0)\|_2^2$ for all
$t\in\R$.

For $0\le\sigma<1/2$ fix $\beta>1/2$ so large that
$\sigma<\beta/(1+2\beta)$. In each construction we choose
$0<\rho<1$, a positive integer $j_0$ and times $t_j$ satisfying
\begin{equation}\label{scales-intro}
 a_j=\rho^{\beta j},\qquad
 t_j\asymp_{\rho,\beta} j\rho^j,\qquad t_j\downarrow0
 \qquad (j\ge j_0).
\end{equation}
Here $a_j$ measures the size of a Fourier block. Formula
\eqref{detected} will specify the observation times. The choices
can differ between the two data constructed below.

\begin{theorem}\label{thm:main}
Let $0\le\sigma<1/2$ and $\eps>0$. There are
$f\in\mathcal L^\sigma$ with $0<\|f\|_2<\eps$ and
$\|f\|_{\mathcal L^\sigma}<\eps$, smooth data $f_n,\wt f_n$
converging to $f$ in $\mathcal L^\sigma$, and parameters as in
\eqref{scales-intro} such that, for a constant $c>0$,
\[
 \|\Phi_{t_j}(f_n)-\Phi_{t_j}(\wt f_n)\|_2\ge c a_j
              \qquad(n\ge j\ge j_0).
\]
In particular the smooth flow has no extension continuous at $f$
from $L^2$ to $C([0,T'],L^2)$ for any $T'>0$.

Along a common subsequence the solutions converge in
$\mathcal X^\sigma_{\rm loc}$ to two global mass-conserving
solutions $u,\wt u$ with initial value $f$. They satisfy
$\|u(t_j)-\wt u(t_j)\|_2\ge c a_j$ for every $j\ge j_0$.
For each fixed $j\ge j_0$, as the smooth approximations to $f$
in $\mathcal L^\sigma$ vary, the set of values at $t_j$ of such
global limits has the cardinality of the continuum.
\end{theorem}

Taking $\sigma=0$ rules out local Hadamard well-posedness in
$L^2$ for any notion of solution agreeing with the smooth flow
and requiring continuous dependence in $C_tL^2_x$. The same
argument applies in $\mathcal L^\sigma$ throughout the indicated
range since this space embeds continuously in $L^2$. The datum
can depend on $\sigma$. For the example in the proof, the exact
logarithmic regularity is computed in
Remark~\ref{rem:regularity}.

We can obtain different limits for this same $f$ by varying
just the time of heat smoothing in two unequal spatial directions.
Here and below we write $(x,y)$ for the two coordinates when
they need to be distinguished. All regularizations act only on
the initial value. The evolution is always \eqref{NLS}.

\begin{corollary}\label{cor:heat}
Let $f$ be the datum constructed in the proof of
Theorem~\ref{thm:main}. Put
\[
 M_\delta f=e^{\delta(2\partial_x^2+\partial_y^2)}f,\qquad\delta>0.
\]
For every $0\le\sigma<\beta/(1+2\beta)$ there are two sequences
of positive $\delta$ tending to zero along which
$\Phi_t(M_\delta f)$ converges in $\mathcal X^\sigma_{\rm loc}$
to global mass-conserving solutions $u^+,u^-$ with initial
value $f$ satisfying
\[
 \|u^+(t_j)-u^-(t_j)\|_2\ge c a_j\qquad(j\ge j_0)
\]
for some $c>0$. At each fixed $t_j$ the set of values of global
limits obtained from this family has the cardinality of the
continuum.
\end{corollary}

The datum $f$ has a symmetry preserved by isotropic heat smoothing.
To include this regularization we construct a second datum $f_*$.
Let $\la y\ra=(1+|y|^2)^{1/2}$ for a real vector $y$.
Let $m_0:\R^2\to\C$ satisfy
\begin{equation}\label{filters}
 |m_0(y)-1|\le C|y|,\qquad
 |m_0(y)|\le C_A\la y\ra^{-A}\quad\text{for each }A>0 .
\end{equation}
No continuity away from zero is required. For $L>0$ let $M_L$ be
the Fourier multiplier with symbol $m_0(k/L)$. The examples
$m_0(y)=e^{-|y|^2}$, $\ind_{|y|\le1}$ and
$\ind_{\max(|y_1|,|y_2|)\le1}$ give the usual heat regularization
$e^{L^{-2}\Delta}$ and the sharp disk and square projections.
We use the subscript $\delta$ for the anisotropic heat time
and $L$ for the resolution of a filter. The constants in \eqref{filters} may depend
on $m_0$. We call a subsequential limit common to the filters
if convergence to it holds along the very same indices for every
$m_0$ satisfying \eqref{filters}.

\begin{theorem}\label{thm:standard}
Let $0\le\sigma<1/2$ and $\eps>0$. There are a nonzero
$f_*\in\mathcal L^\sigma$ with $\|f_*\|_{\mathcal L^\sigma}<\eps$,
strictly increasing dyadic resolutions $L_n\to\infty$ and
parameters as in \eqref{scales-intro} with the following properties.
For each filter \eqref{filters}, $M_{L_n}f_*\to f_*$ in
$\mathcal L^\sigma$. The solutions $\Phi_t(M_{L_n}f_*)$ have two
common subsequential limits $u^+,u^-$ in
$\mathcal X^\sigma_{\rm loc}$ satisfying
\[
 \|u^+(t_j)-u^-(t_j)\|_2\ge c a_j\qquad(j\ge j_0)
\]
for some $c>0$. All such limits are global mass-conserving
solutions with initial value $f_*$.

There is a family of common subsequential limits of the
cardinality of the continuum such that any two of its members
differ at $t_j$ for all sufficiently large $j$, depending on
the pair. For every fixed $j\ge j_0$, the set of values at $t_j$
of all common subsequential limits also has the cardinality
of the continuum.
\end{theorem}

\subsection{Approximation and uniqueness at low regularity}

For $s<0$, nearby smooth data can have very different masses.
This feature enters even a test against one Fourier mode. For the
cubic equation on $\R^2$, Christ, Colliander and Tao \cite{CCT2}
constructed pairs arbitrarily close in a small $H^s$ ball whose
solutions are separated in $H^s$ at a prescribed positive time.
On the circle they proved discontinuity at a fixed datum in
$H^s$, detected in the zero Fourier coefficient in arbitrarily
short time \cite{CCT3}. Molinet \cite{Mol} identified the role
of the mass in the latter geometry. When the data converge weakly
in $L^2(\T)$ and their masses converge, a phase determined by the
mass defect multiplies the solution of the limiting datum in the
weak limit. For the sequences in Theorem~\ref{thm:main} the
masses converge to the mass of $f$. The separation persists after
removing the mass phase.

A stronger amplification is possible for data tending to zero
in negative Sobolev spaces. Oh and Wang \cite{OW1} proved norm
inflation for the cubic equation on the circle for $s\le-1/2$.
For \eqref{NLS}, Carles and Kappeler \cite{CK} constructed smooth
data tending to zero in $H^s$, $s<0$, whose solutions at times
tending to zero diverge in every $H^r$, $r\in\R$. Kishimoto's
norm inflation theorem \cite{K2} also covers the cubic equation
on $\R\times\T$ for every $s<0$. At the mass exponent, conservation
forces any separation between two approximations of zero to
vanish. We will use a nonzero datum and measure how the dynamics
redistributes a small part of its mass.

For uniqueness the interpretation of the cubic matters. On the
circle Bourgain \cite{Bour} constructed a local $L^2$ flow.
By iterating normal forms, Guo, Kwon and Oh \cite{GKO} obtained
unconditional uniqueness in $C_tH^s$ for $s\ge1/6$. Oh and Wang
\cite{OW2} obtained it in the Fourier--Lebesgue spaces with
coefficients in $\ell^p$ for $1\le p\le3/2$. For \eqref{NLS},
Kishimoto \cite{K3} proved unconditional local well-posedness
in $H^s$ for $s>2/5$. At negative regularity on the circle,
Christ \cite{Christ} constructed a nonzero solution with zero
initial value in $C_tH^s$, $s<0$, for the equation with twice
the spatial mean of $|u|^2$ subtracted from $|u|^2$. In that
construction the nonlinearity is defined in an extended sense
by Fourier regularization. In our construction the cubics of
the smooth solutions converge strongly in $L^{4/3}$ on bounded
time intervals. This gives the distributional equation and the
Duhamel identity for each limit.

\subsection{Time scales and resonant interactions}

The two-dimensional $L^4$ estimate underlies both the instability
and the control of the errors. For frequencies in a square of
side $N$, Bourgain's estimate \cite{Bour} on a unit time interval
has a loss of at most $C_\epsilon N^\epsilon$ for every
$\epsilon>0$. The decoupling theorem of Bourgain and Demeter
\cite{BD} gives the same bound on rectangular tori with comparable
side lengths. For $p>4$, Killip and Vi\c{s}an \cite{KV} proved
the scale-invariant $L^p_{t,x}$ bound with factor $N^{1-4/p}$.
On generic rectangular two-tori, Deng, Germain and Guth \cite{DGG}
obtained this bound up to $N^\epsilon$ for $p>6$ on intervals
of length up to $N^2$. For two waves of frequencies
$N_1\ge N_2\gg1$ on a rectangular two-torus dilated by
$\lambda\ge1$, Fan, Staffilani, Wang and Wilson \cite{FSWW}
obtained the bilinear $L^2_{t,x}$ factor
$N_2^\epsilon(\lambda^{-1}+N_2/N_1)^{1/2}$ with a smooth unit
time cutoff and Lebesgue measure. On the fixed square torus
one must account for interactions that persist at arbitrarily
large frequency ratios.

At $p=4$ on $\T^2$, Herr and Kwak
\cite[Theorems~1.1 and 1.2]{HK1} obtained the sharp loss
$(\log N)^{1/4}$ for $N\ge2$ and removed it on intervals of
length comparable to $1/\log N$. The short-time estimate depends
only on the number of frequencies. It applies equally well after
a block has been placed on a very sparse lattice. We transfer
it to coefficients of bounded quadratic variation and use it
to compare two evolutions. Related spaces adapted to the linear
group enter the critical theory of the quintic Schr\"odinger
equation on $\T^3$. Herr, Tataru and Tzvetkov \cite{HTT} proved
local well-posedness in $H^1$ and global well-posedness for
small $H^1$ data. Ionescu and Pausader \cite{IP} obtained the
global result for all $H^1$ data in the defocusing case.

A cubic resonance on $\Z^2$ is a rectangle, possibly degenerate.
For $s>1$, Colliander, Keel, Staffilani, Takaoka and Tao
\cite{CKSTT} used families of rectangles to produce solutions of
\eqref{NLS} passing from arbitrarily small to arbitrarily large
$H^s$ norm. Guardia and Kaloshin \cite{GK} obtained a growth
factor $K$ in time bounded by a power of $K$. For $0<s<1$,
Hani \cite{Hani} obtained arbitrarily large $H^s$ norms starting
arbitrarily close to a plane wave. In these results one chooses
the data for a specified amount of growth. On $\R\times\T^2$,
Hani, Pausader, Tzvetkov and Visciglia \cite{HPTV} used modified
scattering to obtain a single solution with unbounded $H^s$
norm along a sequence of times tending to infinity, for each
integer $s\ge30$. On the square torus, for each $1<s<\infty$ the
author constructed a solution of \eqref{NLS} with initial data in
$H^s$ such that $\|u(t)\|_{H^s}\to\infty$ as $t\to+\infty$
\cite[Theorem~1.1]{Chen1}. A single smooth solution with this
property for every $s>1$ was constructed in
\cite[Theorem~1.1]{Chen2}. Here the rectangles will transmit a change in
phase from a very high frequency to a lower one. The transfer
must occur in bounded time, uniformly in how far out the first
perturbation is placed.

Within a single block we need the collective effect of all
rectangles. Faou, Germain and Hani \cite{FGH} derived the continuous
resonant equation from the cubic NLS. For smooth decaying profiles
they proved convergence of the normalized lattice sum with error
of order $1/\log N$. In the weakly nonlinear large-box regime,
Buckmaster, Germain, Hani and Shatah \cite{BGHS} included a
correction of this order in the two-dimensional effective equation.
Germain, Hani and Thomann \cite{GHT} computed the Hermite selection
rules for the continuous equation and found linear instability
of the angular mode of degree two in the Bargmann--Fock subspace.
We use this mode, retaining control in the full space of profiles.

On the Bargmann--Fock subspace the equation reduces, up to a
constant, to the cubic lowest Landau level equation. G\'erard,
Germain and Thomann \cite{GGT} proved global existence there and
a bound of order $(1+|t|)^{(k-1)/2}$ for the weighted norm
$\|\la z\ra^k u(t)\|_2$ when it is finite initially and
$k\ge1$ is an integer. Another projected cubic, the Szeg\H{o}
equation on the circle, illustrates the distinction between
dynamics on special invariant sets and dynamics for general
data. G\'erard and Grellier found a Hankel Lax pair \cite{GG1}
and proved quasiperiodicity on the invariant manifolds of
rational functions \cite{GG2}. In the Hardy subspace of
$H^{1/2}$ they proved almost periodicity in time, together with
superpolynomial growth along a sequence of times in every
$H^s$, $s>1/2$, for a dense $G_\delta$ of smooth Hardy data
\cite{GG3}. In our problem the projected equation supplies
one orbit. The lattice approximation and the interactions
with other blocks perturb this orbit in directions outside the
invariant subspace.

\subsection{Strategy of the proof}

Consider a square array of Fourier coefficients of size $a/N$,
given by sampling a rapidly decaying function at spacing $1/N$.
Its $\ell^2$ norm is of order $a$. The lattice sum over internal
resonances has a logarithmic factor. Relative to the size of a
coefficient, the leading term evolves at rate
\[
 \lambda=\frac{\pi}{\zeta(2)}a^2\log N ,
\]
where $\zeta$ is the Riemann zeta function. By taking $N$ large
we can make $\lambda$ large while $a$ is small. We take
$\lambda_j=\rho^{-j}$ and $a_j=\lambda_j^{-\beta}$. Then
$a_j(\log N_j)^{1/4}$ and $a_j(\log N_j)^\sigma$ are summable
precisely under the two strict inequalities on $\beta$ used
above. These are the costs of the block in space-time and in
the initial norm, respectively.

The difficulty is to make a change in the last block of a finite
sum detectable at a fixed earlier block, no matter how many blocks
separate them. We start each block near the rotating wave with
profile proportional to $(x+iy)^2 e^{-(x^2+y^2)/2}$ in the
continuous resonant equation. In the rotating frame its growing
subspace has real dimension two. The signed quarter turn
$F(x,y)\mapsto-F(-y,x)$ fixes the profile and acts by minus the
identity on that subspace. The value of a symmetry-preserving error at the profile has
zero projection onto the growing subspace, even when its size
exceeds that of the initial perturbation. Away from
the profile the Lipschitz bound on the error becomes important.

To link consecutive blocks, put their one-dimensional frequencies
on different grids and use both mixed grids for two products
of Gaussians with opposite signs. The four corners of an
axis-parallel rectangle can now belong to the two main blocks
and the two links. In the equation for the slower block this
gives a forcing proportional to the conjugate of the Gaussian
coefficient in the faster one. Its growing part depends on an
integral over an entire unstable orbit, including the oscillations
from the two rotating frames. In Section~\ref{sec:cr} we show
that this integral is a bilateral Laplace transform of a nonzero
function. Hence we can choose a single sufficiently small ratio
$\rho$ of consecutive rates for which the integral is nonzero.
Time translation on the orbit then gives a contraction by $\rho$
in the logarithm of the modulus of the transmitted coefficient.

To justify this description for the original equation, we
separate one grid at a time. In Sections~\ref{sec:atoms}
and \ref{sec:reduce} we replace its labels in each coordinate
by independent circle variables, retaining all internal lattice
resonances of the main block. The lower frequencies still evolve
with their Schr\"odinger phases. The higher frequencies already
separated give a prescribed matrix path. The error estimate
uses only the size of this path and is uniform in its temporal
oscillations. This permits us to descend through arbitrarily
many levels. In Section~\ref{sec:ext} we extend the new discrete
block and its rows and columns to continuous variables. We can
then estimate separately the part of the error which preserves
the symmetry and the part which directly forces the growing
modes.

Section~\ref{sec:chain} compares each profile with a translate
and rotation of the unstable orbit. We only need this comparison
in a bounded window of rescaled time. Before the window a
weighted estimate controls the Gaussian coefficient, and after
it conservation of mass suffices for the tail of the integral.
A test against a fixed Fourier array survives the return to the
ordinary lattice and distinguishes a solution from its signed
quarter turn. To pass to global limits we prove compactness in
Section~\ref{sec:limits}. The summable bounds control the tail
on an initial interval. On each interval already reached,
compactness in space-time improves the estimates needed to
restart the comparison. We can then discard finitely many
auxiliary levels in the next step while keeping all terms of
the original data.

Finally, in Section~\ref{sec:heat} we compute the growing
component produced by anisotropic heat smoothing. Varying the
smoothing time varies the size of the detected coefficient.
For the filters of Theorem~\ref{thm:standard}, we place an
additional block beyond each main block to cancel its initial
growing component to leading order. A resolution between the
two leaves the last perturbation uncanceled. To specify the
phases in advance in a single series, we strengthen the
comparison with the orbit to give summable errors in the phase.
The phase map at each observation time has degree $1$ or $-1$.
We use this to realize all directions at a fixed time, and the
summability to distinguish pairs of limits at all sufficiently
large indices. Every filter recovers the same partial sums
with an error small enough for the comparison on every compact
time interval.

\subsection{Notation}
We write $A\lesssim B$ for $A\le C B$ with a constant independent
of the number of levels and of their frequencies under the stated
parameter choices. We use $A\asymp B$ when both inequalities
hold. Subscripts indicate additional dependence. We write $\log$ for the natural logarithm.

\section{The unstable mode and the lattice resonance sum}\label{sec:cr}

The quantity we shall pass from one frequency scale to the next is a
complex Gaussian coefficient. Its phase changes both under the
linearized flow and under the rotation that makes the background wave
stationary. We compute both changes in the same normalization. We also
need the linearization on the whole space, since sampling and the
interaction with other scales need not preserve the Bargmann--Fock
subspace. For the Hermite decomposition and the instability within
that subspace, see Germain, Hani and Thomann \cite{GHT}.

\subsection{The continuous resonant equation}
Our inner products are linear in the first argument. On $\R^2$ we use
Lebesgue measure. For $s$ a nonnegative integer, let $\cH^s$ be the
space of functions with finite norm
\[
 \norm{f}_{s}=\sum_{|\alpha|+|\beta|\le s}\norm{x^\alpha\partial^\beta f}_{L^2}.
\]
Here $\alpha,\beta$ are multi-indices and the derivatives are
distributional. We use the same convention on $\R$ and for
Hilbert space valued functions. For functions on Euclidean space
we write $L^2$ explicitly to distinguish its norm from $\|\cdot\|_2$
on $\cH^2$.

Put $e_\theta=(\cos\theta,\sin\theta)$ and
$e_\theta^\perp=e_{\theta+\pi/2}$. With $p=a e_\theta$ and
$q=b e_\theta^\perp$, define
\begin{equation}\label{cr-def}
 \cR(f,g,h)(x)=\int_0^{2\pi}\int_{\R^2}
 f(x+p)\ol{g(x+p+q)}h(x+q)\dd a\dd b\,\frac{d\theta}{2\pi}.
\end{equation}
Write $\cR(f)=\cR(f,f,f)$. Interchanging the two sides of the rectangle
in \eqref{cr-def} interchanges the outside arguments. For fixed $\theta$
regard $f$ as the kernel $f(r e_\theta+s e_\theta^\perp)$ of a
Hilbert--Schmidt operator $K_f$ on $L^2(\R)$, with row variable $r$.
At $x=r e_\theta+s e_\theta^\perp$ the inner integral equals
\[
 \int_{\R^2} h(r,s')\ol{g(r',s')}f(r',s)\dd r'\dd s'
   =(K_hK_g^*K_f)(r,s)
\]
in these coordinates. The operator norm of each factor is bounded by
its Hilbert--Schmidt norm. Using this bound first for $|f|,|g|,|h|$ shows that the integral
is absolutely convergent almost everywhere for $L^2$ inputs.
For the operator itself we obtain
$\|\cR(f,g,h)\|_{L^2}\le\|f\|_{L^2}\|g\|_{L^2}\|h\|_{L^2}$, and
$\la\cR(f),f\ra$ is the average of
$\tr((K_f^*K_f)^2)$, hence real.

Translations commute with the trilinear operation when applied to
all three inputs. Differentiation therefore gives the Leibniz rule.
For multiplication by a coordinate, the corresponding signs are
$+,-,+$ by $x=(x+p)-(x+p+q)+(x+q)$. Applying these two rules gives
\begin{equation}\label{cr-harm}
 \norm{\cR(f)}_s\le C_s\norm{f}_{L^2}^2\norm{f}_s .
\end{equation}
Here are details of the interpolation in this estimate. The oscillator
$H=-\Delta+|x|^2$ gives the equivalent norm
$\|(1+H)^{s/2} f\|_{L^2}$. Indeed, writing
$a_i^*=(x_i-\partial_i)/\sqrt2$ and $a_i=(x_i+\partial_i)/\sqrt2$,
we can expand every product of at most $s$ coordinates and derivatives
into words in the $a_i,a_i^*$. On a tensor Hermite function of level
$n=n_1+n_2$, each word gives either zero or a fixed shift of the
indices with coefficient bounded by $C_s(1+n)^{s/2}$. Distinct
nonzero images under the same word are orthogonal. Conversely the
squared norms of $(a_i^*)^s$ on that function are
$\prod_{r=1}^s(n_i+r)$. Summing over $i=1,2$ and including the
identity controls $(1+n)^s$. Commuting derivatives past coordinates
puts these words in the order used in the norm. This proves both
bounds on finite Hermite sums. They extend to Schwartz functions
by rapid decay of their Hermite coefficients, obtained by testing
$H^k f$ for every $k$. Multiplication by smooth cutoffs tending
to one on expanding balls, followed by mollification, approximates
any $f$ in the defining norm of $\cH^s$. On the oscillator side
one has density by finite spectral truncation. This proves the
equivalence on the full spaces.
For $s>0$, H\"older's inequality on the Hermite coefficients gives
\[
 \|f\|_r\lesssim_s\|f\|_{L^2}^{1-r/s}\|f\|_s^{r/s},
 \qquad 0\le r\le s,\quad r\in\Z.
\]
The three orders produced by the product rules sum to at most $s$.
Multiplying the three bounds and using $\|f\|_{L^2}\le\|f\|_s$
proves \eqref{cr-harm}. The case $s=0$ is the kernel estimate.
The same expansion with distinct inputs gives local Lipschitz
continuity of the cubic. Picard iteration for $if'=\cR(f)$, the
reality of $\la\cR(f),f\ra$ and Gronwall's inequality in
\eqref{cr-harm} now give global solutions in every $\cH^s$ for
initial values in that space.

\subsection{Matrix elements}
For $z=x_1+i x_2$ and integers $k\ge0$ put
\[
 \vphi_k(x)=\frac{z^k}{\sqrt{\pi k!}}e^{-|x|^2/2},\qquad
 Q=\vphi_2,\qquad G=\vphi_0=g\otimes g,\qquad
 g(r)=\pi^{-1/4}e^{-r^2/2}.
\]
The circular Hermite basis $\Phi_{p,q}$, $p,q\ge0$, is obtained by
applying $(a_1^*+i a_2^*)/\sqrt2$ and $(a_1^*-i a_2^*)/\sqrt2$
to $G$, respectively $p$ and $q$ times, and dividing by $\sqrt{p!q!}$.
This unitary change of the two raising operators preserves their
commutation relations with the adjoint lowering operators. On each
level it gives an orthonormal basis, with oscillator level $p+q$,
angular frequency $p-q$ and $\Phi_{p,0}=\vphi_p$.

Both indices of a nonzero output coefficient of $\cR$ are obtained
by adding the corresponding input indices with signs $+,-,+$.
Indeed rotations give this assertion for the angular frequency.
For the oscillator level, $e^{-itH}$ acts in any rotated coordinates
on a kernel $F$ by $F\mapsto U F U^{\mathsf T}$, where
$U=e^{-it(-\partial_r^2+r^2)}$. In the product of the three transformed
kernels the middle adjoint cancels the two internal unitary factors,
since $U^{\mathsf T}\ol U=U^*U=\id$. This gives equivariance under
$e^{-itH}$. The eigenvalues $2(p+q)+2$ give the asserted relation
for $p+q$, and the two relations together determine $p$ and $q$.

In particular the Bargmann--Fock subspace, the closed span in
$L^2$ of the functions with $q=0$, is invariant. If $a,b,c,d$ are
nonnegative integers with $a+c=b+d$, then
\begin{equation}\label{cr-coef}
 \la\cR(\vphi_a,\vphi_b,\vphi_c),\vphi_d\ra
 =\frac{(a+c)!}{2^{a+c}\sqrt{a!b!c!d!}} .
\end{equation}
For this computation the angular factors cancel by the index
relation, so we can take $\theta=0$. The arguments of the four
factors, in order, are $X+i y,X+iY,x+iY,x+i y$. The product of the
normalized Gaussians gives independent centered real Gaussian
variables $X,Y,x,y$ of variance $1/2$. After conjugating the second
and fourth arguments their exponential generating function is
\[
 \exp\!\left(\frac{(u+v)^2-(u-r)^2+(w+r)^2-(w-v)^2}{4}\right)
   =\exp\!\left(\frac{(u+w)(v+r)}2\right).
\]
Taking the coefficient of $u^av^bw^cr^d$ and multiplying by
$\sqrt{a!b!c!d!}$ yields \eqref{cr-coef}.

\subsection{Linearization in the rotating frame}
The constants governing the rotation and the growth are
\begin{equation}\label{cr-params}
 \omega=\frac38,\qquad \gamma=\frac{\sqrt{47}}{64},\qquad
 \nu=\frac1{64},\qquad \kappa=\gamma-i\nu .
\end{equation}
In fact \eqref{cr-coef} gives $\cR(Q)=\omega Q$. Setting
$v=e^{i\omega\tau}f=Q+w$ for a solution $f$ of the resonant
equation gives
\begin{equation}\label{cr-linear}
 w'=Lw+\cN(w),\qquad
 Lw=-i(2\cR(w,Q,Q)-\omega w+\cR(Q,w,Q)).
\end{equation}
Here $\cN$ is $-i$ times the sum of the terms in $\cR(Q+w)$
containing at least two copies of $w$. On each bounded ball of
$\cH^s$ the trilinear estimates give
$\|\cN(w)-\cN(v)\|_s\lesssim_s(\|w\|_s+\|v\|_s)\|w-v\|_s$,
with the constant allowed to depend on the radius.

The index rule makes $2\cR(\cdot,Q,Q)-\omega\id$ diagonal. Its
entries are real, since at fixed angle the nonconstant term pairs
$K_Q K_Q^*K_w$ with $K_w$. In the antilinear term an input $(p,q)$
would have to produce $(4-p,-q)$. This leaves only $\vphi_k$ with
$0\le k\le4$. Write $w_r=\la w,\vphi_r\ra$. On the pair
$(w_0,\ol{w_4})$, \eqref{cr-coef} gives the matrix
\begin{equation}\label{cr-matrix}
 -i\begin{pmatrix}1/8&\sqrt6/16\\-\sqrt6/16&-3/32\end{pmatrix}.
\end{equation}
The matrix inside the factor $-i$ has trace $1/32$ and determinant
$3/256$. The eigenvalues of the generator are therefore $\kappa$
and $-\gamma-i\nu$. On $(w_1,\ol{w_3})$ the generator is
\[
 -i\begin{pmatrix}3/8&\sqrt6/8\\-\sqrt6/8&-1/4\end{pmatrix},
\]
whose eigenvalues are $0,-i/8$. The remaining map on $w_2$ is
$w_2\mapsto-i\omega(w_2+\ol{w_2})$. It maps into the imaginary axis
and vanishes there. Thus the only exponential growth occurs on a
two-dimensional real subspace.

To keep track of the complex coordinate on that subspace, set
\[
 \chi=\frac{-7+i\sqrt{47}}{4\sqrt6},\qquad
 \un(c)=cG+\ol{\chi c}\,\vphi_4,\qquad
 \Pi w=\frac{\ol{w_4}-\ol\chi w_0}{\chi-\ol\chi}.
\]
The eigenvectors of \eqref{cr-matrix}, in unstable and stable order,
are $(1,\chi)$ and $(1,\ol\chi)$. Decomposing
$(w_0,\ol{w_4})$ in that basis gives $\Pi w$ for the first
coordinate. The real-linear projection is $\un\Pi$,
$\Pi e^{\tau L}w=e^{\kappa\tau}\Pi w$, and
\begin{equation}\label{cr-pi}
 \Pi(cG)=p_* c,\quad p_*=\frac12-\frac{7i}{2\sqrt{47}}\ne0,\qquad
 e^{\tau L}\un(c)=\un(e^{\kappa\tau}c).
\end{equation}
The diagonal part outside the five modes acts by phases in the
oscillator norm. The stable part decays, the block with two distinct
imaginary eigenvalues stays bounded and the square-zero part grows
at most linearly. By norm equivalence, on every $\cH^s$ we have
\begin{equation}\label{cr-semigroup}
 \|e^{\tau L}\|_{\op}\le C_s e^{\gamma\tau},\quad
 \| e^{\tau L}(\id-\un\Pi)\|_{\op}\le C_s(1+\tau)
 \qquad(\tau\ge0).
\end{equation}
Write $R_\theta$ for counterclockwise rotation through $\theta$ and
$\rot_\theta v(x)=e^{-2i\theta}v(R_\theta x)$. This symmetry fixes
$Q$ and sends $\un(c)$ to $\un(e^{-2i\theta}c)$. In particular the
signed quarter turn $\rot_{\pi/2}$ acts as minus the identity on
the growing subspace. Since $\Pi\rot_{\pi/2}=-\Pi$, the fixed
space makes no contribution to $\Pi$.

\subsection{An orbit normalized at negative infinity}
We shall use one solution $V$ of $iV'=\cR(V)-\omega V$, characterized
uniquely by
\begin{equation}\label{cr-trajectory}
 V(s)=Q+\un(e^{\kappa s})+O_{\cH^m}(e^{2\gamma s})\qquad(s\to-\infty)
\end{equation}
for every integer $m\ge0$. To construct it, solve
\[
 V(s)-Q=\un(e^{\kappa s})+
 \int_{-\infty}^s e^{(s-r)L}\cN(V(r)-Q)\dd r.
\]
On $s\le-D$ give $V-Q$ the norm
$\sup_{s\le-D} e^{-\gamma s}\|V(s)-Q\|_m$. Choose a ball of radius
$B$ more than twice the norm of the free term. For $D$ large
the integrand is bounded in $\cH^m$ by
$C_m B^2 e^{\gamma(s-r)+2\gamma r}$, with integral at most
$C_m B^2 e^{2\gamma s}/\gamma$. For two functions in the ball, the difference of the integrands
is bounded by $C_m B e^{\gamma(s-r)+2\gamma r}$ times their
weighted distance. After integration and multiplication by
$e^{-\gamma s}$ the Lipschitz constant is at most
$C_m B e^{-\gamma D}$. This proves existence
by contraction and gives the error in \eqref{cr-trajectory}.
Conversely, the error at time $r$ propagated to $s$ is
$O_m(e^{\gamma(s+r)})$, which tends to zero as $r\to-\infty$.
Thus the asymptotic condition implies the same integral equation.
Uniqueness on a common negative half-line and then uniqueness of
the initial value problem identify the solutions for different $m$.
The global bound proved above extends $V$ to all times.
Its $L^2$ norm is constant and tends to $\|Q\|_{L^2}=1$ at
negative infinity.

The coefficient that enters the equation at the next scale is
\[
 h(s)=\la V(s),G\ra,\qquad |h(s)|\le1,\qquad
 h(s)=e^{\kappa s}+O(e^{2\gamma s})\quad(s\to-\infty).
\]
For a ratio $0<\rho<1$ of the two rates define
\begin{equation}\label{cr-transform}
 I(\rho)=\int_{\R}e^{-(\kappa-i\omega)\rho s+i\omega s}\ol{h(s)}\dd s.
\end{equation}
We can choose $\rho$ arbitrarily small with $I(\rho)\ne0$.
Indeed the function
$z\mapsto\int_{\R}e^{-zs+i\omega s}\ol{h(s)}\dd s$ is holomorphic
on $0<\Rea z<\gamma$. Both tails, even with polynomial factors,
are absolutely integrable uniformly on compact substrips by the
two bounds on $h$. On a vertical line this is the Fourier transform
of a nonzero $L^1$ function, by the asymptotic at $-\infty$.
Vanishing on any interval of the ray
$z=(\kappa-i\omega)\rho$ would give identical vanishing by the
identity theorem, contradicting Fourier uniqueness. This is how
we retain the phase of the interaction in spite of the oscillation
in \eqref{cr-transform}.

\subsection{Sampling the resonant operator}\label{sec:lattice}
On the lattice the number of available directions contributes a
logarithm. We need to separate the error from the shortest and longest
directions, for which we cannot afford any loss of derivatives, from
the quadrature error in the remaining directions. Fix
\[
 m=40,\qquad m'=56,\qquad \coeff=\frac{\pi}{\zeta(2)}.
\]
Here $\zeta$ denotes the Riemann zeta function. For a sequence $A$
on $\Z^2$, initially of finite support, set
\begin{equation}\label{res-discrete}
 \cT(A)_k=\sum_{\substack{p,q\in\Z^2\setminus\{0\}\\p\cdot q=0}}
 A_{k+p}\ol{A_{k+p+q}} A_{k+q}.
\end{equation}
The sides $p=0$ or $q=0$ together contribute
$2\|A\|_{\ell^2}^2 A-|A|^2 A$ by inclusion and exclusion. Thus the
full resonant cubic after removal of the mass phase is
$\cT(A)-|A|^2 A$, with pointwise subtraction. For real $N>2$ introduce
\begin{equation}\label{lattice-op}
 \cR_N(f,g,h)(x)=\frac{1}{\coeff N^2\log N}
 \sum_{p,q\ne0,\ p\cdot q=0}
 f(x+p/N)\ol{g(x+(p+q)/N)}h(x+q/N)
\end{equation}
where $p,q$ run over integral vectors. As for $\cR$, a single argument
means that all three are equal. If $A_k=N^{-1}f(k/N)$, direct
substitution gives
$\cT(A)_k=N^{-1}\coeff\log N\,\cR_N(f)(k/N)$.
The signed quarter turn preserves the lattice, so both diagonal
operators commute with $\rot_{\pi/2}$.

\begin{lemma}\label{lem:quadrature}
Uniformly for $N>2$, $\cR_N$ is a bounded trilinear map from
$(\cH^m)^3$ to $\cH^m$, and
\[
 \|\cR_N(f)\|_{m'}\lesssim \|f\|_{m'}\|f\|_m^2.
\]
For $2\le K\le N^{1/3}$ there is a decomposition
$\cR_N-\cR=E_{N,K}+F_{N,K}$ into trilinear maps equivariant under
the signed quarter turn such that
\begin{align}
 \|E_{N,K}(f,g,h)\|_m &\lesssim
 \frac{\log(2K)}{\log N}\|f\|_m\|g\|_m\|h\|_m,\label{ends}\\
 \|F_{N,K}(f,g,h)\|_m &\lesssim
 K^{-1/2}\|f\|_{m'}\|g\|_{m'}\|h\|_{m'}.\label{bulk}
\end{align}
\end{lemma}

\begin{proof}
Call an integral vector primitive if its two coordinates are coprime
and write $v^\perp=(-v_2,v_1)$. In \eqref{lattice-op} put
$p=a v$, $q=b v^\perp$ with $v$ primitive and $a,b$ nonzero integers.
The two choices of sign of $v$ count each pair twice, so we include
a factor $1/2$.

\smallskip\noindent
\emph{A bound for a shell.}
Temporarily leave out the divisor $\coeff\log N$.
For $D=1,2,4,\ldots$ the contribution of $D\le |v|<2D$ to the
bounds at orders $m$ and $m'$ is
$O(\min(1,(N/D)^2))$. To prove this, distribute the coordinates
and derivatives as in \eqref{cr-harm}. The total order is at most
$56$, so at most one of the three orders exceeds $28$. We use $L^2$
on a factor of highest order. For each remaining factor, of original
input $f$ say, the pointwise bound at its argument $y$ is
$C\la y\ra^{-6}\|f\|_m$. Indeed the weight of order six and two
more derivatives for Sobolev embedding cost at most $28+6+2\le m$.

Fix $v$, write $r=|v|/N$ and use orthonormal coordinates along
$v,v^\perp$. After the pointwise estimates we are left with
a positive sum of translations $\sum_\ell w_\ell(x)F(x+h_\ell)$.
The square of its $L^2$ operator norm is bounded by
\[
 \sup_x\sum_\ell w_\ell(x)\ \sup_y\sum_\ell w_\ell(y-h_\ell).
\]
Indeed apply Cauchy--Schwarz with weights $w_\ell(x)$ and then
change variables separately in each integral.

If the first factor carries the $L^2$ norm, the row weights are
$\la x+(ar,br)\ra^{-6}\la x+(0,br)\ra^{-6}$. For $r\le1$,
summing first in $a$ and then in $b$ costs at most $C r^{-2}$,
by the uniform bound $C(1+r^{-1})$ for a one-dimensional sum
of translates of $\la\cdot\ra^{-2}$. For $r>1$ at least one
argument has size at least $|ar|/2$. Extract
$C\la ar\ra^{-4}$, sum the remaining decay in $x_2+br$ over
$b$ uniformly in $x$ and use $\sum_{a\ne0}\la ar\ra^{-4}\lesssim r^{-4}$.
For the column sum, translation by $-(ar,0)$ changes the horizontal
shifts to $0,-ar$, with the same estimates. For the last factor
exchange the two axes and interchange $a,b$. For the middle factor
the two arguments of the weights are separated by
$r\sqrt{a^2+b^2}$ both before and after the column translation.
Their product is at most $C\la r(a,b)\ra^{-6}$, with sum
$O(r^{-2})$ for $r\le1$ and $O(r^{-6})$ for $r>1$.

There are $O(D^2)$ choices of $v$ and the prefactor is $O(N^{-2})$.
This proves the shell bound. The positive majorant for each fixed
direction lies in $L^2$ by the same estimates on finite sums and
monotone convergence. Its tails tend to zero in $L^2$, so the
estimates justify the series as well. Summing the shells costs
$O(\log N)$, canceled by the divisor. At order $m'$ only the
largest factor was estimated in $\cH^{m'}$, giving the stated
tame bound. All bounds hold for arbitrary subsets of directions.

\smallskip\noindent
\emph{Quadrature in the side lengths.}
Retain $K\le |v|\le N/K$. Write $P(\theta,u,w)$ for the product
in \eqref{cr-def} with $a=u,b=w$, as a function of $x$, and
$J(\theta)=\int_{\R^2}P(\theta,u,w)\,du\,dw$.
For $P$ and each first derivative in $\theta,u,w$, the $\cH^m$ norm
is at most
\[
 C\la(u,w)\ra^{-6}\|f\|_{m'}\|g\|_{m'}\|h\|_{m'} .
\]
Indeed at most $m+1$ derivatives and coordinate factors fall on
any one input. There remain at least ten powers of decay available
both in $L^2$ and, by two further derivatives, in $L^\infty$.
The first and last arguments are at distance $\sqrt{u^2+w^2}$.
The decay of one of them therefore absorbs the factor
$O(|u|+|w|)$ from angular differentiation and leaves the claimed
bound. In the following errors we suppress the product of the
three norms. For $\theta=\arg v$ and $r=|v|/N\le1$ we have
\[
 r^2\sum_{a,b\ne0} P(\theta,ar,br)=J(\theta)+O_{\cH^m}(r).
\]
On each mesh square the error in the integrand is controlled by
$r$ times the supremum of the gradient there. These suprema have
bounded sum after multiplication by $r^2$, and the two omitted
axes cost $O(r^2(1+r^{-1}))$. With the weight $|v|^{-2}$ the total
error is at most $C N^{-1}\sum_{0<|v|\le N/K}|v|^{-1}\lesssim K^{-1}$.

\smallskip\noindent
\emph{Quadrature in the angle.}
For a $C^1$ function $J$ on the circle with values in a Banach
space, one has
\begin{equation}\label{primitive}
 \sum_{\substack{v\ {\rm primitive}\\ K\le |v|\le N/K}}
 \frac{J(\arg v)}{|v|^2}
 =\frac{\log(N/K^2)}{\zeta(2)}
    \int_0^{2\pi}J(\theta)\dd\theta
  +O\left(\frac{\log(2K)}K\|J\|_{C^1}\right).
\end{equation}
In the disk of radius $R\ge1$ the unweighted sum over all nonzero
lattice points differs from $(R^2/2)\int J$ by
$O(R\|J\|_{C^1})$. The boundary strip meets $O(R)$ unit squares,
and away from the origin the gradient bound
$\|J\|_{C^1}/|x|$ gives the same total error by summation on
annuli. The bounded number of squares at the origin costs
$O(\|J\|_{C^1})$. M\"obius inversion sums this formula at radii
$R/d$ against the M\"obius function for $1\le d\le R$.
The main coefficient is $R^2/(2\zeta(2))$ up to $O(R)$ by the
absolutely convergent Euler product. The remaining error is bounded
by $C R\sum_{d\le R}d^{-1}\|J\|_{C^1}$. Partial summation against
$R^{-2}$ now gives \eqref{primitive}, since the integrated error is
controlled by $\int_K^\infty R^{-2}\log(2R)\,dR$. The same boundary
strip bound permits either endpoint convention.

The factor $1/2$ for the two signs of $v$ and $2\pi$ from the
normalized angular measure in \eqref{cr-def} give precisely
$\coeff=\pi/\zeta(2)$. Let $F_{N,K}$ be the retained part of
$\cR_N$ minus $(\log(N/K^2)/\log N)\cR$. The two quadrature
errors give \eqref{bulk}, since $\log(2K)/K\lesssim K^{-1/2}$.
The discarded directions cost $O(\log(2K))$ before division by
$\coeff\log N$, by the shell bound including the tail $D>N$.
The remaining multiple of $\cR$ has coefficient $-2\log K/\log N$.
Together these give \eqref{ends} for $E_{N,K}$. All restrictions
on the directions are invariant under a quarter turn.
\end{proof}

\section{Equations with independent circle variables}\label{sec:atoms}

When a new frequency is much larger than the old ones, a large part
of the interaction can be described by pairing equal indices in one
coordinate at a time. We represent these pairings by independent
circle variables. The equations will be used repeatedly, so the
bounds must be independent of the number of variables and of the
rate at which the already separated entries vary in time.

\subsection{Prescribed entries and conserved quantities}
Let $S$ be finite or countable and disjoint from $\Z$. Adjoin
independent unit complex variables $z_\alpha,w_\alpha$, $\alpha\in S$,
to the two ordinary spatial variables $x,y\in\T$, using product
Haar probability measure. We call an index in $S$ an atom and an
index in the original copy of $\Z$ an old index. At each $t$ we
have the orthonormal systems
\[
 e_k=e^{ikx-itk^2}\ (k\in\Z),\quad e_\alpha=z_\alpha\ (\alpha\in S),
 \qquad
 f_l=e^{ily-itl^2}\ (l\in\Z),\quad f_\beta=w_\beta\ (\beta\in S).
\]
For a matrix $X$ on $(\Z\sqcup S)^2$, with Hilbert--Schmidt norm
$\|X\|_2$, set
\[
 P_t X=\sum_{k,l}X_{kl} e_k f_l,\qquad
 \cB_t(X)=P_t^*(|P_tX|^2P_tX)-2\|X\|_2^2X .
\]
The adjoint takes coefficients in the indicated orthonormal family.
We first use finite arrays. The integral estimates below define the
contractions for the paths we use by continuity under spatial
truncation. All unweighted norms $\|\cdot\|_2$ of matrices and
rectangular submatrices are Hilbert--Schmidt norms.

In the order $\Z,S$ write
$X=\left(\begin{smallmatrix}u&b\\c&d\end{smallmatrix}\right)$.
Given $d\in C([0,T],\ell^2(S^2))$, the equation $\cE(S)$ is
\begin{equation}\label{eq:E}
 X_{SS}=d(t),\qquad i\dot X_{\free}=\cB_t(X)_{\free}
\end{equation}
where $\free$ denotes all entries outside the prescribed submatrix
$SS$. When $S=\varnothing$, $P_t$ applies the free Schr\"odinger
evolution to the Fourier coefficients. In this case $\|X(t)\|_2$
is constant, and restoring the subtracted mass term gives the
solution of \eqref{NLS} in physical variables,
\begin{equation}\label{gauge}
 u_{\rm phys}(t)=e^{-2it\|X(0)\|_2^2}P_t X(t).
\end{equation}

We also need an equation in which one new family still retains
its internal lattice resonances. Take a disjoint copy $J$ of $\Z$
and regard $J\sqcup S$ as atoms, prescribing only the entries in
$SS$. Group $J$ first and $\Z\sqcup S$ second, so that
\begin{equation}\label{eq:A}
 X=\begin{pmatrix} A&B\\ C&Y\end{pmatrix}.
\end{equation}
The equation $\cE^+(S,J)$ agrees with \eqref{eq:E} on the enlarged
index set except for the terms in the $A$ equation involving three
copies of $A$. Replace those terms, including their part of the
mass subtraction, by $\cT(A)-|A|^2A$, where \eqref{res-discrete}
uses the integer labels of $J$.

To compute the remaining terms, consider an output with two atomic
indices. Before the replacement the corresponding entry of $\cB_t$
is the entry of
\begin{equation}\label{axial}
 \cA(X)=2XX^*X-2\diag(XX^*)X-2X\diag(X^*X)+|X|^2X .
\end{equation}
Here $\diag$ retains the diagonal of a matrix and $|X|^2 X$ is
entrywise. In either coordinate the positive slots must match the
negative slots. There are two matchings, whose intersection, when
all indices coincide, is counted once. Using the same matching
on both axes gives two mass terms, canceled by the subtraction.
Different matchings give $2XX^*X$. Subtracting the intersections
on each axis and adding back the double intersection gives the
other three terms in \eqref{axial}. The row and column sums at
$JJ$ include entries outside $A$. In particular, removing the
pure $A$ part of \eqref{axial} and making the replacement gives
\begin{equation}\label{eq:A-full}
 i\dot A=\cT(A)-|A|^2 A+
 2\big((BB^*-\diag(BB^*))A+A(C^*C-\diag(C^*C))+BY^*C\big).
\end{equation}
If instead we take the entire $(J\sqcup S)^2$ block of this solution
as a prescribed path, the remaining entries satisfy exactly
$\cE(J\sqcup S)$. This compatibility is the reason for estimating
a prescribed path without using any of its time derivatives.

We first isolate the effect of prescription on the mass. The
additional conservation laws below will control the two mixed
blocks $B,C$ throughout the iteration. For the solutions constructed
below the free entries are continuously differentiable in $\ell^2$
and the pairings converge by spatial truncation, as we verify
in the proof of Lemma~\ref{lem:reg}.
\begin{lemma}\label{lem:mass}
For either equation, as long as the free solution exists,
\[
 \left|\frac{d}{dt}\|X_{\free}\|_2^2\right|
 \lesssim \|d\|_2\|X_{\free}\|_2^3 .
\]
For $\cE^+(S,J)$ the two quantities
$\|A\|_2^2+\|B\|_2^2$ and $\|A\|_2^2+\|C\|_2^2$
are constant.
\end{lemma}
\begin{proof}
Pair the unmodified right side, including the entries at $SS$, with
$X$. The result is real by the formula for $\cB_t$. The same holds
after the replacement, since both the removed and the inserted
pure $A$ terms pair to real numbers with $A$. The former is
the unmodified expression with all other entries zero. The latter
is obtained by averaging the ordinary quartic over a free period
and subtracting the real mass term. To recover the derivative of the free mass
it therefore suffices to take the imaginary part of the pairing
at $SS$ with $d$, up to sign and a factor two.

Let $S^c$ be the complementary index set. The diagonal terms in
\eqref{axial} multiply each entry by a real number. Among the terms
of $(XX^*X)_{SS}$, the three containing $d$ are
\[
 dd^*d,\qquad X_{S,S^c}X_{S,S^c}^*d,\qquad
 d X_{S^c,S}^* X_{S^c,S}.
\]
Each pairs to a real number with $d$. The remaining pairing is
bounded in modulus by
$\|d\|_2\|X_{S,S^c}\|_2\|X_{S^c,S^c}\|_2\|X_{S^c,S}\|_2$.
This proves the differential inequality.

For the unmodified quartic, multiplication of all rows in $J$
by one phase is a change of the corresponding $z$ variables,
preserving the integral. Differentiation in the phase shows that
the pairing on these rows is real. The same argument with $w$
works for columns. None of the entries so paired is prescribed,
and the correction on $JJ$ pairs to a real number with $A$.
The two conservation laws follow.
\end{proof}

\subsection{Variation of the interaction coefficients}
Let $I=[a,b]$. For a function with values in a Hilbert space $E$
use the norm
\[
 \|v\|_{V(I;E)}=\|v(a)\|_E+
 \sup_{a\le t_0<\cdots<t_m\le b}
  \left(\sum_{i=1}^m\|v(t_i)-v(t_{i-1})\|_E^2\right)^{1/2}.
\]
Write $V(I)$ in the scalar case. For interaction coefficients
indexed by $\xi$ define
\[
 \|u\|_{\Vnorm(I)}^2=\sum_\xi\|u_\xi\|_{V(I)}^2.
\]
We assign step values from the right, using the last left limit
at $b$. The space of coefficientwise continuous paths of finite
$\Vnorm$ norm embeds in $C(I,\ell^2)$, since the $\ell^2$ tails
are uniformly controlled. It is complete. A Cauchy sequence has
a uniform limit and the variation sums are lower semicontinuous
under this convergence.

For a continuous path of finite $2$-variation, the variation
seminorm tends to zero on intervals shrinking to a point. Otherwise
on one side of the point there would be arbitrarily short intervals
with a partition giving a fixed positive sum of squared increments.
Moving the endpoint away from the point by continuity, we could
repeat on disjoint intervals and contradict finiteness. The triangle
inequality across a subdivision, followed by dominated convergence
in the sum over coefficients, now gives continuity of the restricted
$\Vnorm$ norm in the right endpoint.

For an integrable family $F$ we shall use
\begin{equation}\label{variation-dual}
 \left\|\int_{\inf I}^t F(r)\,dr\right\|_{\Vnorm(I)}
 \lesssim \sup_{\|v\|_{\Vnorm(I)}\le1}
 \left|\int_I\la F(t),v(t)\ra\dd t\right|.
\end{equation}
The tests here may be taken to be finite arrays of step functions.
For each of finitely many coefficients choose its own partition.
Dualize the $\ell^2$ norm of all increments on all partitions at
once. The dual vectors are the constant values of the test on the
corresponding steps, extended by zero elsewhere. For one coefficient let
$B$ be the $\ell^2$ norm of its step values. Each step contributes
to at most two nonzero increments in a variation sum, so the
seminorm is at most $2B$. The initial value has norm at most $B$,
giving $3B$ in $V(I)$. Summing in $\ell^2$ and taking suprema
over partitions and finite sets proves \eqref{variation-dual}.

\subsection{Space-time estimates on short intervals}
Suppose $L\ge4$ and $|I|\le1/\log L$. If the old two-dimensional
coefficients of $u$ are supported in a square of side $O(D)$,
$D\ge1$, then
\begin{equation}\label{hk-local}
 \|P_t u\|_{L^4(I\times\T^2)}
 \lesssim \left(1+\frac{\log(2D)}{\log L}\right)^{1/4}
 \|u\|_{\Vnorm(I)} .
\end{equation}
Here $P_t$ is used with no atoms. For constant coefficients the
input is the estimate of Herr and Kwak \cite[Theorem 1.2]{HK1},
also stated in \cite[Proposition 1.3]{HK2}. We give a proof of the
constant-coefficient estimate in Appendix~\ref{sec:linear}. There
are $O(D^2)$ frequencies, so division into
$O(1+\log(2D)/\log L)$ intervals of length at most a sufficiently
small multiple of $1/\log(2D)$ and addition of the fourth powers
give \eqref{hk-local} in this case. Translating the time interval
only changes the initial phases.

For varying coefficients, normalize $\|u\|_{\Vnorm(I)}=1$. Both
the supremum of the $\ell^2$ norms and the Hilbert space
$2$-variation seminorm are then at most one. For the latter bound
move the supremum over common partitions inside the coefficient
sum. Approximate the path within $2^{-k}$ by a step function,
starting a new step at each successive exit from a ball of that
radius. There are $O(2^{2k})$ steps, since each exit consumes
$2^{-2k}$ in the sum of squared increments. Consecutive approximants
differ by $O(2^{-k})$ in supremum norm on a common refinement with
$O(2^{2k})$ steps. Their difference costs at most
$C2^{-k}2^{2k/4}=C2^{-k/2}$ times the constant-coefficient bound
by summing fourth powers. Adding these differences to the initial
approximant proves \eqref{hk-local}.

Continuous paths and finite step functions suffice for the integral
equation and \eqref{variation-dual}. More generally, finite
$2$-variation gives one-sided limits by the Cauchy criterion.
For each fixed jump size there can be only finitely many deviations
of at least this size from the right limit, by testing disjoint
increments. Taking right limits and the final left limit thus
changes at most a countable set. It preserves the supremum bound
and does not increase the seminorm, by approximation of finite
partitions. The same approximation applies to the time integrals
for these paths. See also \cite[Lemma 7.7]{HK2} for the variation
estimate.

The duality argument and the step construction work with a Hilbert
space in each coefficient. Indeed the constant-coefficient $L^4$
estimate extends to Hilbert values by applying the $L^2$ triangle
inequality to the sum of squared moduli in an orthonormal basis.
For harmonic norms used in this way we take the equivalent square
sum of the defining $L^2$ norms.

If only the second factor has frequencies of size at most $O(D)$,
we obtain
\begin{equation}\label{hk-product}
 \|(P_t u)(P_t v)\|_{L^2(I\times\T^2)}
 \lesssim \left(1+\frac{\log(2D)}{\log L}\right)^{1/2}
 \|u\|_{\Vnorm(I)}\|v\|_{\Vnorm(I)} .
\end{equation}
Partition the first support into disjoint squares of side $D$.
After multiplication by the second wave the Fourier supports have
bounded overlap. Apply \eqref{hk-local} to the two factors on each
piece and sum the squared estimates, using the square sum in
$\Vnorm$. Reflection of either support makes the same proof valid
with conjugation of either factor.

For a one-dimensional wave with values in a Hilbert space
$\mathcal K$, the gain for $0<h=|I|\le1$ is
\begin{equation}\label{one-d}
 \left\|\sum_k e^{ikx-itk^2}v_k(t)\right\|_{L^4(I\times\T;\mathcal K)}
 \lesssim |I|^{1/8}\|v\|_{\Vnorm(I)},\qquad |I|\le1,
\end{equation}
where for vector entries we use $\|v_k\|_{V(I;\mathcal K)}$
in the square sum defining $\Vnorm$. The larger norm obtained
by taking separate variations in an orthonormal basis suffices
as well. For constant coefficients square the wave by tensoring it
with itself. Majorize $\ind_I$ by a translate of a fixed smooth
compactly supported bump rescaled to $h=|I|$, and apply Parseval
in $x$. At spatial sum $\ell$ the time frequency of a pair is,
up to sign, $2(k-\ell/2)^2+\ell^2/2$. Two integrations by parts
in the bump bound the absolute row and column sums of the resulting
form by
\[
 C h\sup_{n}\sum_k
 (1+h|(k-\ell/2)^2-(n-\ell/2)^2|)^{-2}\lesssim \sqrt h .
\]
In fact, an interval of length $D\ge1$ for a square has preimage
containing at most $C\sqrt D$ integers or half-integers. Applying
this first with $D=h^{-1}$ and then with $D=2^j h^{-1}$ costs
$C\sqrt h(1+\sum_{j\ge1}2^{j/2-2j})$. The row and column sum test
and $\sum_{\ell,k}\|v_k\|^2\|v_{\ell-k}\|^2=(\sum_k\|v_k\|^2)^2$
give the fourth-power bound. Taking fourth roots and using the
step decomposition, with each step of length at most $h$, proves
\eqref{one-d}.

\subsection{Pairings involving an atom}
Consider the time integral of a polarized quartic from the first
term of $\cB_t$, with at least one atom among the eight indices.
It is bounded by $C h^{1/2}$ times the four $\Vnorm$ norms, with
$L^\infty_t\ell^2$ in place of $\Vnorm$ for a prescribed input.
To see this, fix an axis with an atom. Independence of the circle
variables forces the atomic indices to pair, and any remaining
two old indices must agree. Matching old phases cancel. As in
\eqref{axial}, we subtract intersections of matchings to avoid
counting an equality twice.

If the other axis has only old indices, use \eqref{one-d} there
with the first axis as Hilbert index. For example, in the matching
$i_1=i_2$, $i_3=i_4$ on the first axis, let $F_{\alpha,i}(y)$
denote the wave in the second variable from slot $\alpha$ at fixed
first index $i$, suppressing $t$. The pointwise bound is
\[
 \sum_{i,j}|F_{1,i}(y)F_{2,i}(y)F_{3,j}(y)F_{4,j}(y)|
 \le\prod_{\alpha=1}^4\|F_{\alpha,\cdot}(y)\|_{\ell^2}.
\]
Pairing slots one and four instead gives the same bound with slots
two and four interchanged. H\"older's inequality gives four factors
of $h^{1/8}$. If both axes have atoms, both pair. The resulting
contractions are products of scalar inner products or traces of
four matrices, bounded by the product of the four Hilbert--Schmidt
norms by Cauchy--Schwarz. Restrictions to equal indices in the
intersection terms only decrease the sums of absolute values.
Integration now gives $h$. An entry of $d$ forces this second
case, explaining why a time supremum suffices for $d$.
The mass terms also have the $h$ bound directly. These estimates
allow distinct inputs and a test in the output slot.

\subsection{A norm adapted to the frequency scale}
For the next estimates assign to an old coordinate its integer
frequency, to a $J$ coordinate its integer label, and to an $S$
coordinate zero. In this convention $|\xi|$ is the larger absolute
value of the two assigned numbers. For $s>0$ put
\begin{equation}\label{scaled-norm}
 \|u\|_{F_L^s(I)}=\|u_{|\xi|\le L}\|_{\Vnorm(I)}
   +\sum_{k\ge1}2^{sk}\|u_{2^{k-1}L<|\xi|\le 2^kL}\|_{\Vnorm(I)} .
\end{equation}
We write $f_L^s$ for the initial value norm obtained by replacing
$\Vnorm$ by $\ell^2$. Only free entries are included in these
norms. The continuous subspace of $F_L^s(I)$ is complete by the
$\ell^1$ sum of the complete coefficient spaces on the blocks.
Restriction to an endpoint maps it to $f_L^s$ with norm at most one.
We use $D=\|d\|_{L^\infty_t\ell^2}$ separately. The exponent
$s=2$ suffices for the iteration.

The point of this subdivision is that any logarithmic loss from a
product of two waves can be charged to the smaller frequency.
This leaves the weight of the largest frequency for the output.

\begin{proposition}\label{prop:short}
For either $\cE$ or $\cE^+$, let $L\ge4$, $|I|\le1/\log L$.
The time integral from $\inf I$ to $t$ of the polarized free right
side is bounded in $F_L^2(I)$ by a constant times the product of
the three $F_L^2(I)$ norms, using $D$ for a prescribed slot.
Terms with an atom, except for the pure resonant operator inserted
on $J$, gain a factor $|I|^{1/2}$. In particular this gain holds for
all nonlinearities in the equations for $B,C$ in \eqref{eq:A}.
\end{proposition}

\begin{proof}
Fix three input blocks in \eqref{scaled-norm} with indices
$k_1\ge k_2\ge k_3\ge0$ after reordering, including index zero
for a prescribed slot. For terms with an atom and for mass terms
use \eqref{variation-dual} and the preceding pairing bounds.
In the purely old cubic, pair the largest frequency with one of
the two smaller ones, and pair the test with the other. The two
applications of \eqref{hk-product}, with
$D=2^{k_2}L,2^{k_3}L$ respectively as frequency bounds, cost
$C(1+k_2)^{1/2}(1+k_3)^{1/2}$.

For the resonant cubic on $J$ freeze the inputs at time $t$ and
test the output in $\ell^2$. The quartic sum over resonances is the
average over an auxiliary period $[0,2\pi]$ of the four free waves
with these coefficients. Indeed the time integral selects
$2p\cdot q=0$. Use \eqref{hk-product} with a fixed base scale and
a bounded subdivision of the period. The cost is
$C(\log(2^{k_2+1}L)\log(2^{k_3+1}L))^{1/2}$.
Removing the degenerate rectangles and including the pointwise
term costs $O(1)$ by Cauchy--Schwarz, since the
subtracted terms contract two slots in $\ell^2$ or are pointwise
products bounded by $\ell^2\subset\ell^\infty$. Integration in the original
time contributes $|I|\le1/\log L$ by \eqref{variation-dual},
so we recover the same bound as for the old cubic.

The output index is at most $k_1+2$ by momentum on old coordinates
and on the pure resonant block, and by matching on the other
coordinates. The sum of output weights is at most $C2^{2k_1}$.
The weights $2^{2k_2},2^{2k_3}$ absorb the two polynomial factors.
Summing independently in the three blocks and over their finitely
many orders proves the estimates.

For a continuous path of finite $F_L^2$ norm, spatial truncations
converge in that norm by the summability in the block and coefficient
indices. For $d$ the convergence is uniform on $I$ by compactness
of the range in $\ell^2$. Thus the integrated bounds pass from
finite arrays to the stated spaces.
\end{proof}

\subsection{Regularity at the scale being separated}
We need decay in the old frequencies and smooth variation in the
new labels. To keep the powers in the later truncations explicit
we fix
\begin{equation}\label{technical-parameters}
 P=1000,\quad \delta=10^{-5},\quad H_0=10^7,\quad \eta=10^{-8}.
\end{equation}
For $\cE^+(S,J)$ use on each coordinate the three operators
\[
 k\,\ind_{\Z},\qquad (n/N)\ind_J,\qquad
 N(\tau_J-\id),
\]
where $k$ is the old frequency and $n$ the label in $J$.
The permutation $\tau_J$ translates the $J$ labels by one on the
chosen axis and fixes the other labels. Let $\mathfrak W_r$ consist
of all words of length at most $r$ in the six operators, including
the identity. Put $L=N^2$. In particular the time subdivision for
a given $N$ will be independent of the larger frequencies
represented by $S$.

\begin{lemma}\label{lem:reg}
There are $\epsilon_0,T,\theta>0$, independent of $S$, such that
for all sufficiently large $N$ the assumptions
\begin{equation}\label{reg-assume}
 \|X_{\free}(0)\|_2+\|d\|_{L^\infty_t\ell^2}\le\epsilon_0,\qquad
 \max_{W\in\mathfrak W_{H_0}}\|W X_{\free}(0)\|_{f_L^2}\le N^\theta ,
\end{equation}
give a solution of $\cE^+(S,J)$ throughout $[0,T]$.
On each successive interval of length $1/\log L$, with a possibly
shorter last interval, it satisfies
\begin{equation}\label{reg-bounds}
 \|X_{\free}\|_{F_L^2}\lesssim\epsilon_0,\qquad
 \max_{W\in\mathfrak W_{H_0}}\|W X_{\free}\|_{F_L^2}\le N^\eta .
\end{equation}
The bounds hold up to absolute factors on any subinterval of
length at most $1/\log L$. We may decrease $\epsilon_0,T,\theta$
by constants independent of $N$.
\end{lemma}

\begin{proof}
On a single such interval a small initial $f_L^2$ norm and small
$D$ give a contraction in the continuous subspace of $F_L^2$.
Indeed Proposition~\ref{prop:short} bounds the nonlinear part of
the integral equation on a ball of radius $R$ by $C(R+D)^3$,
with Lipschitz constant at most $3C(R+D)^2$. Choose $R$ twice
the sum of the two small norms. For fixed $L$ the space $f_L^2$
controls the absolute sum on the old two-dimensional lattice,
and on a single old axis it controls the sum of the Hilbert
norms over its old labels. This follows by Cauchy--Schwarz at cost
$O(2^kL)$ or $O((2^kL)^{1/2})$ in block $k$. Atomic pairings
are bounded on $\ell^2$, and the pointwise resonant estimate in
the preceding proof is summable with the block weights. Thus the
right side is continuous into $\ell^2$ for fixed $L$, even when
$d$ is merely continuous. The free entries have continuous time
derivatives, and the pairings in Lemma~\ref{lem:mass} are justified
by spatial approximation.

Writing $m(t)=\|X_{\free}(t)\|_2$, that lemma gives
$|(m^2)'|\lesssim Dm^3$. As long as $m\le2\epsilon_0$ on an
interval starting at zero and of length at most $T\le1$, the
increase in $m^2$ is at most $C T\epsilon_0^4$. With $\epsilon_0$
small, continuity therefore keeps $m\le2\epsilon_0$ throughout
the existence interval in $[0,T]$.

For a moment multiplier $M$ from the first two operators on one
axis, a difference $D_J=N(\tau_J-\id)$ on that axis, and a
polarized term $\mathscr T$ with the middle slot conjugated, we
have
\begin{align*}
 M\mathscr T(f,g,h)
 &=\mathscr T(Mf,g,h)-\mathscr T(f,Mg,h)+\mathscr T(f,g,Mh),\\
 D_J\mathscr T(f,g,h)
 &=\mathscr T(D_J f,\tau_J g,\tau_J h)
   +\mathscr T(f,D_J g,\tau_J h)+\mathscr T(f,g,D_J h).
\end{align*}
The first identity is momentum conservation separately in each
type of index. In a mass contraction the two contracted slots have
opposite signs. The second identity follows by telescoping, since
a common translation of $J$ commutes with the atomic pairings by
permutation and with the pure resonant sum by translation invariance.
Both rules survive restriction to free outputs.

A word of length $r$ thus distributes at most $r$ orders among the
inputs and translates their labels by at most $r$. Commuting the
$J$ moment past a translation by $l$ introduces a multiple of the
projection onto $J$ of size $|l|/N$. The old moment commutes with
that translation. The projections restrict index types, and
translations are uniformly bounded on $F_L^2$ for $L\gg H_0$,
since a shifted block meets only a bounded number of neighboring
blocks. Each positive order input vanishes on $SS$.

At the start of one interval let $K_0\ge1$ bound the $r$th roots
of all initial $f_L^2$ norms of words of length $1\le r\le H_0$.
Suppose the undifferentiated solution is bounded by $C\epsilon_0$
in $F_L^2$. For every $r$ the $r$th roots of the corresponding
$F_L^2$ norms are then bounded by $C_*K_0$ with $C_*$ depending
only on $H_0$. In fact, arguing by induction, a term with all
$r$ orders on one factor costs at most $C_{H_0}\epsilon_0^2$
times the highest norm by Proposition~\ref{prop:short}. Take
$\epsilon_0$ small enough to absorb it. For the other terms
the induction hypothesis and the bound on the sum of the orders
give $C_rK_0^r$, including all lower order commutators. These
estimates hold uniformly on the successive Picard iterates.
Passing to the limit in each finite variation sum gives the word
bounds by lower semicontinuity. Each resulting coefficient is
continuous, so these bounds also give persistence in the indicated
spaces.

There are at most $2+T\log L$ intervals. The resulting bound for
every positive order norm is
$(C_*^{\,2+T\log L}N^\theta)^{H_0}$. Since $\log L=2\log N$,
we may take $\theta,T$ so small that
$H_0(\theta+2T\log C_*)<\eta$ and then take $N$ large enough
for the bound to be at most $N^\eta/2$. To justify every restart,
observe that on block $k\ge1$ at least one of the moment multipliers
has modulus at least $2^{k-1}N$. Four powers of this multiplier
give a tail in $f_L^2$ bounded by
\[
 C\sum_{k\ge1}2^{2k}(2^{k-1}N)^{-4}N^\eta
 \lesssim N^{-4+\eta}.
\]
At time zero use \eqref{reg-assume}, and thereafter use the
previous interval's endpoint bounds. Adding the low block costs
only $2\epsilon_0$ by the mass bound. This proves the simultaneous
induction for the basic and the differentiated norms. Any other
interval of the stated length meets at most two successive pieces
in positive length, so restriction and the triangle inequality
give the last assertion.
\end{proof}

We shall use two consequences at a fixed time. Let $|\xi|_{\old}$
and $|\xi|_J$ denote the maximum absolute old and $J$ coordinates
respectively, with a missing type assigned zero. Then
\begin{align}
 \| (1+|\xi|_{\old}+|\xi|_J/N)^{H_0}X_{\free}\|_2&\lesssim N^\eta ,
 \label{reg-mom}\\
 \sup_{n_1,\ldots,n_r}
 \|X_{\text{given }J\text{ indices}}\|_{\ell^2(\text{other indices})}
 &\lesssim N^{-r/2+\eta},\qquad r=1,2.
 \label{reg-diff}
\end{align}
The first follows by expanding the weight and using the moments.
For the second, take the discrete Fourier transform in a $J$ label.
Cauchy--Schwarz in the inverse transform gives the square root of
\[
 \int_{-\pi}^{\pi}(1+N^2|e^{it}-1|^2)^{-1}\,dt=O(N^{-1})
\]
times the combined $\ell^2$ norm of the array and its first scaled
difference. For two labels apply the product weight, which also
uses the mixed first differences. This proves \eqref{reg-diff}.
In particular the part of an input on which a specified $J$ label
is zero has $\ell^2$ norm $O(N^{-1/2+\eta})$.

\section{Removing one family of circle variables}\label{sec:reduce}

We now compare the two equations. Fix $R=\lceil N^P\rceil$.
In each coordinate map $\Z\sqcup J\sqcup S$ to $\Z\sqcup S$ by
$n\mapsto Rn$ on $J$ and by the identity elsewhere. Write
$\mathcal I_N$ for summation over the inverse images in both
coordinates. Each image has at most four preimages, including at
zero, so $\|\mathcal I_N\|_{\ell^2\to\ell^2}\le2$.
We apply this map to interaction coefficients. The target $P_t$
supplies the phases of the new ordinary frequencies. In the
comparison we retain both the full Schr\"odinger phases of the old
frequencies and the full resonance within $J\times J$.

\begin{proposition}\label{prop:reduce}
For the constants in Lemma~\ref{lem:reg}, decreased if necessary, let
$X$ be the solution of $\cE^+(S,J)$ constructed in that lemma under
\eqref{reg-assume}, with the bounds \eqref{reg-bounds}. Then the solution $Z$ of
$\cE(S)$ with the same prescribed block and initial value
$\mathcal I_N X(0)$ exists on $[0,T]$ and satisfies
\begin{equation}\label{single-error}
 \sup_{[0,T]}\|Z-\mathcal I_N X\|_2\le N^{-1/10}.
\end{equation}
On each interval of a subdivision into $O(1+\log N)$ intervals of
length at most $1/\log(N^{P+4})$, this also holds in $F_{N^{P+4}}^2$
on free entries. Both estimates still hold if the initial value of $Z$
on free entries differs from $\mathcal I_N X(0)$ by at most $N^{-9/50}$
in $f_{N^{P+4}}^2$. There is no dependence on a modulus of continuity
of $d$.
\end{proposition}

\begin{proof}
Write $L=N^2$, $L'=N^{P+4}$. On free entries $\mathcal I_N$ maps
$F_L^2$ boundedly into $F_{L'}^2$. In fact the coefficientwise
variation satisfies the triangle inequality, so the multiplicity
bound applies to $\Vnorm$ as well. A block of index $k$ maps into
frequencies of size at most $2^kRL$, hence into blocks of index at
most $k+2$ in the new decomposition. Their weights sum to
$O(2^{2k})$. By \eqref{reg-bounds} the approximate path
$\mathcal I_N X$ is therefore small on each $I$ of length at most
$1/\log L'$.

Denote the right sides for $\cE^+(S,J)$ and $\cE(S)$ by
$\cB_t^+$ and $\cB_t$, respectively. The main estimate will bound
the integral from $\inf I$ to $t$ of the free entries of
\begin{equation}\label{eq:defect}
 \cB_t(\mathcal I_N X)-\mathcal I_N\cB_t^+(X)
\end{equation}
by $N^{-1/5}$ in $F_{L'}^2(I)$. Three issues arise in proving
this estimate. The map can identify different inputs, rapidly
oscillating terms have to be small in the variation norm, and
some additional resonances survive the separation of scales.

\subsection*{Truncating the inputs}
We first obtain a uniform bound for the differentiated entries,
\begin{equation}\label{dot-reg}
 \|(1+|\xi|_{\old}+|\xi|_J/N)^8\dot X_{\free}\|_2
 \lesssim N^{1/100}.
\end{equation}
In the ordinary and atomic terms, take the Hilbert norm in the
atom indices and sum absolutely over old indices. With the old
indices fixed, the contractions of Section~\ref{sec:atoms} cost
at most a constant times the product of the three Hilbert norms.
Momentum bounds the output weight of order eight by a constant
times the sum of the three input weights of order eight. Each old
sum is then bounded by $C N^\eta$ by Cauchy--Schwarz with four
extra old moments in \eqref{reg-mom}. A prescribed input has
weight one and is bounded by its mass norm. For the pure resonance
use the full-period estimate in Proposition~\ref{prop:short} with
base scale $N$. A block of index $k$ has input norm at most
$C N^\eta 2^{-12k}$ by \eqref{reg-mom}. The largest index $k_1$
costs at most $C2^{8k_1}$ in the output weight, leaving a geometric
sum even after the logarithms in the full-period estimate. This
gives $C N^{3\eta}\log(2N)$, which proves \eqref{dot-reg}.
Only the entries governed by an equation were differentiated.

We can restrict the three inputs on both sides of \eqref{eq:defect}
to
\begin{equation}\label{truncs}
 |k|\le N^\delta\quad\text{on old axes},\qquad
 0<|n|\le N^{1+\delta}\quad\text{on }J\text{ axes}.
\end{equation}
Indeed the part above either upper cutoff has $F_L^2$ norm at most
$C N^{-\delta H_0+\eta}\lesssim N^{-90}$ by the scalar moment
multipliers in \eqref{reg-bounds}. For the zero label we need
the variation analogue of \eqref{reg-diff}. For any square
summable sequence in a Banach space,
\[
 \sup_n\|v_n\|^2\le
 2\Big(\sum_n\|v_n\|^2\Big)^{1/2}
  \Big(\sum_n\|v_{n+1}-v_n\|^2\Big)^{1/2}
\]
as follows by telescoping $\|v_j\|^2-\|v_{j-1}\|^2$ from
$-\infty$ and applying Cauchy--Schwarz. Before imposing the upper
cutoff on the chosen $J$ axis, take $v_n$ to be the slice at $n$
with values in $\ell^2 V(I)$ over all remaining indices.
By \eqref{reg-bounds} the two square roots on the right are
$O(N^\eta)$ and $O(N^{-1+\eta})$, respectively. After the upper
cutoffs everything lies in the lowest block, so removing zero
costs $O(N^{-1/2+\eta})$ in $F_L^2$.

Proposition~\ref{prop:short}, applied to the difference of the
cubics one input at a time, and the bound for $\mathcal I_N$ give
the same error in the integrated defect. On the truncated support,
$|Rn|\ge R>N^\delta$ for each retained $J$ label, so there are no
collisions. The map is isometric there and the mass subtractions
agree. We may consequently compare the pure $A$ cubic before the
common mass subtraction, using the full resonant average. We have
removed zero labels only at the inputs. Zero components of an
output are allowed.

\subsection*{Terms with a large phase}
In each coordinate write an ordinary input frequency in the target
as $R h+l$, where $h$ is a $J$ label or zero and $l$ an old label
or zero. On an $S$ coordinate take both numbers to be zero and
impose the exact pairing conditions first. For the four slots
write $h_4=h_1-h_2+h_3$, $l_4=l_1-l_2+l_3$ and set
\[
 p=h_1-h_2,\quad q=h_3-h_2,\quad
 r=l_1-l_2,\quad s=l_3-l_2.
\]
These differences are two-dimensional. The phase multiplying
$t$ in the exponential of the target interaction is
\begin{equation}\label{fast-phase}
 2\big(R^2p\cdot q+R(p\cdot s+q\cdot r)+r\cdot s\big).
\end{equation}
Indeed for ordinary frequencies the identity is
\[
 |k_1-k_2+k_3|^2-|k_1|^2+|k_2|^2-|k_3|^2
 =2(k_1-k_2)\cdot(k_3-k_2).
\]
On an axis with an $S$ index, the other two indices, if ordinary,
match. Their high and low parts match separately by injectivity
on the input support, with the output fixed by momentum if it is
one of the two. Such an axis contributes zero to the phase.
The coefficients of $R^2$ and $R$ inside the parentheses are
integers. The linear coefficient is $O(N^{1+2\delta})$ and the
constant one $O(N^{2\delta})$. Thus for large $N$ the absolute
phase is at least $R$ unless
\begin{equation}\label{fast-res}
 p\cdot q=0,\qquad p\cdot s+q\cdot r=0.
\end{equation}
Any prescribed input forces both axes to pair, giving zero phase.
In particular no time derivative of $d$ occurs in the integration
by parts below.

For an absolutely continuous array $v$ we use
\begin{equation}\label{v-interp}
 \|v\|_{\Vnorm}^2
 \lesssim \Big(\sum_\xi \sup_t |v_\xi(t)|^2\Big)^{1/2}
   \left(\|v(\inf I)\|_2+\int_I\|\dot v\|_2\right).
\end{equation}
To prove this, bound one factor of each squared increment by twice
the supremum of the coefficient. Sum the remaining increments in
absolute value and use Cauchy--Schwarz in $\xi$ followed by
Minkowski's inequality for the derivative. Differentiating
$|v_\xi|^2$ and summing also gives
\begin{equation}\label{coord-sup}
 \sum_\xi\sup_t |v_\xi(t)|^2
 \le \|v(\inf I)\|_2^2+2\sup_t\|v(t)\|_2\int_I\|\dot v(t)\|_2\,dt .
\end{equation}

Fix the types and numerical labels of the inputs. The remaining
contractions over $S$ give an $\ell^2$ vector $V(t)$ bounded by
a constant times the product of the three Hilbert norms. This
continues to hold when one factor is differentiated, so
$\sup_I\|V\|_2+\int_I\|\dot V\|_2\lesssim N^{1/100}$ by
\eqref{dot-reg}. For $\Omega$ equal to \eqref{fast-phase} with
$|\Omega|\ge R$ we have
\[
 \int_{\inf I}^t e^{i\Omega r}V(r)\,dr
 =\left.\frac{e^{i\Omega r}}{i\Omega}V(r)\right|_{\inf I}^t
   -\int_{\inf I}^t \frac{e^{i\Omega r}}{i\Omega}\dot V(r)\,dr .
\]
There are at most $C N^{12}$ numerical assignments by
\eqref{truncs}. Summing absolutely, their combined primitive
has $\ell^2$ supremum at most $C N^{14}/R$ and integral of the
$\ell^2$ norm of its derivative at most $C N^{14}$.
Equation \eqref{coord-sup} bounds the sum of its squared
coefficient suprema by $C N^{28}/R$. Hence \eqref{v-interp} gives
$O(N^{14}R^{-1/4})$ in $\Vnorm$. The output frequencies are
smaller than $L'$, so this is also the $F_{L'}^2$ bound.

\subsection*{Additional resonances}
It remains to compare the terms satisfying \eqref{fast-res}.
For the terms governed by the circle pairings, each axis with
an atom contributes zero to the coefficients of $R^2$ and $R$.
The old axes keep their phases. For three pure $J\times J$
inputs the replacement in the model uses exactly $p\cdot q=0$
and $r=s=0$. Thus
every model term occurs in the target, including its phase.
We estimate the additional terms at each time. Their outputs are
again below $L'$, so a bound in $\ell^2$ controls the primitive
in $\Vnorm$ by integration.

Fix all input types and old labels, at a cost of $O(N^{6\delta})$
choices. Put $D=\lceil N^{1+\delta}\rceil$ and let $r_x,r_y$ be
the numbers of nonzero high inputs on the two axes. For a fixed
assignment of high labels the $\ell^2$ norm over the remaining
atomic outputs is bounded by
\begin{equation}\label{one-cost}
 C N^{-(r_x+r_y)/2+3\eta}.
\end{equation}
Indeed \eqref{reg-diff} gives one factor $N^{-1/2}$ per specified
high label, using the mixed difference when two labels belong to
one input. The sums over $S$ are bounded contractions.
For distinct high outputs $z=h_4$ the target supports are
disjoint. In an ordinary coordinate the output is $Rz_i+l_{4,i}$
with $l_{4,i}$ fixed, and an $S$ output forces $z_i=0$.
We therefore need the $\ell^2_z$ norm of the number of additional
assignments at $z$.

\smallskip\noindent
\emph{Nonzero products.}
Suppose $p_xq_x=-p_yq_y\ne0$. In either coordinate write
$(a,b,c)$ for the three high inputs, $z=a-b+c$ for the output
in that coordinate and $M=(a-b)(c-b)$. Neither coordinate is
paired. For fixed $z,M$ the number of choices is
$O_\sigma(D^\sigma)$ for any fixed $\sigma>0$. In fact if
$M=uv$, then $b=z-u-v$, $a=z-v$, $c=z-u$. Here
$0<|M|\le4D^2$. For a sufficiently large prime $p$ occurring
with exponent $e$ we have $e+1\le2^e\le p^{\sigma e/2}$.
For each of the finitely many smaller primes use
$\sup_e(e+1)p^{-\sigma e/2}<\infty$. Multiplying and allowing
both signs proves the divisor estimate.

With $r$ nonzero inputs on one axis and $z$ fixed there are
$O(D^{r-1})$ choices before fixing the product. Choose the axis
with fewer nonzero inputs first. Its product fixes the product
on the other axis, so the maximum multiplicity is
$O_\sigma(D^{\min(r_x,r_y)-1+\sigma})$. There are $O(D^2)$ output
pairs. If $r_x\ne r_y$, taking the square root of this number
and using \eqref{one-cost} saves at least a half power up to the
small losses.

For equal counts, a single nonzero input must be in the middle
slot for the product to be nonzero. The two products would then
both be positive squares. If $r_x=r_y=2$, in each coordinate
the position of the zero input fixes $b$ once the two differences
are known, even without fixing $z$. Summing over $O(D^2)$ possible
products, the total multiplicity is $O_\sigma(D^{2+2\sigma})$.
The squared $\ell^2$ norm is bounded by this total times the
maximum $O_\sigma(D^{1+\sigma})$. Thus the norm is at most
$C_\sigma D^{3/2+2\sigma}$. Finally $r_x=r_y=3$ gives only pure
$J\times J$ inputs, already included in the resonant average, even
when an output coordinate is zero.

\smallskip\noindent
\emph{Zero products.}
Suppose $p_iq_i=0$ on each axis, so $a=b$ or $c=b$. In one
coordinate there are four possibilities.
\begin{itemize}
\item With no high input we keep the old or $S$ rule.
\item With one high input it occupies a positive slot and equals
the high output. The model requires equality of the two remaining
low labels.
\item With two high inputs a positive and a negative one agree.
The remaining input supplies the output.
\item With three high inputs the output is high. The two matchings
are precisely the circle matchings and their intersection counts
once.
\end{itemize}
When an $S$ atom occurs all required equalities already hold.
In the single-high case with two ordinary low inputs, let $d_i$
be their signed difference in the output. The contribution to
$p\cdot s+q\cdot r$ is $z_i d_i$. For instance if $a\ne0$ and
$b=c=0$ we have $p_i=a=z_i$, $q_i=0$ and
$s_i=l_{3,i}-l_{2,i}=d_i$. Interchanging the positive slots
gives the other possibility. The three other cases contribute
zero, since either the high differences vanish or the matched
high pair has zero low parts.

A disagreement has $d_i\ne0$ and $z_i\ne0$ by \eqref{truncs}.
Thus cancellation requires a single high input and a disagreement
in \emph{both} coordinates. The relation $z_xd_x+z_yd_y=0$
allows $O(D)$ output pairs, each of bounded multiplicity because
the types and low labels are fixed. The resulting cost $O(D^{1/2})$
combines with \eqref{one-cost} to give the same saving. In the
absence of disagreement the term, with remaining phase
$2r\cdot s$, is exactly the one from treating the $J$ labels as
atoms. For three pure high inputs the paired and unpaired cases
together give the full resonance. This comparison uses indicators
of tuples and counts no repeated index twice.

Set $\sigma=\delta$ in the divisor bound. For example the case
$(2,2)$ costs at most
$C N^{6\delta-2+3\eta}D^{3/2+2\delta}$.
In the unequal cases $\min(r_x,r_y)\le2$ and
$(r_x+r_y)/2\ge\min(r_x,r_y)+1/2$. With the same old label cost
all the discarded terms together are therefore $O(N^{-2/5})$.
Adding the truncation and large-phase errors proves the desired
$N^{-1/5}$ estimate for the integral of \eqref{eq:defect}.

\subsection*{Iteration in the target equation}
Subdivide $[0,T]$ into intervals of length $1/\log L'$ except
possibly the last. Let $e$ be the initial $f_{L'}^2$ discrepancy
on one of them. In the integral equation for
$Z-\mathcal I_N X$ the prescribed entries cancel. The inhomogeneous
terms are bounded by $e+N^{-1/5}$ in $F_{L'}^2$. The remaining
cubic difference has Lipschitz constant bounded by a constant
times the square of the sum of the approximate norm, the
prescribed norm and the radius for the difference. These are
small by \eqref{reg-bounds} and Proposition~\ref{prop:short}
provided $e$ is small. Contraction gives a bound
$C_0(e+N^{-1/5})$, with $C_0$ absolute, both on the interval and
for the next initial discrepancy.

The initial error is at most $N^{-9/50}$. Decrease $T$ so that
$(2+2C_0)^{2+T\log L'}\le N^{1/20}$ for large $N$. Iterating the
preceding inequality bounds each interval error by
$N^{1/20}(N^{-9/50}+N^{-1/5})\le N^{-1/10}$. This justifies
each contraction and proves \eqref{single-error} together with
the stronger interval bound. For fixed $L'$ we also have
uniqueness among paths of this regularity. Indeed the control
of the absolute sums over old labels in Lemma~\ref{lem:reg}
gives a locally Lipschitz vector field in the norm with two
old moments. In each product put the output weight on one input
in $\ell^2$ and sum the other two in $\ell^1$ over old labels,
using the Hilbert space contractions on atomic indices. This
gives uniqueness by the integral equation.

When $S=\varnothing$ the solution for smooth data agrees with
the smooth flow after \eqref{gauge}. Indeed for fixed $L'$,
$f_{L'}^2$ embeds in $H^2$ on ordinary indices. The algebra
property and the integral equation give uniqueness in $C_tH^2$.
For $s\ge2$ distributing the Fourier weight and using
$\|\wh u\|_{\ell^1}\lesssim\|u\|_{H^2}$ gives
$\||u|^2u\|_{H^s}\lesssim_s\|u\|_{H^2}^2\|u\|_{H^s}$.
Gronwall's inequality gives persistence of higher regularity.
\end{proof}

\section{A continuous profile for one discrete block}\label{sec:ext}

The comparison in Proposition~\ref{prop:reduce} separates a lattice
of frequencies. We now have to follow an instability \emph{within}
that lattice, starting from a perturbation so small that the
quadrature error may exceed it. We will keep the part of the
error that respects the signed rotation as a function of the
profile. The remaining error will be estimated along the solution.
For this purpose we extend the output labels of the block to real
variables and keep all internal matrix indices discrete.

\subsection{The extension equations}
Take the discrete solution $X$ of Lemma~\ref{lem:reg}. In this
section $0<a\le1$, $\lambda=\coeff a^2\log N$ and
\begin{equation}\label{ext-range}
 \lambda\to\infty,\qquad a=\lambda^{-\beta},\qquad \beta>1/2
 \quad\text{fixed}.
\end{equation}
Write $\tau=\lambda t$, $r_n=n/N$, and work on
$0\le\tau\le C_1\log\lambda$ for a fixed $C_1>0$. This is contained
in $0\le t\le T$ for large $N$. We prescribe the initial arrays by
the following relations at time zero and seek functions satisfying
them throughout the window,
\begin{align}
 A_{nk}(t)&=\frac{a}{N}e^{-i\omega \tau}v(\tau,r_n,r_k),\label{ext-A}\\
 B_{n\alpha}(t)&=N^{-1/2}\mathsf b_\alpha(t,r_n),\qquad
 C_{\alpha n}(t)=N^{-1/2}\mathsf c_\alpha(t,r_n),\label{ext-BC}\\
 \mathsf b(0,r)&=g(r)b_0,\qquad
 \mathsf c(0,r)=-g(r)b_0,\qquad
 b_0\in\ell^2(\Z\sqcup S;\R),\quad \|b_0\|_2\le C a .
 \label{ext-init}
\end{align}
Here $v(0)$ is a linear combination of $Q,G,\vphi_4$ with uniformly
bounded coefficients. We call $\mathsf b,\mathsf c$ the links.
The index $\alpha\in\Z\sqcup S$ always retains its discrete meaning.

We specify the equations before proving that the sample identities
persist. Keep the discrete path $X$ fixed. In the internal resonance
use \eqref{lattice-op}. For each other term replace an uncontracted
$J$ row or column by its real variable, using
\eqref{ext-A}--\eqref{ext-BC} and dividing by the scale of the output.
An entry with one free variable and one contracted $J$ index uses
the extended function sampled in its contracted argument. An entry
with no free $J$ variable uses the given path, even when a summation
index happens to equal the numerical output label.

For example, set $\mu_N=N^{-1}\sum_{n\in\Z}\delta_{r_n}$, with
$\delta_r$ the point mass at $r$, and put
$\mathsf b^{\rm in}_\alpha(t,r_n)=\sqrt N B_{n\alpha}(t)$.
In the profile equation, after removal of the prefactor in
\eqref{ext-A} and before division by $\lambda$, the term $BB^*A$ is
\begin{equation}\label{ext-product}
 \int\sum_\alpha\mathsf b_\alpha(t,x)
      \ol{\mathsf b^{\rm in}_\alpha(t,r)}\,v(\tau,r,y)\dd\mu_N(r).
\end{equation}
Its diagonal subtraction is
$N^{-1}\|\mathsf b(t,x)\|_2^2v(\tau,x,y)$. Writing
$\mathsf c^{\rm in}_\alpha(t,r_n)=\sqrt N C_{\alpha n}(t)$,
the term $AC^*C$ is
\[
 \int v(\tau,x,r)\sum_\alpha
 \ol{\mathsf c^{\rm in}_\alpha(t,r)}\,\mathsf c_\alpha(t,y)\dd\mu_N(r)
\]
with subtraction $N^{-1}\|\mathsf c(t,y)\|_2^2v(\tau,x,y)$.
The remaining product $BY^*C$ is
\[
 \frac{e^{i\omega\tau}}{a}
       \sum_{\alpha,\ell}\mathsf b_\alpha(t,x)
       \ol{Y_{\ell\alpha}(t)}\mathsf c_\ell(t,y).
\]
All these matrix terms carry the factor $2/\lambda$ in
$i\partial_\tau v$. The pointwise cubic gives
$-a^2N^{-2}|v|^2v/\lambda$. By the sampling identity after
\eqref{lattice-op} the internal sum has coefficient
$\coeff a^2\log N/\lambda=1$, so the remaining part of this
equation is $\cR_N(v)-\omega v$.

\subsection{Equations on a row and a column}
For the link equations temporarily put the old indices first,
writing $X=\left(\begin{smallmatrix}u&b\\c&d_1\end{smallmatrix}\right)$,
where $d_1$ is indexed by $(J\sqcup S)^2$. The letters $u(x,y)$,
$c_i(y)$ and $b_\delta(x)$ denote the corresponding waves at time
$t$, with the ordinary variables now on $\T$. The same letters in
matrix products denote interaction coefficients. Let $P_y^*$ extract
the coefficients in the basis $e^{iky-itk^2}$.
For $i\in J$ the old part of row $i$ satisfies
\begin{align}
 i\dot c_i={}&P_y^*\big[(2V(y)-|c_i(y)|^2)c_i(y)\big]\nonumber\\
 &+2\left(d_1 b^*u+d_1d_1^* c-\diag(d_1d_1^*)c\right)_i,\label{eq:row}\\
 V(y)={}&\int_\T |u(x,y)|^2\dd x-\|u\|_2^2+
    \sum_{\ell\in J\sqcup S}|c_\ell(y)|^2-\|c\|_2^2 .\nonumber
\end{align}
Here $V$ denotes the real row potential, local to these equations.

To verify the formula, write $P_tX=U+\sum_\delta V_\delta w_\delta$
with
\[
 U=u(x,y)+\sum_i z_i c_i(y),\qquad
 V_\delta=b_\delta(x)+\sum_i z_i(d_1)_{i\delta}.
\]
Averaging the cubic in the $w$ variables leaves
$|U|^2U+2\sum_\delta|V_\delta|^2U$. In the first term, extraction
of $z_i$ and averaging in $x$ give
\[
 2\Big(\int |u(x,y)|^2\,dx+\sum_\ell|c_\ell(y)|^2\Big)c_i(y)
       -|c_i(y)|^2c_i(y).
\]
In the second term the matching of the two factors from
$V_\delta$ gives $2(\|b\|_2^2+\|d_1\|_2^2)c_i$.
Matching a row from $V_\delta$ with the output instead gives
$2(d_1b^*u+d_1d_1^*c)_i$ after extraction in $y$. When all the
atomic rows in these two matchings coincide, we have counted the
same choice twice, hence $-2(\diag(d_1d_1^*)c)_i$.
The mass subtraction cancels the constant from the second term
and removes the two means in $V$. This gives \eqref{eq:row}.
Transposing $X$ and exchanging $x,y$ gives the equation for the
old part $b_\delta$ of a column. In column notation it reads
\[
 \begin{split}
 i\dot b_\delta
   &=P_x^*\big[(2V^{\rm tr}(x)-|b_\delta(x)|^2)b_\delta(x)\big]\\
   &\quad+2\big(u c^* d_1+b d_1^*d_1-b\diag(d_1^*d_1)\big)_{\cdot\delta},\\
 V^{\rm tr}(x)
   &=\int_\T |u(x,y)|^2\dd y-\|u\|_2^2+
      \sum_{\ell\in J\sqcup S}|b_\ell(x)|^2-\|b\|_2^2 .
 \end{split}
\]
Here $P_x^*$ extracts the interaction coefficients in $x$.
These formulas also apply on the discrete blocks
$S\times\Z,\Z\times S$. For $JS,SJ$ both outputs are atomic, so
\eqref{axial} applies.

In the extension of \eqref{eq:row}, $c_i$ becomes the old part
of $N^{-1/2}\mathsf b(t,r)$, whereas the potential and all internal
contractions still use $X$. Consequently the self-interaction of
the rescaled old row carries the coefficient $-N^{-1}$. The $i$th
row of $d_1$, multiplied by $\sqrt N$, is
\[
 \left(\frac{a e^{-i\omega\tau}}{\sqrt N}\,v(\tau,r,r_n)\right)_{n\in J},
 \qquad (\mathsf b_\alpha(t,r))_{\alpha\in S}.
\]
For $d_1d_1^*c$ multiply this row by the given matrix $d_1^*c$.
For $\diag(d_1d_1^*)c$ multiply the rescaled old row by $1/N$
times the squared norm of the displayed row.

Denote the entire rescaled free row at $x\in\R$ by $\mathsf r_x$,
in the order $\Z,J,S$. Its old part is $\mathsf b_\Z(t,x)$
and its other two parts are the preceding display at $r=x$.
For $\alpha\in S$, \eqref{axial} gives
\begin{align*}
 i\partial_t\mathsf b_\alpha(t,x)
 &=2(\mathsf{r}_x X^*X)_\alpha-2(X^*X)_{\alpha\alpha}\mathsf b_\alpha(t,x)\\
 &\quad+N^{-1}\big(|\mathsf b_\alpha(t,x)|^2-2\|\mathsf{r}_x\|_2^2\big)
             \mathsf b_\alpha(t,x).
\end{align*}
Both occurrences of $X$ on the right are fixed. For the column
equation replace the row by the corresponding row of $X^{\mathsf T}$
and interchange the two links, using $v(\tau,r_n,r)$ in the
$J$ part. This defines the extension by integral equations whose
coefficients come from the discrete solution. The discrete solution
itself solves the equations restricted to the mesh. We prove
uniqueness there after constructing the extension.

\subsection{The coefficients in the link equations}
Assume that the prescribed submatrix has norm at most $C a$
throughout $[0,T]$ and $X_{S\Z}(0)=X_{\Z S}(0)=0$. For the old
wave in \eqref{eq:row} assume also that on every subinterval $I$
of the window, of physical length $l$,
\begin{equation}\label{one-axis}
 \|u\|_{L^4_{t,y}(I\times\T;L^2_x)}
   +\|u\|_{L^4_{t,x}(I\times\T;L^2_y)}\le C l^{1/8}.
\end{equation}
We will prove \eqref{one-axis} in Section~\ref{sec:chain} using
only the discrete comparison. Its role here is to allow estimates
over the whole window despite the much shorter intervals in
Lemma~\ref{lem:reg}.

\begin{lemma}\label{lem:row-mass}
Under the discrete initial and size assumptions just stated,
\begin{equation}\label{small-S}
 \|X_{S\Z}(t)\|_2+\|X_{\Z S}(t)\|_2\lesssim a^2 t,
 \qquad 0\le t\le T.
\end{equation}
This estimate is independent of \eqref{one-axis}. With that additional
assumption the real potential $V$ in \eqref{eq:row} and its transposed
counterpart $V^{\rm tr}$ satisfy
\begin{equation}\label{V-small}
 \|V\|_{L^2(I\times\T)}+\|V^{\rm tr}\|_{L^2(I\times\T)}
 \lesssim l^{1/4}
\end{equation}
on every subinterval of the window.
\end{lemma}
\begin{proof}
Let $E(t)$ be the left side of \eqref{small-S}. Sampling the
initial profiles gives norm $O(a)$ for the group of $J$ rows and
also for the group of $J$ columns, since the Gaussian times any of
the fixed polynomials has bounded rescaled square sums. These
bounds persist by Lemma~\ref{lem:mass}. Adding the prescribed block
and separating the remaining old entries gives
\[
 \|d_1\|_2\lesssim a,\qquad \|b\|_2+\|c\|_2\lesssim a+E(t).
\]
Pair the equations for the $S$ rows of $c$ with those rows.
The multiplication inside $P_y^*$ is real, so its pairing has
zero imaginary part. The displayed bounds and the uniform mass
bound for $u$ control the $\ell^2$ norm of the matrix products by
$C a(a+E(t))$. The transposed equations give the same estimate
for the $S$ columns of $b$. Taking the derivative of each squared
norm with a positive constant added under the square root, then
integrating and sending this constant to zero, gives
\[
 E(t)\lesssim \int_0^t a(a+E(r))\dd r .
\]
Gronwall's inequality proves \eqref{small-S} without using
\eqref{one-axis}.

We now have $\|b\|_2+\|c\|_2\lesssim a$. On a subinterval $I'$
of length at most $h=1/\log(N^2)$, use \eqref{variation-dual} in
\eqref{eq:row}. For the potential terms apply \eqref{one-d} to
the link, the test and both factors of the potential, with
\eqref{reg-bounds} on the latter two. For the self-interaction
the same four-factor estimate on each row is summable by
Cauchy--Schwarz. The matrix products have $\ell^2$ norm $O(a^2)$
and can be integrated directly. Hence
\[
 \|c\|_{\Vnorm(I')}
 \le C a + C |I'|^{1/2}\|c\|_{\Vnorm(I')}+C |I'| a^2 .
\]
For large $N$ we absorb the middle term. The transposed equation
gives the same $O(a)$ bound for $b$ in $\Vnorm(I')$.
Partition $I$ into pieces of length $h$ and a possible shorter
piece. Estimate \eqref{one-d} gives a fourth-power sum bounded by
$C a^4(l^{1/2}+l h^{-1/2})$. Thus
\[
 \left\|\left(\sum_i |c_i(y)|^2\right)^{1/2}
          \right\|_{L^4_{t,y}(I\times\T)}
 \lesssim a\big(l^{1/8}+l^{1/4}h^{-1/8}\big)
 \lesssim l^{1/8},
\]
because $a(\log N)^{1/8}=O(\lambda^{(1-6\beta)/8})$ and $l\le1$.
The column waves obey the same bound. Squaring and using
\eqref{one-axis} for the old wave proves \eqref{V-small}, since
the two means in each potential cost at most $C l^{1/2}$ in $L^2$.
\end{proof}

\subsection{Mixed norms and continuation of the extension}
Some products use the profile on lines parallel to the axes. To
estimate them without spending an extra derivative at top order,
let $\|v\|_{s,N}^{+}$ be the sum of $\|v\|_s$ and the norms
\[
 \|x^p\partial_x^q v(x,y)\|_{L^2(dx\,d\mu_N(y))},\qquad
 \|y^p\partial_y^q v(x,y)\|_{L^2(d\mu_N(x)\,dy)},\qquad p+q\le s .
\]
Here $p,q$ are nonnegative integers. For a link the subscript
$s,H$ denotes the one-dimensional harmonic norm with values in
the Hilbert space of the remaining indices. We use
\begin{equation}\label{sample}
 \|F\|_{L^2(d\mu_N)}\le C(\|F\|_{L^2(dx)}+
 N^{-1}\|\partial_x F\|_{L^2(dx)})
\end{equation}
also for Hilbert values. Indeed, on each interval
$[r_n,r_{n+1}]$ write $F(r_n)$ as $F(x)$ minus the integral of
$F'$ from $r_n$ to $x$, square, average in $x$ and sum with
weight $N^{-1}$. Applying this to the tangential derivatives gives
$\|v\|_{m,N}^{+}\lesssim\|v\|_m+N^{-1}\|v\|_{m'}$.
Two applications control a double sample in $L^2(d\mu_N\,d\mu_N)$
by the ordinary harmonic norm $\|v\|_2$.

The lattice operator satisfies
\begin{equation}\label{mixed-tame}
 \|\cR_N(v)\|_{m',N}^{+}\lesssim \|v\|_m^2\|v\|_{m',N}^{+}.
\end{equation}
For the mixed terms apply the proof of Lemma~\ref{lem:quadrature}
using derivatives and weights only in the continuous variable.
Each translation by a lattice vector divided by $N$ preserves
$dx\,d\mu_N(y)$ and $d\mu_N(x)\,dy$. The row and column bounds
use suprema over the original plane, so we may calculate those
suprema in rotated coordinates without rotating the measure.
The two lower order factors still have pointwise bounds from
the ordinary $\cH^m$ norm. To justify the series, first keep only
finitely many translations. For a fixed direction the differentiated
sum is absolutely dominated by the positive operator of the row
and column estimate applied to the highest order factor.
Dominated convergence at each direction followed by the summable
shell bounds gives convergence in the mixed norms on smooth rapidly
decreasing inputs. The multilinear bounds then give the extension
by completion.

With these norms the lower order control needed for the profile
equation also controls the variation of the links in physical time.
\begin{lemma}\label{lem:ext}
Assume the hypotheses of Lemma~\ref{lem:row-mass}, including
\eqref{one-axis}. Fix $M>0$. For $N$ sufficiently large depending
on $M$ and the fixed parameters, the extension exists locally and
agrees with the discrete solution at the sample points. Within
$0\le\tau\le C_1\log\lambda$ it continues as long as
$\|v\|_m\le M$. On any initial subinterval with this bound it
satisfies
\begin{align}
 \|v(\tau)\|_{m',N}^{+}&\le C_M e^{C_M \tau},\label{ext-high}\\
 \|\mathsf b(t)-\mathsf b(0)\|_{m,H}+
 \|\mathsf c(t)-\mathsf c(0)\|_{m,H}
 &\le C_M a\sqrt t .\label{ext-freeze}
\end{align}
The constants can depend on $C_1,\beta$ and the fixed initial and
coefficient bounds.
\end{lemma}

\begin{proof}
For $v$ take the completion of Schwartz functions in
$\|\cdot\|_{m',N}^{+}$. A limit in this norm is determined by the
ordinary profile. Indeed \eqref{sample} identifies the traces of
order zero, and the tangential derivatives on each line of the
mesh are then determined as distributions. We use the corresponding
one-dimensional harmonic spaces for the two links. We impose no
polynomial weights on the old indices.

\smallskip\noindent
\emph{Link estimates.}
For $s=m,m'$ and an interval $I$ of physical length $l$, write
$U_s(I)$ for the sum of the two link norms obtained by taking
variation with values in $\cH^s(\R)$ and summing squares in the
remaining index. The summand for $\mathsf b$ is
\[
 \left(\sum_{\alpha\in\Z\sqcup S}
     \|\mathsf b_\alpha\|_{V(I;\cH^s(\R))}^2\right)^{1/2}.
\]
We use the Hilbert version of the harmonic norm here. This
quantity controls $\sup_I\|\mathsf b\|_{s,H}$, with the analogous
bound for $\mathsf c$. In all estimates a slot with no free
$J$ label uses the known path and Lemma~\ref{lem:reg}.
A contracted $J$ argument of a factor with a free variable uses
the mixed norm, and a double sample without derivatives uses
\eqref{sample}. Thus these estimates apply to the iterates before
we have identified their samples.

For the $2V c_i$ term after rescaling, apply
\eqref{variation-dual} with Hilbert values. Since $V$ is independent
of the real row variable, the harmonic norm falls entirely on
the link. Use \eqref{V-small} on the potential and \eqref{one-d}
on the link and the test. The resulting bound for the primitive is
$C l^{1/4} l^{1/8}l^{1/8}U_s(I)=C l^{1/2}U_s(I)$.
For the self-interaction the bound is
\[
 C l^{1/2} N^{-1} U_m(I)^2 U_s(I).
\]
Indeed at each $(t,y)$ distribute the weights and derivatives of
the real variable among the three factors. At most one order exceeds
$28$, so the two factors of lower order are bounded in the real
variable by one-dimensional Sobolev embedding. Apply \eqref{one-d}
to the resulting three norms and the test. The column calculation
uses $V^{\rm tr}$ and the old variable $x$ in place of $y$.
For these primitives we may first truncate the old labels of the
links. Their $\ell^2 V$ tails tend to zero and the polarized
estimates make the primitives Cauchy. The potential remains fixed
in $L^2$. Finite output tests give a uniform bound for every finite
sum of squared variations, and integration gives continuous
individual coefficients. This defines the primitive with no extra
old regularity.

All other link terms are matrix products. The order $s$ norm
of $\mathsf r_x$ in the real variable, with values in the remaining
indices, is at most
\[
 C\big(a\|v\|_{s,N}^{+}+\|\mathsf b\|_{s,H}\big).
\]
For columns use $\mathsf c$. A matrix without a free variable
costs at most its Hilbert--Schmidt norm. A diagonal subtraction
at a free index is $N^{-1}$ times the squared norm of a rescaled
row or column times the corresponding rescaled entry.
Differentiating the Hilbert inner product and putting the two
factors of lower order in $L^\infty$ in the real variable gives
the order $s$ row norm times the square of the order $m$ row norm,
with the factor $N^{-1}$. The diagonal at the other index is
evaluated on the discrete path. Under the temporary bounds
$\sup_I\|v\|_{m,N}^{+}\le C(M+1)$ and $U_m(I)\le C'a$, the
matrix terms therefore have primitive bounded by
$C_M l(a\sup_I\|v\|_{s,N}^{+}+U_s(I))$. We allow dependence on
the fixed constants in these temporary bounds. Here and below
Minkowski's inequality bounds the variation of a primitive by
the time integral of the corresponding Hilbert norm.

Denoting by $U_s^{\rm inc}(I)$ the same norm after subtracting
the two link values at the left endpoint, we have proved
\begin{equation}\label{ext-step}
 U_s^{\rm inc}(I)\le C_M l^{1/2}U_s(I)
     +C_M l a \sup_I\|v\|_{s,N}^{+},\qquad s=m,m'.
\end{equation}
Polarization gives local Lipschitz bounds with the same time
factors, $l^{1/2}$ for the wave estimates and $l$ for the matrix
products.

\smallskip\noindent
\emph{Profile estimates.}
In $BY^*C$ the variables are separate. Before time rescaling
the bound is a product of link norms times $\|Y\|_2/a$.
At order $m'$ only one link can require more than $28$ orders.
In $BB^*A$ the first variable belongs to a row of $B$ and the
second to a column of $A$. For example, the $L^2(dx\,dy)$ norm
after applying $x^p\partial_x^q y^u\partial_y^w$ to
\eqref{ext-product} is bounded by
\begin{align*}
 &\|x^p\partial_x^q\mathsf b\|_{L^2_x\ell^2_\alpha}
 \|\mathsf b^{\rm in}\|_{L^2(d\mu_N)\ell^2_\alpha}
 \|y^u\partial_y^w v(r,y)\|_{L^2(d\mu_N(r)\,dy)}.
\end{align*}
This is the Hilbert--Schmidt bound on a product of three
operators. The middle norm equals $\|B\|_2$. If
$p+q+u+w\le m'$ at most one end factor needs more than $28$
orders. If $x$ is sampled, the link is estimated by
\eqref{sample} at order zero and the other end uses the mixed
norm. If $y$ is sampled, $v$ needs only its double sample. In
$AC^*C$ the continuous column variable belongs to $\mathsf c$
and the row variable to $v$, so the same two sampling bounds
apply with roles interchanged.

For a diagonal multiplier depending on $x$, put it in
$L^\infty_x$ when its order is at most $28$. For higher orders
put it in $L^2_x$ and estimate the remaining factor in
$L^\infty_x L^2_y$ by one-dimensional Sobolev embedding, with
$d\mu_N(y)$ allowed in the second variable. When $x$ is sampled
there are no derivatives on this multiplier and its supremum on
the mesh suffices. The multiplier in $y$ uses these bounds with
the variables exchanged. For $a^2N^{-2}|v|^2v$ take the largest
order in the required $L^2$ measure and use the ordinary $\cH^m$
embedding on the other two factors. Combining these estimates
with \eqref{mixed-tame} gives
\begin{equation}\label{ext-der}
 \|\partial_\tau v\|_{m',N}^{+}\le C_M
 \big(1+\|v\|_{m',N}^{+}+a^{-1}U_{m'}(I)\big)
\end{equation}
under the same temporary bounds. For instance in $BY^*C$ the
low order link gives $O_M(a)$, offsetting $1/a$ before the time
division, and $a^{-1}\ge1$ in \eqref{ext-der}.

For fixed $N$ work in the product of continuous paths with values
in the completed profile space and continuous link paths with
finite $U_{m'}(I)$. To see that the matrix terms take values in the indicated
completions, first truncate the matrices and use Schwartz
functions in the free variables. The products then belong to
the same Schwartz spaces. The preceding bounds pass to the
limit by approximation of the free factors and convergence of
the matrix truncations in Hilbert--Schmidt norm.
For the local existence argument the polarized estimates on any
bounded ball have finite coefficients at fixed $N$, and the
integral equations supply the factors $l^{1/2},l$ or $\lambda l$.
Taking $l$ sufficiently small therefore gives a contraction on
a closed ball about the initial functions.

\smallskip\noindent
\emph{Identification of the samples.}
Restrict these integral equations to the mesh. The given discrete
path solves the same system with the same fixed coefficients. We check uniqueness in spaces containing
both solutions. The profiles are continuous with two polynomial
moments in the two $J$ indices, by \eqref{sample} with weights
and by \eqref{reg-bounds}, respectively. For the links take
$\ell^2 V$ with two moments in the one $J$ index. At a fixed
remaining scalar index apply
\[
 \sup_r\la r\ra^4|F(r)|\lesssim\|F\|_{\cH^m(\R)}
\]
to every increment and the left value. At $r_n$ this gives
a factor $\la n/N\ra^{-4}$ in the variation estimate, even for
partitions chosen independently at each grid point. For fixed
$N$, $\sum_n\la n\ra^4\la n/N\ra^{-8}<\infty$. The discrete
links have the corresponding bounds by \eqref{reg-bounds}.

For uniqueness, the absolute value of the resonant cubic is
bounded by an ordinary threefold convolution with reflection in
the middle slot. The space $\ell^2_2(\Z^2)$, with weight
$\la k\ra^2$, is a convolution algebra by its embedding into
$\ell^1$ and distribution of the weight. For the link terms
with an old variable use the $l^{1/2}$ bound from
\eqref{eq:row} on each discrete row and sum the weighted squares,
using the supremum of the lower order row norms for repeated
factors. Matrix products are integrated in $\ell^2$. A weight
in a free row or column falls on that outer row or column,
leaving only unweighted internal contractions. The difference
of two solutions with equal initial values is therefore bounded
on bounded balls by $C_N(l^{1/2}+l)$ times its norm. Subdivision
proves equality. In particular we may now use the bounds from
Lemma~\ref{lem:mass} on the samples throughout the interval of
existence.

\smallskip\noindent
\emph{Continuation.}
Set $M_s(t)=\sup_{0\le\sigma\le\lambda t}\|v(\sigma)\|_{s,N}^{+}$
and use \eqref{ext-step} on $I=[0,t]$. Since
$t\le C_1\log\lambda/\lambda$, the term $C_M\sqrt t\,U_s$
can be absorbed, giving
\[
 U_s([0,t])\le (1+C_M\sqrt t) U_s(\{0\}) + C_M t a M_s(t).
\]
The initial link norms are $O(a)$ at both orders. At order $m$
this improves $U_m\le C'a$ for fixed sufficiently large $C'$
as long as $M_m(t)\le C(M+1)$. Returning to \eqref{ext-step}
gives \eqref{ext-freeze}. At order $m'$ it gives
$a^{-1}U_{m'}([0,t])\lesssim_M1+tM_{m'}(t)$.
Apply \eqref{ext-der} with the right endpoint varying. We obtain
\[
 M_{m'}(t)\le C_M+C_M\int_0^{\lambda t}
              (1+M_{m'}(r/\lambda))\,dr .
\]
Gronwall's inequality proves \eqref{ext-high}. Since
$\log N=\lambda^{1+2\beta}/\coeff$,
$N^{-1}C_M e^{C_M C_1\log\lambda}=o(1)$. By \eqref{sample}
the ordinary bound $\|v\|_m\le M$ therefore improves the temporary
mixed bound with $C$ chosen sufficiently large.
Both bounds start at the smooth initial functions and persist by
continuity of the restricted norms. For each fixed $N$ all norms
used for local continuation are now bounded, and a finite
concatenation preserves the variation space. Uniqueness joins the
local paths up to the end of the window or the first exit from
the ordinary ball.
\end{proof}

\subsection{The forcing from the other blocks}
In this subsection $P_x,P_y$ denote the orthogonal projections
onto $g$ in the indicated real variable, tensored with the
identity in the other. The coefficient maps on $\T$ in the
row and column equations will no longer be needed. Put $\epsilon=a^2/\lambda$.
After replacing the links by their initial values, two products
give these projections and a third gives a multiple of the
Gaussian. It is essential that the projections enter as a sum,
which commutes with the signed quarter turn.

\begin{corollary}\label{cor:vforcing}
Under the hypotheses of Lemma~\ref{lem:ext}, suppose in addition
there is a coordinate projection $P_0$ on $\ell^2(\Z\sqcup S)$ such
that, with $P_1=\id-P_0$, on the window
\begin{align}
 \|Y P_0\|_2+\|P_0Y\|_2&\le C_b a,\label{project-Y}\\
 \|P_1 b_0\|_2+\|B P_1\|_2+\|P_1 C\|_2&\le C_b a^2.\label{project-links}
\end{align}
Then the equation for the
profile on every fixed bounded $\cH^m$ ball, on the time window of that
lemma, has the form
\begin{align}
 v'={}&-i(\cR(v)-\omega v)+D_N(v)
    +\frac{2i e^{i\omega\tau}}{a\lambda}
       \ol{\la Y(t),b_0\otimes b_0\ra}\,G + r(\tau),\label{ext-force}\\
 \|D_N\|_{\sup}+\Lip(D_N)&\le C_M\epsilon\log\lambda,\quad
 D_N(\rot_{\pi/2}v)=\rot_{\pi/2}D_N(v),\nonumber\\
 \|r(\tau)\|_m&\le C_{M,C_b}\epsilon\lambda^{-1/10}.\label{ext-D}
\end{align}
The prime denotes differentiation in $\tau$. Here $D_N$ is defined
on the ball and $r$ is an error along the path. All estimates are
valid up to a first exit from the ball.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:quadrature} with $K=\lambda^{C_2}$.
Choose $C_2/2>3C_M C_1+2+2\beta$ with $C_M$ from
\eqref{ext-high}. Then $2\le K\le N^{1/3}$ for large $\lambda$,
and \eqref{bulk} along the solution is
$O_M(\lambda^{-C_2/2+3C_M C_1})=O_M(\epsilon\lambda^{-1})$.
Since $(\log N)^{-1}=\coeff\epsilon$, \eqref{ends} gives both
a supremum and a Lipschitz bound $C_M\epsilon\log\lambda$ for
$E_{N,K}$ on the ball, by trilinearity.

In $BB^*A$ and $AC^*C$ replace the links by \eqref{ext-init}.
Each change costs $O_M(a^2\lambda^{-1}\sqrt t)$ in the profile
equation, by \eqref{ext-freeze} on the two link factors, using
\eqref{sample} also on the internal one. The remaining profile
factor is controlled in the lower mixed norm as proved above.

The product $BY^*C$ requires more care because of the divisor
$a\lambda$. Before division, the parts with at least one index
of $Y$ in $P_0$ cost $O_{M,C_b}(a^3\sqrt t)$ to replace.
Here \eqref{project-Y} gives $a$, the unchanged link gives $a$
and the difference of links gives $a\sqrt t$.
For $P_1 YP_1$ use the reverse sampling inequality
\[
 \|F\|_{L^2(dx)}\le C(\|F\|_{L^2(d\mu_N)}
             +N^{-1}\|F'\|_{L^2(dx)}).
\]
Indeed write $F(x)=F(r_n)+\int_{r_n}^x F'(r)\,dr$ on the mesh
interval and integrate the squared bound. Set
$b_1=P_1\mathsf b$ and $c_1=P_1\mathsf c$. Then
\begin{align*}
 \|b_1\|_{L^2_x\ell^2}+\|c_1\|_{L^2_y\ell^2}
     &\lesssim_{M,C_b} a^2,\\
 \|b_1\|_{m,H}+\|c_1\|_{m,H}
     &\lesssim_{M,C_b} a^2+a\sqrt t .
\end{align*}
For the first estimate the samples are controlled by consistency
and \eqref{project-links}, and the derivative term costs
$O_M(N^{-1}a)$. For the second use the initial bound in
\eqref{project-links} and \eqref{ext-freeze}. The separated
product $\sum_{\alpha,\ell}b_{1,\alpha}(x)
\ol{Y_{\ell\alpha}}c_{1,\ell}(y)$ has $\cH^m$ norm at most
\[
 C_m\|Y\|_2\big(
  \|b_1\|_{m,H}\|c_1\|_{L^2_y\ell^2}
   +\|b_1\|_{L^2_x\ell^2}\|c_1\|_{m,H}\big).
\]
In fact apply the matrix bound after distributing orders $p,q$
between the two variables, $p+q\le m$. Interpolation as in
\eqref{cr-harm} puts fractions $p/m,q/m$ on the two highest
norms. The weighted arithmetic--geometric mean inequality and domination of the
zero order norm by the higher norm give the displayed sum.
These bounds apply to the frozen links as well. Thus the product
and its frozen value on this part cost
$O_{M,C_b}(a^3(a+\sqrt t))$ in total. We have used the stronger
discrete bound for the restricted links only at order zero.
After division, $a+\sqrt t\lesssim\lambda^{-1/10}$ on the
window gives the error in \eqref{ext-D}.

The extra factors $N^{-1}$ in the diagonal subtractions and
$N^{-2}$ in the pointwise cubic absorb their contributions by
the same product estimates. In the frozen $BY^*C$ term the minus
sign of the column in \eqref{ext-init} combines with $-i$ to give
positive $i$. Since $b_0$ is real, the scalar is the conjugate
pairing in \eqref{ext-force}. The two other frozen products give
\[
 -\frac{2i}{\lambda}\|b_0\|_2^2(P_x+P_y)v
\]
up to $O_M(\epsilon\lambda^{-1})$. Indeed the error in replacing
a mesh sum by an integral is bounded by $N^{-1}$ times the $L^1$
norm of the first derivative of the integrand, by integration on
each cell. This remains true with values in the harmonic space of
the other variable. With the Schwartz factor $g$ the cost before
multiplication by $\|b_0\|_2^2/\lambda$ is at most
$C N^{-1}\|v\|_{m'}$, which suffices by \eqref{ext-high}.
The signed rotation interchanges $P_x$ and $P_y$ because $g$ is
even. Thus
\[
 D_N(v)=-i E_{N,K}(v)
       -\frac{2i}{\lambda}\|b_0\|_2^2(P_x+P_y)v
\]
has all the asserted properties on the ball. The other errors
have only been estimated along the given path, as required.
\end{proof}

\section{Transmission through a finite sequence of scales}\label{sec:chain}

We choose the rates first. The logarithm in the lattice sum will
allow the rates to grow geometrically even though the masses of
the blocks decrease. We will work with a finite last index $n$
and obtain estimates independent of $n$. This uniformity is needed
both to detect a fixed earlier block and to take limits of the
smooth solutions.

\subsection{Rates and observation windows}
Fix $\beta>1/2$. For the $L^2$ assertion one may use $\beta=3/4$.
Choose $\rho>0$ small with $I(\rho)\ne0$ as in \eqref{cr-transform},
and set $b=\rho^{-1}$. Require $\rho^{-(1+2\beta)}>10$.
All further smallness requirements on $\rho$ will be independent
of the magnitude of $I(\rho)$. For integer levels $j$ put
\begin{equation}\label{parameters}
 \begin{split}
 \lambda_j&=b^j,\qquad a_j=\lambda_j^{-\beta},\qquad
 \log N_j=\lambda_j/(\coeff a_j^2),\qquad R_j=\lceil N_j^P\rceil,\\
 d_j&=a_{j+1},\qquad \epsilon_j=a_j^2/\lambda_j,\qquad
 \mu_j=\frac{2d_j^2a_{j+1}}{a_j\lambda_j}=2\rho^{3\beta}\epsilon_j .
 \end{split}
\end{equation}
The widths $N_j$ are real and
$\log N_{j-1}/\log N_j=\rho^{1+2\beta}$. The times at which a
growing term reaches a fixed size in the rescaled variables will
be measured relative to
\begin{equation}\label{centers}
 S_j=\frac1\gamma\sum_{q=0}^\infty\rho^q
 \log\frac1{\mu_{j+q}\rho |p_*I(\rho)|}.
\end{equation}
The logarithm in the sum is affine in $j+q$ with positive slope,
so the series converges and $S_j$ is affine increasing in $j$.
Subtracting $\rho S_{j+1}$ and summing the geometric series give
\begin{equation}\label{center-rec}
 e^{\gamma(S_j-\rho S_{j+1})}\mu_j\rho |p_* I(\rho)|=1,\qquad
 \gamma S_j=\frac{\log(1/\epsilon_j)}{1-\rho}+O_\rho(1).
\end{equation}
Once $b$ is sufficiently large, for all sufficiently large $j$
we have
\begin{equation}\label{size-rel}
 \epsilon_j^{-1}=\lambda_j^{1+2\beta},\qquad
 e^{\gamma S_j}\le \epsilon_j^{-1}\lambda_j^{1/50},\qquad
 S_j+O(1)\le C_1\log\lambda_j
\end{equation}
where $C_1=2(1+2\beta)/\gamma$ and the additive constant may be
any fixed number. In fact the excess exponent of $\lambda_j$ in
$e^{\gamma S_j}/\epsilon_j^{-1}$ is
$(1+2\beta)\rho/(1-\rho)$. Take this less than $1/100$, then
increase $j$ to absorb the fixed factor. The choice $\beta>1/2$
ensures that
\begin{equation}\label{summable}
 a_j(\log N_j)^{1/4}
     =\coeff^{-1/4}\lambda_j^{(1-2\beta)/4}
\end{equation}
is summable in $j$. We work with $j_0\le j\le n$, increasing
$j_0$ after the fixed parameters are chosen. Throughout, constants
may depend on $\beta$.

\subsection{Initial blocks and links}
Let $J_j$ be disjoint copies of $\Z$, also disjoint from the old
indices. On $J_j$ set
\[
 g_j(k)=N_j^{-1/2}g(k/N_j),\qquad G_j=g_j\otimes g_j .
\]
Choose a unit complex number $\zeta_0$. The estimates will be
uniform in this phase. On the square of
$\Z\sqcup\bigsqcup_{j=j_0}^n J_j$ set all initial entries to
zero except for
\begin{align}
 A_j(0)_{kl}&=\frac{a_j}{N_j}
 \big[Q+\ind_{j=n}\un(\zeta_0 e^{-\kappa S_n})\big](k/N_j,l/N_j),
       &&\text{on }J_j\times J_j,\label{start-A}\\
 X_{J_j J_{j+1}}(0)&=d_j g_j\otimes g_{j+1},\qquad
 X_{J_{j+1}J_j}(0)=-d_j g_{j+1}\otimes g_j &&(j<n).\label{start-links}
\end{align}
Send every label $k\in J_j$ to $R_jk$, leaving old indices
unchanged, and sum entries with the same image. The resulting
Fourier coefficients define $f_n=f_{n,\zeta_0}$. They decay
rapidly for fixed $n$, so $f_n$ is smooth. Each diagonal block
has image of norm $O(a_j)$ by \eqref{sample}, and each link
has norm $O(d_j)$. The series with the term $\un$ omitted
therefore converges absolutely in $\ell^2$ in the sense of the
sum of the block norms. Denote its inverse Fourier transform
by $f$. The omitted terminal perturbation has norm at most
$C a_n e^{-\gamma S_n}$, so $f_{n,\zeta_0}\to f$ in $L^2$.

On the Fourier lattice let $\rot F(k,l)=-F(-l,k)$, the signed
quarter turn $\rot_{\pi/2}$. It fixes each diagonal block of
the limit and each pair of transposed links, by the opposite
signs in \eqref{start-links} and evenness of $g$. It descends
to $\rot f(x,y)=-f(-y,x)$ on the torus. Since
$\rot\un(c)=-\un(c)$, we have
\begin{equation}\label{sign-change}
 \rot f_{n,\zeta_0}= f_{n,-\zeta_0}.
\end{equation}

The widths $N_j$ also determine the logarithmic regularity
of $f$. For the lower bound we must rule out cancellation between
blocks after their labels are mapped to the same lattice.
\begin{remark}\label{rem:regularity}
The datum $f$ belongs to no positive order Sobolev space. More
precisely, for $\sigma\ge0$ we have
\[
 \sum_{\xi\in\Z^2}(\log(2+|\xi|))^{2\sigma}|\wh f(\xi)|^2<\infty
       \quad\Longleftrightarrow\quad \sigma<\beta/(1+2\beta) .
\]
For the upper bound, group the diagonal block at $j$ with its
two links to $j-1$. Each has weighted norm at most
$C_\sigma a_j(\log N_j)^\sigma$ by rapid decay in the sampled
variables and $R_j\le2N_j^P$. Indeed the logarithm at an image
frequency is bounded by $C_P\log N_j$ plus the logarithm of
one plus the size of the scaled arguments. The latter is absorbed
by the Gaussian. The resulting bound is a constant times
$\lambda_j^{-\beta+(1+2\beta)\sigma}$, summable in the stated
range. The same bound multiplied by $e^{-\gamma S_n}$ applies
at $j=n$ to the last perturbation. Thus $f_{n,\zeta_0}\to f$
in these spaces uniformly in $\zeta_0$.

For the reverse inequality use the disjoint squares
$[R_jN_j,2R_jN_j]^2$. The diagonal block has norm at least
$c a_j$ there by convergence of the Riemann sums of $|Q|^2$
on $[1,2]^2$. No coordinate from a larger level can enter the
square since $R_{j+1}>2R_jN_j$ and zero is excluded. Every
other remaining block has a coordinate from a level at most
$j-1$. One moment in that coordinate and summation of the
unweighted block bounds give a total contribution at most
$C R_{j-1}N_{j-1}/(R_jN_j)=o(a_j)$. Thus the squared weighted
norm dominates a positive multiple of
$\sum_{j\ {\rm large}} a_j^2(\log N_j)^{2\sigma}$. Its summands
do not tend to zero when $\sigma\ge\beta/(1+2\beta)$. Every
positive Sobolev norm controls every fixed logarithmic norm,
which proves the first assertion.
\end{remark}

\subsection{Descending construction of the discrete solutions}
Put $S^{>j}=\bigsqcup_{j<k\le n}J_k$. At level $j$ let $X^j$
solve $\cE^+(S^{>j},J_j)$ with the labels in all $J_l$, $l<j$,
already mapped to the ordinary frequencies $R_l k$ in the
initial array. Start at $j=n$ with no prescribed entries.
After constructing $X^j$, prescribe its entire submatrix on
$(J_j\sqcup S^{>j})^2$ in the next equation at $j-1$. These
entries at time zero agree with the initial array at that level.

We verify that Lemma~\ref{lem:reg} applies uniformly in this
descent. The group of rows and the group of columns meeting
$J_j$ have initial norms $O(a_j)$ by
\eqref{start-A}--\eqref{start-links}, and retain them by
Lemma~\ref{lem:mass}. Thus once the larger levels have been
constructed, the prescribed submatrix at level $j$ has norm
$O(\sum_{k>j}a_k)$ at every time. The free initial norm is
$O(\sum_{k\ge j_0}a_k)$ by addition of the block norms, so
both smallness conditions follow by increasing $j_0$.

For the word bound, on $J_j$ the rescaled moments multiply a
Schwartz function by its argument. A scaled first difference
is the sample of an average of its derivative over a translation
of length $1/N_j$. Iterating these formulas bounds the cost of
the words on the new labels uniformly in $j$. In contrast, an
old moment from $J_l$, $l<j$, costs at most $C R_l N_l$ per
order. Hence the bound for the initial words in \eqref{reg-assume}
is
\begin{equation}\label{initial-words}
 C_{H_0}\big(1+R_{j-1}N_{j-1}\big)^{H_0+5},
\end{equation}
with the parenthesis replaced by one if there is no lower level.
Indeed four extra moments in
$1+|\xi|_{\old}+|\xi|_{J_j}/N_j$ control $f_{N_j^2}^2$ by the
geometric tail estimate of Lemma~\ref{lem:reg}. We may estimate
each initial block before adding its image and sum the geometric
series of amplitudes. Require
$(P+2)(H_0+5)\rho^{1+2\beta}<\theta/2$ with $\theta$ from
Lemma~\ref{lem:reg}. Then \eqref{initial-words} is at most
$N_j^\theta$ for large $j_0$. We also impose the stronger fixed
condition \eqref{initial-extra} in Section~\ref{sec:global} for
the global argument.

Writing $X^{n+1}$ for the actual interaction solution
$\cE(\varnothing)$, Proposition~\ref{prop:reduce} gives
\begin{equation}\label{compare-chain}
 \sup_{[0,T]}\|X^{j+1}-\mathcal I_{N_j}X^j\|_2\le N_j^{-1/10},
 \quad j_0\le j\le n .
\end{equation}
At $j=n$ the comparison constructs $X^{n+1}$. At $j<n$ the
already constructed $X^{j+1}$, after regrouping, satisfies
precisely $\cE(S^{>j})$ with the path prescribed for $X^j$.
The target solution $Z$ in Proposition~\ref{prop:reduce} and
this regrouped $X^{j+1}$ thus have the same initial data and
prescribed path. Both have two moments in the old indices at
these fixed scales. Uniqueness in the proposition gives
$Z=X^{j+1}$, including the short-interval bounds for the error.

\subsection{Summing the ordinary waves}\label{sec:tel}
For $j_0\le j\le n+1$ let $U^j$ be the ordinary $\Z\times\Z$
block of $X^j$ and set
\[
 W^j(t,x)=\sum_{k\in\Z^2} U^j_k(t)e^{ik\cdot x-it|k|^2}.
\]
The dependence on $n$ is suppressed. We prove, for every fixed
$\sigma\ge0$ and $j\le n$, that
\begin{align}
 \|W^{j+1}-W^j\|_{C([0,T],\mathcal L^\sigma)}
 &\lesssim_\sigma a_j(\log N_j)^\sigma,\label{diff-mass}\\
 \|W^{j+1}-W^j\|_{L^4([0,T]\times\T^2)}
 &\lesssim a_j(\log N_j)^{1/4}.\label{diff-four}
\end{align}
The estimates use the small mass of the block being inserted,
also in the short-interval norm.

Let $P^{(j)}$ restrict to the union of the $J_j$ rows and columns.
For $L=N_j^2$ and $|I|\le1/\log L$ we have
\begin{equation}\label{current-short}
 \|P^{(j)}X^j\|_{F_L^2(I)}\lesssim a_j.
\end{equation}
Indeed the initial $f_L^2$ norm on $I$ is at most the row and
column mass bound plus $O(N_j^{-4+\eta})$ by the four-moment
argument. Every cubic term contributing to this restriction uses
at least one factor from $P^{(j)}$, by the matching conditions
or the pure resonance on $J_j$. Splitting the inputs by $P^{(j)}$
and its complement, Proposition~\ref{prop:short} and
\eqref{reg-bounds} bound the integral by
$C\epsilon_0^2\|P^{(j)}X^j\|_{F_L^2(I)}$. Absorption proves
\eqref{current-short}.

Use the subdivision in Proposition~\ref{prop:reduce} at
$L'=N_j^{P+4}$. On each piece the difference in
\eqref{compare-chain} has $F_{L'}^2$ norm at most $N_j^{-1/10}$,
including the left endpoint discrepancy. In the ordinary block
the only change from mapping $X^j$ is the image of entries in
$P^{(j)}$. The bound for $\mathcal I_{N_j}$ and
\eqref{current-short} therefore give an $F_{L'}^2$ bound
$C a_j$ for $U^{j+1}-U^j$. In block $k$ the logarithmic weight
is bounded by $C_{\sigma,P}(\log N_j)^\sigma 2^{2k}$, which
proves \eqref{diff-mass}. The loss in \eqref{hk-local} on this
block is at most $C(1+k)^{1/4}$ and is also absorbed by the
weights. The resulting $L^4$ bound of $C a_j$ on each piece
gives \eqref{diff-four} by adding fourth powers over
$O(1+\log N_j)$ pieces.

Intersect the same subdivision with any interval
$I\subset[0,T]$ of length $l\le1$. Abbreviating
$L^4_{t,y}(I\times\T;L^2_x)$ by $L^4_{t,y}(I;L^2_x)$ and
putting $Z=W^{j+1}-W^j$, we obtain
\begin{equation}\label{diff-one}
 \|Z\|_{L^4_{t,y}(I;L^2_x)}+\|Z\|_{L^4_{t,x}(I;L^2_y)}
 \lesssim a_j\big(l^{1/8}+l^{1/4}(\log N_j)^{1/8}\big).
\end{equation}
In the first norm apply Parseval in $x$ at each time. The
$x$ frequency becomes a Hilbert index and its free phase
disappears from the square sum. Apply \eqref{one-d} in $y$ to
the interaction coefficients on every intersection and add
fourth powers. The sum of the square roots of the lengths is
$O(\sqrt l+l\sqrt{\log L'})$, from the two possible end pieces
and the intervening full pieces. Exchanging the axes gives the
second estimate.

At $j=j_0$ all entries with at least one ordinary index start at
zero. Setting them identically zero solves their equations for
any prescribed path on the atomic submatrix, by independence of
the phases. Regrouping and uniqueness as in \eqref{compare-chain}
therefore give $W^{j_0}=0$. Sum \eqref{diff-one} from $j_0$ to
$j-1$ and use \eqref{summable} and $l^{1/4}\le l^{1/8}$.
We have proved \eqref{one-axis} uniformly for $X^j$, using only
the discrete equations.

\subsection{Detecting an earlier block in the full solution}
Denote $X^j_{J_jJ_j}$ by $A_j$ and the other blocks of
\eqref{eq:A} by $B_j,C_j,Y_j$. The complex coefficient we shall
use is
\begin{equation}\label{observable}
 H_j(\tau)=\frac{e^{i\omega\tau}}{a_j}\la A_j(\tau/\lambda_j),G_j\ra,
 \qquad 0\le\tau\le \lambda_j T.
\end{equation}
The row mass bound and $\|G_j\|_2=O(1)$ give
$|H_j|\le C_0$ independently of $j,n$. For time integrals we
extend $H_j$ by zero beyond $\lambda_j T$. Where the extended
profile $v_j$ in \eqref{ext-A} stays in a fixed ball as in
Lemma~\ref{lem:ext},
\begin{equation}\label{obs-err}
 H_j(\tau)=\la v_j(\tau),G\ra+O_M(N_j^{-1}).
\end{equation}
In fact the sample formula for $H_j$ is the Riemann sum for
this inner product. Applying the fundamental theorem of calculus
on mesh intervals first in one coordinate and then in the other
bounds the error by $C N_j^{-1}$ times the sum of the $L^1$
norms of the first and mixed first derivatives of $v_j\ol G$.
These are bounded by $C_M$ by Cauchy--Schwarz.

Write $\widetilde g_j$ for $g_j$ placed at the ordinary frequencies
$R_jk$, zero off that grid, and let
$\widetilde G_j=\widetilde g_j\otimes\widetilde g_j$.
In tests against this function we take only ordinary entries.
Uniformly for $0\le t\le T$ we have
\begin{equation}\label{extract-one}
 \left|\la X^{j+1},\widetilde G_j\ra-\la A_j,G_j\ra\right|
 \lesssim N_j^{-1/10}.
\end{equation}
By \eqref{compare-chain} we can replace $X^{j+1}$ by
$\mathcal I_{N_j}X^j$. The $J_j\times J_j$ block gives precisely
the second pairing. An ordinary coordinate before this map can
contribute only at zero or at frequencies of size at least $R_j$.
At zero the test supplies $|\widetilde g_j(0)|=O(N_j^{-1/2})$,
and the large frequencies are negligible by \eqref{reg-mom}.

The same coefficient persists through all the later insertions,
\begin{equation}\label{extract-all}
 \left|\la X^{n+1},\widetilde G_j\ra-\la A_j,G_j\ra\right|
 \lesssim N_j^{-1/10} .
\end{equation}
Indeed at step $l>j$ the change in the ordinary pairing costs
the error in \eqref{compare-chain} and the contribution of
entries with at least one label in $J_l$. For a nonzero such
label the test needs the tail of $\widetilde g_j$ beyond $R_l$,
of norm at most $C(R_j N_j/R_l)^2$ by the second moment.
At zero the array costs $O(N_l^{-1/2+\eta})$ by
\eqref{reg-diff}. Indeed, $\log N_l\ge 10^{l-j}\log N_j$ and
$R_jN_j/R_l\le2N_j^{P+1-P\,10^{l-j}}$. Thus the three errors
are summable over $l>j$ with sum $O(N_j^{-1/10})$. We have telescoped scalar
pairings on the ordinary blocks, so no product of the norms of
the successive maps occurs.

\subsection{Which links enter the forcing}
For the index set of $Y_j$ let $P_0$ project onto
\[
 S^{>j}\ \sqcup\ \big(R_{j-1}\Z\setminus\{0\}\big),
\]
where the second set is omitted at $j=j_0$, and put
$P_1=\id-P_0$. We verify \eqref{project-Y}--\eqref{project-links}
with $a=a_j$ and constants allowed to depend on $\rho$.
The prescribed matrix has norm $O(a_{j+1})$, and the entries
between $S^{>j}$ and the ordinary indices start at zero because
only adjacent levels are linked. Thus \eqref{small-S} applies
at every level.

For the part of \eqref{project-Y} in $S^{>j}$ use this prescribed
bound and \eqref{small-S}. For $j>j_0$ compare at $j-1$.
A nonzero ordinary multiple of $R_{j-1}$ comes from $J_{j-1}$
or from an old label of size at least $R_{j-1}$. The former
row and column groups have norm $O(a_{j-1})$ by
Lemma~\ref{lem:mass}. The latter are negligible by
\eqref{reg-mom}. Since $a_{j-1}=\rho^{-\beta}a_j$, adding the
comparison error proves \eqref{project-Y}.

At level $j-1$, $J_j$ is among the prescribed indices. The
ordinary parts of these rows and columns of $X^{j-1}$ have
norm $O(a_{j-1}^2t)$ by \eqref{small-S}. Of the additional
entries coming from $J_{j-1}$, only its zero label belongs
to $P_1$ after mapping. Its cost is $O(N_{j-1}^{-1/2+\eta})$
by \eqref{reg-diff}. Including \eqref{compare-chain} gives
\begin{equation}\label{restricted-links}
 \|B_jP_1\|_2+\|P_1C_j\|_2
 \lesssim a_{j-1}^2t+N_{j-1}^{-1/10}\lesssim_\rho a_j^2 .
\end{equation}
At $j=j_0$ the two restricted links vanish by the argument at
the end of Section~\ref{sec:tel}.

The lower neighbor, when present, is now represented on the
ordinary grid and the upper neighbor in $S^{>j}$. In the notation
of \eqref{ext-init} we have
\begin{equation}\label{bzero}
 b_0=-\ind_{j>j_0}d_{j-1}\widetilde g_{j-1}
             +\ind_{j<n}d_j g_{j+1}
\end{equation}
on disjoint summands. This vector has norm $O(a_j)$, and
\eqref{restricted-links} at $t=0$ and $\|g_j\|_2\to1$ give
$\|P_1b_0\|_2\lesssim_\rho a_j^2$ for $j>j_0$. At $j_0$
the projection is zero. This proves \eqref{project-links}.

\subsection{The equation at level \texorpdfstring{$j$}{j}}
The cross terms in the pairing of $Y_j$ with $b_0\otimes b_0$
have one old and one $S^{>j}$ index, hence cost $O(a_j^4 t)$
by \eqref{small-S}. The upper diagonal block is exactly
$A_{j+1}$ by prescription. For the lower block apply
\eqref{extract-one} at $j-1$. Since
$\lambda_{j+1}t=\tau/\rho$ and $\lambda_{j-1}t=\rho\tau$ when
$\tau=\lambda_j t$, we obtain
\begin{align}
 \la Y_j,b_0\otimes b_0\ra={}&
 \ind_{j<n}d_j^2 a_{j+1} e^{-i\omega\tau/\rho}H_{j+1}(\tau/\rho)
 \nonumber\\
 &+\ind_{j>j_0}d_{j-1}^2 a_{j-1}e^{-i\omega\rho\tau}H_{j-1}(\rho\tau)
 +O(a_j^4 t+a_j^2 N_{j-1}^{-1/10}).
 \label{both-neighbors}
\end{align}
All terms with an absent neighbor, including its error term,
are omitted.

We first bound the lower contribution independently of any
transmission argument. At every $l<n$ the initial profile is
$Q$. On $\|v_l-Q\|_m\le1$, the explicit forcing in
\eqref{ext-force} is $O(a_l/\lambda_l)$ by the mass bound on
$Y_l$ and \eqref{bzero}. The other errors are
$O_\rho(\epsilon_l\log\lambda_l)$ by \eqref{ext-D}. After we
increase $j_0$ depending on $\rho$, their sum is bounded by
$\lambda_l^{-9/10}$ with an absolute constant. Gronwall's
inequality in the rotating frame gives
\[
 \|v_l(\sigma)-Q\|_m\le C\lambda_l^{-9/10} e^{C\sigma},
\]
with $C$ depending only on the limiting vector field on this
ball. Require $2C C_1\rho<1/5$ when choosing $\rho$. For
$l=j-1$ and $0\le\sigma\le\rho C_1\log\lambda_j$ the exponential
is bounded by $\lambda_l^{1/5}$ since
$\log\lambda_j\le2\log\lambda_l$ for large $l$. This improves
the ball bound, so it holds on this entire interval by continuity.
Here we also have $\rho C_1\log\lambda_j\le C_1\log\lambda_l$
for large $l$, so the continuation criterion applies throughout.
Since $\lambda_l^{-7/10}=\rho^{-7/10}\lambda_j^{-7/10}$,
\eqref{obs-err} and $\la Q,G\ra=0$ give
$|H_l(\sigma)|\lesssim\lambda_j^{-1/2}$, enlarging $j_0$ to
absorb fixed factors as needed.

Write $w_j=v_j-Q$. Inserting \eqref{both-neighbors} in
\eqref{ext-force} gives
\begin{align}
 w_j'={}& Lw_j+\cN(w_j)+D_j(Q+w_j)+F_j(\tau)+r_j(\tau),
 \label{final-dyn}\\
 F_j(\tau)={}&\ind_{j<n}\ i\mu_j e^{i\omega(1+1/\rho)\tau}
                 \ol{H_{j+1}(\tau/\rho)}\,G,\label{input-pulse}\\
 \|D_j\|_{\sup}+\Lip(D_j)&\le C_M\epsilon_j\log\lambda_j,\qquad
 \Pi D_j(Q)=0,\qquad
 \|r_j\|_m\le C_{M,\rho}\epsilon_j\lambda_j^{-1/10}.
 \label{final-rem}
\end{align}
Here $D_j$ is the map of Corollary~\ref{cor:vforcing} at level
$j$, and $\Pi D_j(Q)=0$ by equivariance under the signed quarter
turn. The lower neighbor costs $O_\rho(\epsilon_j\lambda_j^{-1/2})$,
and the remainder of \eqref{both-neighbors} after multiplication
by $2/(a_j\lambda_j)$ costs
$O(\epsilon_j(a_jt+a_j^{-1}N_{j-1}^{-1/10}))$ when the lower
level is present. The cross term vanishes when it is absent.
These bounds hold up to any fixed ball and up to time
$C_1\log\lambda_j$ for sufficiently large $j_0$. The entire
phase of the upper coefficient is still present in
\eqref{input-pulse}.

\subsection{Comparison with the unstable orbit}\label{sec:pulse}
In \eqref{final-dyn}--\eqref{final-rem} we use only measurability
and the bound $|H_{j+1}|\le C_0$ for the input from above. Define
\begin{equation}\label{alpha-def}
 \alpha_j=e^{\kappa S_j}\left(\Pi w_j(0)
   +\int_0^\infty e^{-\kappa r}\Pi F_j(r)\dd r\right).
\end{equation}
Only \eqref{input-pulse} is needed beyond the approximation
window, and the extension by zero of the discrete observable
makes the integral well defined there. At the last level
$F_n=0$ and $\alpha_n=\zeta_0$.

For $e^{-\gamma}\le|\alpha|\le e^\gamma$ put
\[
 d(\alpha)=-\gamma^{-1}\log|\alpha|,\qquad
 e^{-2i\vartheta(\alpha)}=\alpha e^{\kappa d(\alpha)},\qquad
 V_\alpha(s)=\rot_{\vartheta(\alpha)} V(s-d(\alpha)).
\]
The modulus on the right in the angle equation is one. The
choice of angle modulo $\pi$ is immaterial, since the asymptotic
condition \eqref{cr-trajectory} is unchanged by the half turn,
and thus so is $V$ by uniqueness. Rotation and translation give
\begin{align}
 V_\alpha(s)&=Q+\un(\alpha e^{\kappa s})+O_m(e^{2\gamma s})
           \quad(s\to-\infty),\label{shift-asymptotic}\\
 h_\alpha(s)&=\la V_\alpha(s),G\ra
   = e^{-2i\vartheta(\alpha)} h(s-d(\alpha)).\label{shift-observable}
\end{align}
These statements are uniform on the compact annulus, where
$|d(\alpha)|\le1$. The next lemma shows why the integral defining
$\alpha_j$ suffices even though a part of the error in
\eqref{final-dyn} can be larger than the unstable initial value.

\begin{lemma}\label{lem:orbit}
If $e^{-\gamma}\le|\alpha_j|\le e^\gamma$, then for each fixed $W>0$
the profile exists on $[0,S_j+W]$ for sufficiently large $j_0$ and
\begin{equation}\label{track}
 \sup_{|s|\le W}\|v_j(S_j+s)-V_{\alpha_j}(s)\|_m=o_{j\to\infty}(1).
\end{equation}
The convergence is uniform for all $n\ge j$ and inputs from above
with the bound $C_0$ in \eqref{observable} and the indicated condition
on $\alpha_j$. There is a fixed $C_3$ such that
\begin{equation}\label{early-tail}
 |H_j(S_j+s)|\le C_3(e^{\gamma s}+\lambda_j^{-1/2})
 \qquad(-S_j\le s\le0).
\end{equation}
\end{lemma}
\begin{proof}
Suppress $j$ and set $\ell=\log\lambda$, $\epsilon=\epsilon_j$,
$S=S_j$, $P_u=\un\Pi$ and $P_c=\id-P_u$. Start in the ball
$\|w\|_m\le1$. By \eqref{alpha-def} and \eqref{cr-pi} the
unstable part of the linear response to the initial value and
$F$ is exactly
\[
 \un(\alpha e^{\kappa(\tau-S)})-
 \un\left(\int_\tau^\infty e^{\kappa(\tau-r)}\Pi F(r)\dd r\right).
\]
The subtracted term is $O_m(\epsilon)$ since $\|F\|_m\lesssim
\epsilon$ even outside the approximation window. On the
complement, $P_cw(0)=0$. By \eqref{cr-semigroup} the response
to $F$ and $D(Q)$ there is
$O_m(\epsilon(1+\ell)^3)$, using $S=O(1+\ell)$ and integrating
$1+\tau-r$ against $O(\epsilon(1+\ell))$.
Equivariance gives the exact cancellation $P_uD(Q)=0$.
Thus, up to exit from this ball and for $0\le\tau\le S$,
\begin{equation}\label{pre-Duhamel}
 w(\tau)=\un(\alpha e^{\kappa(\tau-S)})
     +\int_0^\tau e^{(\tau-r)L}\cN(w(r))\dd r+E(\tau),
\end{equation}
where, with $q=\epsilon(1+\ell)^4$,
\begin{align}
 \|E(\tau)\|_m\le{}& C q+
 C\epsilon\lambda^{-1/10}e^{\gamma\tau}
 +C\epsilon(1+\ell)
     \int_0^\tau e^{\gamma(\tau-r)}\|w(r)\|_m\dd r.
 \label{Eearly}
\end{align}
The second term is the integrated bound for the path error in
\eqref{final-rem}. In the last integral only $D(Q+w)-D(Q)$
remains, so the Lipschitz estimate applies.

Let $x(\tau)=e^{\gamma(\tau-S)}$. For suitable fixed $K,D_0$
we claim
\begin{equation}\label{w-early}
 \|w(\tau)\|_m\le K(x(\tau)+q)\qquad (0\le\tau\le S-D_0).
\end{equation}
Under this temporary bound the last term of \eqref{Eearly}
is at most
\[
 C K\epsilon(1+\ell)\big(\tau x(\tau)+q e^{\gamma\tau}\big).
\]
After division by $x(\tau)$ this tends to zero, since
$\epsilon(1+\ell)S\to0$ and
$\epsilon(1+\ell)q e^{\gamma S}\le(1+\ell)q\lambda^{1/50}$
by \eqref{size-rel}. The second term in \eqref{Eearly}, divided
by $x(\tau)$, is $O(\lambda^{-1/10+1/50})$.
Since $(x+q)^2\le2x^2+2q^2$, the nonlinear integral in
\eqref{pre-Duhamel} is bounded by
\[
 C K^2\left(x(\tau)^2+q^2 e^{\gamma\tau}\right)
 \le C K^2 x(\tau)^2+o(1)x(\tau).
\]
Here $q^2e^{\gamma S}\le\epsilon(1+\ell)^8\lambda^{1/50}=o(1)$.
Choose $K$ larger than twice the constants in the linear estimates.
Then take $D_0$ large enough that $K e^{-\gamma D_0}$ keeps the
solution inside the ball and $C K^2 x(\tau)^2$ can be absorbed.
Finally increase $j_0$ to make the remaining contributions small.
This strictly improves \eqref{w-early}, starting at $\tau=0$,
so continuity and Lemma~\ref{lem:ext} give the claim. In
particular,
\begin{equation}\label{ee}
 \|E(\tau)\|_m\le Cq+o(1)x(\tau).
\end{equation}
Use \eqref{w-early}, $\la Q,G\ra=0$, \eqref{obs-err} and
$q=O(\lambda^{-1/2})$ for $s\le-D_0$. For $-D_0\le s\le0$
use $|H_j|\le C_0$ and $e^{\gamma s}\ge e^{-\gamma D_0}$.
This proves \eqref{early-tail}.

We must still compare the full nonlinear motion with the orbit
selected by $\alpha$. The small absolute error in \eqref{ee}
need not be small relative to $x$ near $\tau=0$.
Let $w_*(\tau)=V_\alpha(\tau-S)-Q$. Its equation has the form
\eqref{pre-Duhamel} with $E$ replaced by the nonlinear integral
over $(-\infty,0]$. By \eqref{shift-asymptotic} this part is
bounded by
\[
 C\int_{-\infty}^0 e^{\gamma(\tau-r)+2\gamma(r-S)}\,dr
 \lesssim e^{-\gamma S}x(\tau).
\]
Set $y(\tau)=\|w(\tau)-w_*(\tau)\|_m/x(\tau)$.
On $[0,S-D_0]$ the Lipschitz bound for $\cN$ and
$e^{\gamma(\tau-r)}x(r)=x(\tau)$ give
\begin{equation}\label{comp-early}
 y(\tau)\le C q/x(\tau)+o(1)
       +C_K\int_0^\tau(x(r)+q)y(r)\dd r .
\end{equation}
The kernel $k=C_K(x+q)$ has bounded integral. The term $q/x$
can be large near zero, but
$\int_0^{S-D_0} k(r)q/x(r)\,dr\lesssim_K qS+q^2e^{\gamma S}=o(1)$.
In detail, let $b=Cq/x+o(1)$ be a nonnegative upper bound for
the inhomogeneous term in \eqref{comp-early}. Applying the
integrating factor to the inequality for $\int_0^\tau ky$ yields
\[
 y(\tau)\le b(\tau)+\int_0^\tau
      \exp\!\left(\int_r^\tau k(\sigma)\,d\sigma\right) k(r)b(r)\,dr.
\]
At $\tau=S-D_0$ both terms tend to zero. The same holds uniformly
for $\tau-S$ in any fixed compact interval to the left of $-D_0$.

On $[S-D_0,S+W]$ the comparison involves a bounded family of
orbits on an interval of fixed length. Take a ball containing
the family with margin one. On this ball \eqref{final-dyn}--%
\eqref{final-rem} differ from the limiting equation by
$O_M(\epsilon(1+\ell))+O_{M,\rho}(\epsilon\lambda^{-1/10})$.
Gronwall's inequality gives convergence up to the first exit,
which the margin then precludes. We can choose the larger ball
at the outset or use the two decompositions on their respective
intervals. Together with the earlier comparison this proves
\eqref{track}.
\end{proof}

To apply the lemma at every level we need the same annulus to
work at every step of the descent. The time shifts in
\eqref{centers} normalize the absolute value of the transfer,
and the ratio $\rho$ contracts the logarithm of its modulus.

\begin{proposition}\label{prop:all-alpha}
For all sufficiently large $j_0$, and every $n\ge j_0$,
\[
  e^{-\gamma}\le |\alpha_j|\le e^\gamma
       \qquad (j_0\le j\le n).
\]
\end{proposition}
\begin{proof}
The terminal value $\alpha_n=\zeta_0$ has modulus one. Suppose
the assertion holds at $j+1$. For $j<n$ we have $w_j(0)=0$.
Using $\Pi(cG)=p_*c$ in \eqref{alpha-def} and changing variables
to $s=r/\rho-S_{j+1}$ gives
\begin{align}
 |\alpha_j|={}&e^{\gamma(S_j-\rho S_{j+1})}\rho\mu_j |p_*|
 \left|\int_{-S_{j+1}}^\infty e^{-(\kappa-i\omega)\rho s+i\omega s}
             \ol{H_{j+1}(S_{j+1}+s)}\dd s\right| .
 \label{pass}
\end{align}
The conjugation of the upper Gaussian coefficient in
\eqref{input-pulse} accounts for the sign of the carrier phase.

We can replace the integral by the one on $\R$ with
$h_{\alpha_{j+1}}(s)$ in place of $H_{j+1}(S_{j+1}+s)$, up to
a uniform $o(1)$. On $[-W,W]$ this follows from
Lemma~\ref{lem:orbit} and \eqref{obs-err}. On $s>W$ the mass
bounds give a total cost $C e^{-\gamma\rho W}/(\gamma\rho)$.
On the negative tail \eqref{early-tail} and
\eqref{shift-asymptotic} give
\[
 C_\rho e^{-\gamma(1-\rho)W}
  + C_\rho\lambda_{j+1}^{-1/2} e^{\gamma\rho S_{j+1}} .
\]
The last term tends to zero since $S_{j+1}\le C_1\log\lambda_{j+1}$
and $\gamma\rho C_1<1/2$ for our choice of $\rho$.
Fix $\rho$ first, then choose $W$ large and fixed, then take
$j_0$ large. This argument requires no approximation of the
profile after the shifted window.

Substitute \eqref{shift-observable} and translate the integration
variable by $d(\alpha_{j+1})$. The change of phase has unit
modulus and the real exponential contributes
$e^{-\gamma\rho d(\alpha_{j+1})}$. Thus the modulus of the new
integral is $|\alpha_{j+1}|^\rho|I(\rho)|$ by
\eqref{cr-transform}. By \eqref{center-rec} this gives
\[
 |\alpha_j|=|\alpha_{j+1}|^\rho+o(1).
\]
The error is uniform on the annulus and independent of $n-j$.
The interval $[e^{-\gamma\rho},e^{\gamma\rho}]$ lies at distance
$\min(e^{-\gamma\rho}-e^{-\gamma},e^\gamma-e^{\gamma\rho})>0$
from the boundary of the required interval. Taking the error
less than half that distance gives one $j_0$ for the entire
induction.
\end{proof}

\subsection{Separation for the smooth flow}\label{sec:finish}
By \eqref{shift-asymptotic} we may choose $D_1>0$ so large that
$|h_\alpha(-D_1)|\ge\tfrac12 e^{-\gamma}e^{-\gamma D_1}$
throughout the annulus. Proposition~\ref{prop:all-alpha},
Lemma~\ref{lem:orbit} and \eqref{obs-err} first give a lower
bound by a fixed positive multiple of $a_j$ for the pairing of
$A_j$ with $G_j$. By \eqref{extract-all} the cost of returning
to the physical lattice is $o(a_j)$. Thus, increasing $j_0$,
\begin{equation}\label{detected}
 |\la X^{n+1}(t_j),\widetilde G_j\ra|\ge c a_j,\qquad
 t_j=(S_j-D_1)/\lambda_j,\qquad j_0\le j\le n.
\end{equation}
The times are independent of $n$. Since $S_j$ is affine increasing
and $\lambda_j$ geometric, for large $j_0$ they are positive,
strictly decreasing and tend to zero. In fact
$S_j/j\to(1+2\beta)\log(1/\rho)/(\gamma(1-\rho))$, which
proves \eqref{scales-intro}.

Let $u_n=\Phi_t(f_n)$ and $\wt u_n=\rot u_n$, so that
$\wt u_n$ solves the same equation with data
$\wt f_n=f_{n,-\zeta_0}$ by \eqref{sign-change}. Both initial
sequences converge strongly to $f$. The signed rotation commutes
with the free evolution, $\rot^*\widetilde G_j=-\widetilde G_j$,
and the two mass phases in \eqref{gauge} coincide. Testing the
difference in interaction coordinates therefore gives
\begin{equation}\label{separation}
 \|u_n(t_j)-\wt u_n(t_j)\|_{L^2(\T^2)}
 \ge 2|\la X^{n+1}(t_j),\widetilde G_j\ra|/\|\widetilde G_j\|_2
 \gtrsim a_j \qquad(n\ge j).
\end{equation}
For each fixed $j$ this lower bound is independent of the
approximation index. Continuity at $f$ of an extension at that
time would force the left side to tend to zero. Every interval
$[0,T']$ with $T'>0$ contains one of these times, proving the
nonextension assertion of Theorem~\ref{thm:main}. Increasing
$j_0$ makes the norm of $f$ arbitrarily small in the range of
Remark~\ref{rem:regularity}. It is positive since otherwise mass
conservation for the smooth solutions would contradict
\eqref{separation}.

\section{Limits with a common initial value}\label{sec:limits}

The separation just proved holds for smooth solutions. To obtain
distinct global solutions with the same data we must pass to the
limit both at fixed times and in the cubic. In this section the
terminal phase may depend arbitrarily on $n$. Fix $\beta>1/2$
and $0\le\sigma<\beta/(1+2\beta)$. Any prescribed
$0\le\sigma<1/2$ is covered by first taking $\beta$ large enough.

\subsection{Compactness on the initial interval}
For the moment work in the space
\[
 \mathcal X^\sigma=C([0,T],\mathcal L^\sigma)\cap
                   L^4([0,T]\times\T^2).
\]
By Remark~\ref{rem:regularity} the data converge in
$\mathcal L^\sigma$ and their norms can be made arbitrarily small
by increasing $j_0$.

Fix $k\ge j_0$. The paths $W^k$ for $n\ge k$ form a relatively
compact set in $C([0,T],H^2)$. Indeed \eqref{reg-mom} gives a
uniform $H^4$ bound, with constant depending on $N_k$. In the
time derivative of the wave, the derivative of the coefficients
is bounded in $L^2$ by \eqref{dot-reg} and that of the free phases
costs two old moments. Interpolation therefore gives equicontinuity
in $H^2$. Compactness of $H^4\hookrightarrow H^2$ and
Arzel\`a--Ascoli prove the claim. The embedding into
$\mathcal X^\sigma$ is continuous since the logarithmic multiplier
is bounded by an order-two weight and $H^2(\T^2)\subset L^4$.

By \eqref{diff-mass} and \eqref{diff-four}, the distance from
$W^{n+1}$ to $W^k$ in $\mathcal X^\sigma$ is at most
\[
 C_\sigma\sum_{j\ge k}a_j
       \big((\log N_j)^\sigma+(\log N_j)^{1/4}\big).
\]
This bound is uniform over $n\ge k$ and tends to zero as
$k\to\infty$ by \eqref{summable} and
$a_j(\log N_j)^\sigma=\coeff^{-\sigma}
\lambda_j^{-\beta+(1+2\beta)\sigma}$. At any given accuracy
we may thus cover the tail by finitely many balls centered at
a finite net for the paths $W^k$. This proves relative compactness
of $W^{n+1}$. The phases in \eqref{gauge} converge uniformly by
convergence of the initial masses. On a common subsequence we
obtain $u_n\to u$ and $\wt u_n\to\wt u=\rot u$ strongly in
$\mathcal X^\sigma$.

Both limits have initial value $f$ and conserve mass by strong
$C_tL^2$ convergence. By H\"older's inequality,
\[
 \||u_n|^2u_n-|u|^2u\|_{L^{4/3}_{t,x}}
 \lesssim(\|u_n\|_{L^4_{t,x}}^2+\|u\|_{L^4_{t,x}}^2)
               \|u_n-u\|_{L^4_{t,x}}
\]
and the right side tends to zero. The same holds for $\wt u_n$.
For $v=u,\wt u$, passing to the limit in the smooth integral
equation gives
\begin{equation}\label{duhamel-limit}
 v(t)=e^{it\Delta} f-i\int_0^t e^{i(t-s)\Delta}|v(s)|^2v(s)\dd s
\end{equation}
in $C([0,T],H^{-1/2})$. Indeed
$L^{4/3}(\T^2)\hookrightarrow H^{-1/2}$ by duality from
$H^{1/2}\hookrightarrow L^4$, and H\"older in time and unitarity
bound the integral of the difference by $C T^{1/4}$ times its
$L^{4/3}_{t,x}$ norm. The equality identifies the right side
with the continuous $L^2$ path on the left. In particular both
are distributional solutions of \eqref{NLS} with the ordinary
cubic. Passing to the limit in \eqref{separation} gives
$\|u(t_j)-\wt u(t_j)\|_{L^2}\gtrsim a_j$ for every $j\ge j_0$
on this one subsequence.

\subsection{Varying the phase at a fixed observation time}\label{sec:directions}
Fix $j\ge j_0$. For $v\in L^2(\T^2)$ define the bounded complex
linear functional
\[
 \Lambda_j(v)=\la (e^{it_j|k|^2}\wh v(k))_{k\in\Z^2},
                         \widetilde G_j\ra .
\]
For $n\ge j$ let
\[
 p_n(\zeta_0)=\Lambda_j\big(\Phi_{t_j}(f_{n,\zeta_0})\big).
\]
The map is continuous on the unit circle by $H^2$ continuous
dependence at fixed $n$. Equations \eqref{detected} and
\eqref{gauge} give $|p_n|\ge c a_j$ everywhere, and
\eqref{sign-change} gives $p_n(-\zeta_0)=-p_n(\zeta_0)$.
The normalized map $p_n/|p_n|$ is therefore onto. If it missed
one point it would miss the antipodal point as well. Its connected
image would have to lie in one of the two remaining open semicircles,
which cannot contain both a point and its antipode.

For each unit complex number $\xi$ choose a phase at each
$n\ge j$ with $p_n/|p_n|=\xi$. A convergent subsequence then
gives a solution $u^{(\xi)}$ with initial value $f$ and
\[
 \Lambda_j\big(u^{(\xi)}(t_j)\big)\in [c a_j,\infty)\,\xi .
\]
Different directions give different values at $t_j$. Separability
of $L^2$ gives the matching upper bound of continuum, since a
point is determined by its distances to a countable dense set.
The subsequence here may depend on $j$ and $\xi$. The two limits
related by the signed rotation are separated simultaneously at
all the observation times.

\subsection{Compactness on arbitrarily long intervals}\label{sec:global}
To extend these conclusions we retain the same $T$ and the same
initial arrays. We may discard a finite number of auxiliary
levels as the time interval grows. At the remaining levels the
space-time bound on an interval already constructed will improve
the regularity and comparison estimates on that very interval,
enough to restart them at its endpoint.

Take $\epsilon_0$ sufficiently small for the finitely many constants
in the argument below. With $\theta_1=\theta/(8H_0)$ impose
\begin{equation}\label{initial-extra}
 (P+2)(H_0+5)\rho^{1+2\beta}<\theta_1/2 .
\end{equation}
This strengthens the condition used for \eqref{initial-words} by
a fixed factor, giving $N_j^{\theta_1}$ as the upper bound for
each positive order word norm at zero. Increase $j_0$ so that the
free initial mass norms and the prescribed bounds furnished by
row and column conservation are at most $\epsilon_0/8$ each.

\begin{proposition}\label{prop:global}
With these choices, for $0\le\sigma<\beta/(1+2\beta)$ the solutions
with initial data $f_{n,\zeta_0}$, with any sequence of phases, are
relatively compact in
\[
 C_{\rm loc}(\R,\mathcal L^\sigma)
       \cap L^4_{\rm loc}(\R\times\T^2).
\]
Every limit along $n\to\infty$ is a global mass-conserving
distributional solution with data $f$. Each such limit is separated from its signed quarter turn
at all $t_j$. Allowing the phases to vary gives a continuum of
possibilities at each fixed $t_j$.
\end{proposition}

\begin{proof}
We induct on a positive integer $q$. The assertion at stage $q$
is that there is $k_q\ge j_0$, independent of $n$, such that
for all $n\ge k_q$ the paths $X^j$, $k_q\le j\le n$, and $X^{n+1}$
exist on $[0,qT]$ with the same prescription rule. On each
successive interval of length $T$ we require \eqref{reg-bounds}
for $X^j$ and the conclusion of Proposition~\ref{prop:reduce}
for $X^{j+1}-\mathcal I_{N_j}X^j$, including the bounds on the
respective short subdivisions, with the same constants. Section~%
\ref{sec:chain} proves this for $q=1$.

\smallskip\noindent
\emph{Space-time control on the interval already constructed.}
Assume the assertion at $q$. The proof of \eqref{current-short}
uses only the equations, the row and column masses and
\eqref{reg-bounds}. Thus \eqref{diff-mass} and \eqref{diff-four}
hold on each of the $q$ intervals for $j\ge k_q$. At the fixed
level $k_q$, \eqref{reg-mom} and Sobolev embedding bound
$W^{k_q}$ with a constant depending on $q,k_q$.
Telescoping and \eqref{summable} give, uniformly in the phases,
\begin{equation}\label{global-spacetime}
 \sup_{n\ge j\ge k_q}\|W^j\|_{L^4([0,qT]\times\T^2)}
 \le C_q<\infty .
\end{equation}

Fix $j$ and write $N=N_j$, $L=N^2$, $L'=N^{P+4}$. Take the common
refinement of the two short subdivisions at this level, keeping
all the times $pT$, $0\le p\le q$. There are $O_q(\log N)$
intervals. For each of them put
\[
 \delta_I= |I|^{1/2}+\|W^j\|_{L^4(I\times\T^2)}^2
                    +a_j+N^{-1/10}.
\]
By \eqref{hk-local} summed with the weights in \eqref{reg-bounds},
$\delta_I\le C\epsilon_0^2+o(1)$. Cauchy--Schwarz over $I$ gives
$\sum_I|I|^{1/2}\lesssim_q\sqrt{\log N}$ and
$\sum_I\|W^j\|_{L^4(I\times\T^2)}^2\lesssim_q C_q^2\sqrt{\log N}$
by \eqref{global-spacetime}. Therefore
\begin{equation}\label{global-loss}
 \sum_I\delta_I
 \lesssim_q (1+C_q^2)\sqrt{\log N}
          +(a_j+N^{-1/10})\log N=o(\log N).
\end{equation}
All $o(1)$ bounds in this argument take $j\to\infty$ at fixed
$q$, uniformly for $n\ge j$.

\smallskip\noindent
\emph{Estimate with one arbitrary input.}
In the polarized integral of Proposition~\ref{prop:short}, let
one free input $v$ vary and use a reference path for the other
two. We take $X^j$ in the modified equation with $D=L$, or
$\mathcal I_N X^j$ in the target with $D=L'$. We claim the
bound in $F_D^2(I)$ is
\begin{equation}\label{linear-small}
 C\delta_I\|v\|_{F_D^2(I)},\qquad D=L\ \text{or}\ L'.
\end{equation}
In the modified equation we may translate $J_j$ indices in the
reference inputs by bounded amounts as in the word rules, at a
cost depending only on $H_0$.

For terms with an atom, apart from the pure resonance, and for mass
contractions use the time gain in Proposition~\ref{prop:short}.
In the pure $J_j$ resonance both reference factors are $O(a_j)$
by \eqref{current-short}, also after the allowed translations.
For the ordinary cubic, in either equation the reference input
on old indices is the restriction of $U^j$ to $|\xi|\le L$ plus
a remainder of size $O(a_j+N^{-4+\eta})$ in $F_D^2(I)$.
For the first equation use the four-moment tail argument in the
variation norm from \eqref{reg-bounds}. A $J_j$ translation leaves
the old entries fixed. In the second equation also use the bound
for $\mathcal I_N$ and \eqref{current-short}. If either input
is the remainder, Proposition~\ref{prop:short} suffices.

The wave of the low restriction has $L^4(I\times\T^2)$ norm at
most $\|W^j\|_{L^4(I\times\T^2)}+C N^{-4+\eta}$ by
\eqref{hk-local} applied to the tail. For $u$ supported in
$|\xi|\le D$ and arbitrary $v$, one has
\[
 \|(P_t u)(P_t v)\|_{L^2(I\times\T^2)}
 \lesssim \|P_t u\|_{L^4(I\times\T^2)}\|v\|_{\Vnorm(I)} .
\]
Indeed divide the support of $v$ into squares of side $D$ as
in \eqref{hk-product}, keeping the actual $L^4$ norm of $P_tu$
and applying \eqref{hk-local} only to the other factor, with
$|I|\le1/\log D$. Either factor can be conjugated. Pair one
low wave with $v$ and the other with the test. For block $k$
of $v$ the output weights again sum to $O(2^{2k})$. This proves
\eqref{linear-small}. When a full word lands on one input,
the other two carry only translations or identities. Commutators
reduce the total order, and on purely old indices the signed
moment rule leaves the two reference factors unchanged.

\smallskip\noindent
\emph{Endpoint bounds.}
Let $B_r(I)$ be the largest $F_L^2(I)$ norm of a word of length
$r$ on the free entries, and $b_r(t)$ its counterpart in $f_L^2$
at time $t$. For $1\le r\le H_0$ we prove
\begin{equation}\label{word-upgrade}
 \sup_I B_r(I)\le N^{r\theta_1+o(1)} 
\end{equation}
by induction in $r$. The terms with a word of length $r$ in the
integrated equation cost $C_{H_0}\delta_I B_r(I)$ by
\eqref{linear-small}. For the other products the total order
is at most $r$ and every positive order is smaller than $r$.
Hence their cost is at most $N^{r\theta_1+o(1)}$ by the induction
hypothesis and Proposition~\ref{prop:short}. Terms of order zero
use \eqref{reg-bounds}, which also starts this induction.
For $I=[t_0,t_1]$ we obtain
\[
 b_r(t_1)\le B_r(I)\le b_r(t_0)+C_{H_0}\delta_I B_r(I)
                                      + N^{r\theta_1+o(1)} .
\]
The coefficient of $b_r(t_0)$ is exactly one since the norm of
a constant path equals its initial value norm. This coefficient
will be used on every interval. Choose $\epsilon_0$ so small
that $C_{H_0}\delta_I<1/2$ for large $j$. Then \eqref{global-loss}
gives
\[
 \prod_I(1-C_{H_0}\delta_I)^{-1}
       \le \exp\big(2C_{H_0}\sum_I\delta_I\big)=N^{o(1)} .
\]
The $O_q(\log N)$ additive terms together still cost
$N^{r\theta_1+o(1)}$. The initial bound from
\eqref{initial-extra} proves \eqref{word-upgrade}. The number
of orders in this induction is fixed.

For the comparison on free entries let $e(t)$ be the $f_{L'}^2$
norm of the difference at time $t$ and $E(I)$ its $F_{L'}^2(I)$
norm. The proof of Proposition~\ref{prop:reduce} bounds the defect
integral starting at $t_0$ by $N^{-1/5}$. Use \eqref{linear-small}
for the terms linear in the difference. For the remaining terms
use the induction assertion on $[0,qT]$ on one of the difference
factors, giving $C N^{-1/10}E(I)$ by
Proposition~\ref{prop:short}. Restriction to a smaller interval
costs at most an absolute factor in variation, which only enters
coefficients already small. In particular $N^{-1/10}$ in the
quadratic and cubic errors is bounded by $\delta_I$. The left
value still has coefficient one, giving
\[
 e(t_1)\le E(I)\le e(t_0)+N^{-1/5}+C\delta_I E(I).
\]
Starting from $e(0)=0$, the same product estimate and
$H_0\theta_1=\theta/8$ give
\begin{equation}\label{error-upgrade}
 e(qT)\le N^{-1/5+o(1)},\qquad
 \max_{1\le r\le H_0} b_r(qT)\le N^{\theta/8+o(1)} .
\end{equation}

\smallskip\noindent
\emph{Restart at $qT$.}
Take $k_{q+1}\ge k_q$ so large that for every $j\ge k_{q+1}$
we have $e(qT)\le N^{-9/50}$ and all positive order word norms
at $qT$ are at most $N^\theta$. The order zero bound follows
from \eqref{reg-bounds}. We can require the free mass norm
$m_j(qT)$ to be at most $\epsilon_0/2$ as well. Indeed the
prescribed array at level $j$ has norm at most
$C\sum_{l>j}a_l$ by the row and column laws for the whole elapsed
interval. Lemma~\ref{lem:mass} gives
$|m_j'|\lesssim(\sum_{l>j}a_l)m_j^2$ where the norm is positive.
With $q$ fixed, the coefficient tends to zero. Starting from
$\epsilon_0/8$ or less, integration up to a putative first
crossing of $\epsilon_0/2$ rules it out for large $j$.

Now extend the paths on $[qT,(q+1)T]$ from $n$ down to $k_{q+1}$.
The prescribed parts stay small by the same conservation laws.
Lemma~\ref{lem:reg} can start at $qT$ since \eqref{hk-local}
and \eqref{one-d} hold on translated intervals. Apply the
nonzero initial error assertion of Proposition~\ref{prop:reduce}.
The bound on the new segment is
\[
 N^{1/20}\big(N^{-9/50}+N^{-1/5}\big)\le N^{-1/10}
\]
for sufficiently large $j$. By uniqueness the target with this
prescription again agrees with the higher path. This proves the
assertion at $q+1$ without continuing any auxiliary path below
$k_{q+1}$.

\smallskip\noindent
\emph{Negative times and smooth solutions.}
For time reversal put $\check X(t)=\ol{X(-t)}$. The identity
\[
 P_t\check X(t)(x,y,z,w)
   =\ol{(P_{-t}X(-t))(-x,-y,\bar z,\bar w)} 
\]
uses componentwise conjugation of the circle variables. All the
changes of variables preserve Haar measure, the coefficients of
the pure resonance are real, and $\mathcal I_N$ commutes with
conjugation. Apply the positive time construction to conjugated
initial arrays and reverse the transformation. Only the size
and regularity of those arrays were used for continuation and
compactness, and those bounds are unchanged.

For each fixed $n$ the smooth defocusing flow is global, as also
follows from the stronger theorem \cite[Theorem 1.1]{HK2}.
We give the elementary smooth argument to specify exactly what
is needed here. The Fourier algebra estimate in the proof of
Proposition~\ref{prop:reduce} gives local existence and continuous
dependence by contraction in $C_tH^2$. Pairing the equation with
$u$ and $\partial_tu$ and taking the appropriate imaginary and
real parts gives conservation of mass and of
$\frac12\|\nabla u\|_{L^2}^2+\frac14\|u\|_{L^4}^4$.
Consequently $\|u(t)\|_{H^1}\le B$ for a constant depending on
the individual initial datum. Split at $K=2+\|u(t)\|_{H^2}$.
Cauchy--Schwarz with
$\sum_{|k|\le K}\la k\ra^{-2}\lesssim\log K$ and
$\sum_{|k|>K}\la k\ra^{-4}\lesssim K^{-2}$ gives
\[
 \|\wh u(t)\|_{\ell^1}
   \lesssim B(\log K)^{1/2}+K^{-1}\|u(t)\|_{H^2}.
\]
For $s\ge2$ distribution of the Fourier weight gives
$\||u|^2u\|_{H^s}\lesssim_s\|\wh u\|_{\ell^1}^2\|u\|_{H^s}$.
In the interaction representation the derivative of the norm
at $s=2$ therefore satisfies
$|K'|\lesssim_B K\log K$ almost everywhere. Integrating bounds
$\log\log K$ on bounded time intervals. This continues the $H^2$
solution globally, and the higher estimates give persistence of
smoothness by Gronwall. Uniform bounds for the sequence on a
given compact interval are needed only for $n\ge k_q$.

\smallskip\noindent
\emph{Extraction of global limits.}
On $[-qT,qT]$ fix any $k\ge k_q$. The bounds on $W^k$ and its
time derivative follow from \eqref{reg-mom} and \eqref{dot-reg}
on the successive time segments. The sum beyond $k$ tends to
zero uniformly in the intersection norm by
\eqref{diff-mass}--\eqref{diff-four} and \eqref{summable},
with a constant depending on $q$. The compactness argument at
the start of Section~\ref{sec:limits} applies, and diagonal
extraction in $q$ gives convergence on every compact interval.
The mass and cubic pass to the limit there as in
\eqref{duhamel-limit}. Since \eqref{separation} holds for the
original smooth solutions at every fixed $t_j$ once $n\ge j$,
it persists under all these extractions. The phase choices of
Section~\ref{sec:directions} followed by the same extraction
give the continuum assertion.
\end{proof}

Proposition~\ref{prop:global} applied to a fixed terminal phase
and its negative now proves the global part of
Theorem~\ref{thm:main}. The signed rotation acts continuously in
both convergence spaces, so the two limits use a common
subsequence.

\section{Regularization of a fixed initial value}\label{sec:heat}

In \eqref{start-A} we prescribed a perturbation at the last
level. We now produce two different limits by varying only
the smoothing parameter of a fixed initial value. For the symmetric datum $f$ an anisotropic
heat operator supplies a nonzero unstable projection. For the
standard heat operator and Fourier truncations we will put a
second block at each level of a different datum.

\subsection{Anisotropic heat smoothing}
\begin{proof}[Proof of Corollary~\ref{cor:heat}]
Let $D(x,y)=2x^2+y^2$ and $Q_s=e^{-sD}Q$. We first compute
the effect of heat smoothing on the projection $\Pi$. With
$z=x+iy$,
\[
 D=\tfrac32 |z|^2+\tfrac14(z^2+\bar z^2),\qquad
 \la DQ,G\ra=\frac{1}{2\sqrt2},\qquad
 \la DQ,\vphi_4\ra=\frac{\sqrt3}{2}.
\]
Indeed $Q=z^2G/\sqrt2$. In the first pairing only the $\bar z^2$
term survives angular integration, and in the second only $z^2$
survives. The radial integrals are
$\int_{\R^2}|z|^{2k}|G|^2=k!$. Hence
\begin{equation}\label{heat-coeff}
 c_*=\Pi(-DQ)=
 \frac{-\sqrt3/2+\ol\chi/(2\sqrt2)}{\chi-\ol\chi}\ne0,\qquad
 \Pi(Q_s-Q)=s c_*+O(s^2).
\end{equation}
For $0\le s\le1$, Taylor's formula gives $Q_s=Q-sDQ+O(s^2)$
in every fixed harmonic norm, since $D^2 e^{-sD}Q$ is bounded
there uniformly. Put $D_j^{\rm freq}=R_jN_j$. We will use the
interval of heat parameters
\begin{equation}\label{heat-scales}
 s_- = N_n^{-1},\qquad s_+ = |c_*|^{-1} e^{-\gamma S_n},\qquad
 \delta_n(s)= s/(D_n^{\rm freq})^2,\qquad s_-\le s\le s_+ .
\end{equation}
By \eqref{center-rec} and \eqref{size-rel}, $s_-<s_+$ for large
$n$ and $s_+\lesssim_\rho\epsilon_n$. Neither endpoint depends
on the observation level.

\smallskip\noindent
\emph{A finite approximation to the regularized data.}
In the finite array omit the $\un$ term and use $Q$ at every
level except $n$, where we use $Q_s$. In a link meeting $J_n$
replace $g_n(k)$ by $e^{-2s(k/N_n)^2}g_n(k)$ in the first
coordinate and by $e^{-s(k/N_n)^2}g_n(k)$ in the second.
Call the array after mapping to ordinary frequencies $Z_{n,s}$.
We claim uniformly in \eqref{heat-scales} that
\begin{equation}\label{heat-approx}
 \|\wh{M_{\delta_n(s)} f}-Z_{n,s}\|_{f_{L'}^2}
    \lesssim N_n^{-2},\qquad L'=N_n^{P+4}.
\end{equation}
The $f_{L'}^2$ norm is bounded by a constant times the $\ell^2$
norm with weight $(1+|\xi|/L')^4$ by summing the dyadic blocks.
On levels through $n$ the multiplier is exact on every coordinate
from level $n$. For a lower coordinate the missing multiplier
costs at most $2\delta_n(s)|\xi_i|^2$. The scaled Schwartz
bounds and summability of amplitudes give total weighted error
$O(\delta_n(s)(D_{n-1}^{\rm freq})^2)$, zero when $n=j_0$.
The extra weight costs at most a constant times
$(1+D_n^{\rm freq}/L')^4$. Since
$D_{n-1}^{\rm freq}\le2 N_n^{(P+1)\rho^{1+2\beta}}$ and
$D_n^{\rm freq}\ge N_n^{P+1}$, this error is $O(N_n^{-2})$.

A nonzero label from above $n$ gives $|\xi|\ge R_{n+1}$.
The heat multiplier times the weight is then at most
$C\exp(-\delta_n(s)R_{n+1}^2/2)$, since
$\sqrt{\delta_n(s)}L'\gtrsim N_n^{5/2}$. Also
$R_{n+1}\ge N_n^{P\rho^{-(1+2\beta)}}$ and
$\rho^{-(1+2\beta)}>10$, so
$\delta_n(s)R_{n+1}^2\ge N_n^2$ for large $n$, even at $s_-$.
If all labels above $n$ in a block vanish, its restriction
at the largest level $l>n$ has norm $O(a_l N_l^{-1/2})$ by
the sampled Gaussian bound at zero. The same estimate applies
to the polynomial times the Gaussian in $Q$. The weighted multiplier is
uniformly bounded, and the sum of these norms is $O(N_n^{-2})$.
This proves \eqref{heat-approx} including the possible collisions
at zero.

\smallskip\noindent
\emph{Compactness over the entire parameter interval.}
The modified initial profiles are uniformly Schwartz. All the
initial word estimates and row and column bounds persist, and
only adjacent levels are linked. Use the modified finite array
for the auxiliary paths through $X^n$ and the actual regularized
datum for $X^{n+1}$. The only nonzero initial comparison error
is at $n$, where \eqref{heat-approx} gives $O(N_n^{-2})$.
This is allowed in Proposition~\ref{prop:reduce} and contributes
only $N_n^{-2+o(1)}$ to \eqref{error-upgrade}. The proofs in
Sections~\ref{sec:tel} and \ref{sec:global} therefore give
relative compactness in $\mathcal X^\sigma_{\rm loc}$ for any
sequence of choices $s\in[s_-,s_+]$, whenever
$0\le\sigma<\beta/(1+2\beta)$. These arguments use no lower bound on the
instability. Since the heat multipliers tend strongly to the
identity on $\mathcal L^\sigma$ by dominated convergence, all
global limits have datum $f$.

\smallskip\noindent
\emph{The smaller heat time.}
At $s_-$ a first-order Taylor estimate on the last block and
its links, with the weight above, bounds the initial error from
the unperturbed finite array by $O(N_n^{-1})$ in $f_{L'}^2$.
Use the top comparison on $[0,T]$ twice with the same unperturbed
auxiliary solution, for the regularized data and for the
unperturbed finite data. Their interaction arrays differ by
$O(N_n^{-1/10})$. The latter solution is fixed by $\rot$, so
$\Lambda_j$ of Section~\ref{sec:directions} vanishes on it at
$t_j$. This vanishing holds before multiplication by the mass
phase, and the phase has modulus one. Hence for $j_0\le j\le n$,
\begin{equation}\label{heat-low}
 |\Lambda_j(\Phi_{t_j}(M_{\delta_n(s_-)} f))|
 \lesssim N_n^{-1/10}.
\end{equation}

\smallskip\noindent
\emph{The larger heat time.}
Let $s=s_+$. We check the hypotheses needed in the proof using
the unstable orbit. At level $n$ the initial profile is $Q_s$.
At levels $n,n-1$ that are present, the initial link functions
differ from \eqref{ext-init}, with $b_0$ as in \eqref{bzero},
by $O(a_j s)$ in the Hilbert-valued $\cH^{m'}$ norm.
Indeed a first-order Taylor estimate on the one-dimensional
Gaussian gives that bound in its free variable and, by
\eqref{sample}, when it is sampled in the other variable.
All other links are unchanged. Although $Q_s$ need not be in
the span of $Q,G,\vphi_4$, the proof of Lemma~\ref{lem:ext}
uses only a bounded initial $\|\cdot\|_{m',N}^{+}$ norm,
$O(a_j)$ initial link norms at both orders and agreement with
the initial samples. The uniform Schwartz estimates and the
definition of $Z_{n,s}$ give these properties. Thus the distance
at time $t$ from the original frozen links is now bounded by
$C_M a_j(\sqrt t+s)$.

The projections in Section~\ref{sec:chain} still satisfy
\eqref{project-Y}--\eqref{project-links}. Indeed the proof of
\eqref{restricted-links} uses only \eqref{small-S}, the row
and column masses, regularity and the comparison. For the
original $b_0$, formula \eqref{bzero} gives
$\|P_1 b_0\|_2\lesssim a_jN_{j-1}^{-1/2}$, or zero at $j_0$.
In the proof of Corollary~\ref{cor:vforcing} we replace
$a_j+\sqrt t$ by $a_j+\sqrt t+s$. This remains
$O_\rho(\lambda_j^{-1/10})$ since $s\lesssim_\rho\epsilon_n$
and $j\le n$. We can therefore use the original frozen
projections and the same formula for $F_j$. The preliminary
bound on the lower neighbor uses only its initial value $Q$.
This recovers \eqref{final-dyn}--\eqref{final-rem} with the
same error bounds.

At the terminal level, \eqref{heat-coeff} gives
\[
 \alpha_n=e^{\kappa S_n}\Pi(Q_s-Q)
       = e^{-i\nu S_n}c_*/|c_*| + O_\rho(e^{-\gamma S_n}),
\]
so $\alpha_n$ lies in the annulus for large $n$. The complementary
initial component is now $O_m(s)$. By \eqref{cr-semigroup} it adds
at most $C_m(1+\tau)s$ to \eqref{Eearly}, absorbed by $Cq$
since $s\lesssim_\rho\epsilon_n$. Lemma~\ref{lem:orbit} and the
descending induction thus give
\begin{equation}\label{heat-high}
 |\Lambda_j(\Phi_{t_j}(M_{\delta_n(s_+)} f))|
 \ge c a_j,\qquad j_0\le j\le n .
\end{equation}
All requirements on $j_0$ can be imposed at the outset.

Extract simultaneous globally convergent subsequences for the two
endpoints of \eqref{heat-scales}. Equations \eqref{heat-low} and
\eqref{heat-high} and the uniform bound on $\|\Lambda_j\|$ give
the claimed separation at every $t_j$. For fixed $j$ and
$0<r<c a_j$, the smooth solution depends continuously on $s$
for fixed $n$, since the heat times are positive. For every
sufficiently large $n$ an intermediate $s=s(n)$ therefore gives
modulus $r$. Compactness passes this equality to a global limit.
Distinct $r$ give different values at $t_j$, proving the last
assertion.
\end{proof}

\subsection{A summable error for the phase}\label{sec:quant}
In Theorem~\ref{thm:standard} we will specify all phases in
one infinite array. The induction for the modulus in
Proposition~\ref{prop:all-alpha} used a strict contraction in its
logarithm. The phase has no such contraction. We need the errors
in successive phases to be summable. To obtain a rate we return
to the discrete equation once the unstable component has grown
to a fixed size.

Keep the scales of Section~\ref{sec:chain} with $\rho$ fixed.
Write
\begin{equation}\label{quant-d}
 d_*=\frac{(1+2\beta)\rho}{1-\rho}<\frac1{100},\qquad
 Z=-(\kappa-i\omega)\rho+i\omega .
\end{equation}
In particular $\epsilon_j e^{\gamma S_j}\asymp_\rho
\lambda_j^{d_*}$ by \eqref{center-rec}. At a given level suppose
that \eqref{eq:A-full} and \eqref{reg-mom} hold, with
$\|A_j\|_2+\|B_j\|_2+\|C_j\|_2\lesssim a_j$ and $\|Y_j\|_2\lesssim1$.
Assume the profile $v_j=Q+w_j$ satisfies the array identity
\eqref{ext-A} up to first exit, with the continuation property
of Section~\ref{sec:ext}. Suppose \eqref{final-dyn},
\eqref{final-rem} and \eqref{obs-err} hold, now allowing any measurable
$F_j$ bounded by $C\epsilon_j$ in $\cH^m$, extended by zero past
$\lambda_j T$. Require $w_j(0)$ to lie in the unstable space
and define $\alpha_j$ by \eqref{alpha-def} with this $F_j$.
As before $H_j$ is zero beyond $\lambda_j T$.

\begin{lemma}\label{lem:quant}
Under these hypotheses, if $e^{-\gamma}\le|\alpha_j|\le e^\gamma$,
there exist constants $c_0,\sigma_0>0$ independent of $j,n$ such
that
\begin{align}
 \sup_{-S_j\le s\le c_0\log\lambda_j}
 |H_j(S_j+s)-h_{\alpha_j}(s)|&\lesssim \lambda_j^{-1/32},
 \label{window-q}\\
 \int_{-S_j}^\infty e^{Zs}\ol{H_j(S_j+s)}\dd s
 &= I(\rho)\,\frac{\ol{\alpha_j}}{|\alpha_j|}
       |\alpha_j|^{\rho-i(\omega+\nu)(1+\rho)/\gamma}
       +O_\rho(\lambda_j^{-\sigma_0}).
 \label{pass-q}
\end{align}
The constants can depend on the fixed bounds in the hypotheses.
\end{lemma}
\begin{proof}
Suppress the level index. On $[0,S-D_0]$ the proof of
Lemma~\ref{lem:orbit} applies with these hypotheses. With $x,q,\ell$
as there, the two terms following $Cq$ in \eqref{Eearly}, divided
by $x(\tau)$, cost at most
\[
 C\lambda^{-1/10+1/50}
 +C\epsilon(1+\ell)\big(S+q e^{\gamma S}\big).
\]
Also $qS+q^2e^{\gamma S}+e^{-\gamma S}\lesssim_\rho\lambda^{-1}$
since $\epsilon=\lambda^{-1-2\beta}$, $S=O(\log\lambda)$
and $\epsilon e^{\gamma S}\lesssim_\rho\lambda^{d_*}$.
The first exponent in the display is $-2/25<-1/16$.
Using \eqref{comp-early}, including the integral of $q/x$ against
its kernel, now gives
\[
 \|v(\tau)-V_\alpha(\tau-S)\|_m
    \le Cq+C\lambda^{-1/16} x(\tau),\qquad 0\le\tau\le S-D_0 .
\]
Equation \eqref{obs-err} proves \eqref{window-q} through $s=-D_0$.

For the remaining interval define
$\mathcal S_N f=(N^{-1}f(k/N))_{k\in\Z^2}$ and set
\[
 u(\tau)=e^{i\omega\tau}A(\tau/\lambda)/a,\qquad
 v_*(\tau)=\mathcal S_N V_\alpha(\tau-S),\qquad
 \mathscr R(u)=\cT(u)-|u|^2u .
\]
Both $u$ and $v_*$ are sequences. Compare them on
$-D_0\le\tau-S\le W$, where $1\le W\le\log\lambda$. By
\eqref{ext-A} the two left values are $\mathcal S_N v(S-D_0)$
and $\mathcal S_N V_\alpha(-D_0)$. Their $\ell^2$ distance is
$O(\lambda^{-1/16})$ by two applications of \eqref{sample}.
Equation \eqref{eq:A-full} gives
\[
 i u'=\epsilon\mathscr R(u)-\omega u+e,\qquad
 \|e\|_2\lesssim a/\lambda .
\]
Indeed the two products with $A$, including their diagonal
subtractions, have norm $O(a^3)$, and $BY^*C$ has norm $O(a^2)$
before division by $a\lambda$.

By \eqref{cr-harm} and conservation of the unit mass of the
orbit, $\|V_\alpha(s)\|_{m'}\le C e^{CW}$ throughout this interval.
The sequence $v_*$ satisfies the displayed discrete equation up
to an error $O(\lambda^{-1}e^{CW})$ in $\ell^2$. In fact
$\mathcal S_N\cR_N(f)=\epsilon\cT(\mathcal S_N f)$ by
\eqref{lattice-op} and $\epsilon=(\coeff\log N)^{-1}$.
Lemma~\ref{lem:quadrature} with $K=\lambda^8$ followed by
\eqref{sample} on both axes gives a cost
$C(\epsilon\log\lambda+\lambda^{-4})e^{CW}$ with a possibly
larger $C$. The pointwise term costs at most
$\epsilon\|v_*\|_2^3$, which also satisfies the stated bound.

We need a Lipschitz constant independent of $W$.
For $D=N^2$ the full-period estimate in the proof of
Proposition~\ref{prop:short} gives
\[
 \|\mathscr R(u)-\mathscr R(v_*)\|_2
 \lesssim \log(2D)
   \big(\|u\|_{f_D^2}+\|v_*\|_{f_D^2}\big)^2\|u-v_*\|_{f_D^2}.
\]
Indeed after expanding the difference, the two smaller block
indices in the full-period estimate cost at most $\log(2D)$
times polynomial factors absorbed by the $2^{2k}$ weights.
The tail of $u$ above $D$ is $O(a^{-1}N^{-4+\eta})$ in
$f_D^2$ by \eqref{reg-mom}. For $v_*$ it is
$O(N^{-4}e^{CW})$ by four moments and \eqref{sample}.
Applying \eqref{sample} twice and using the unit mass also
gives $\|v_*\|_2\le C(1+N^{-1}e^{CW})$. Since
$W\le\log\lambda$ and $\log N=\lambda^{1+2\beta}/\coeff$,
both $f_D^2$ norms are bounded and
$\|u-v_*\|_{f_D^2}\le\|u-v_*\|_2+O(N^{-3})$.
Now $\epsilon\log(2D)\lesssim1$, so integration of the difference
equation and Gronwall's inequality yield
\[
 \sup_{-D_0\le\tau-S\le W}\|u(\tau)-v_*(\tau)\|_2
 \le C e^{CW}\lambda^{-1/16},
\]
with a fixed enlarged $C$. The quadrature error when pairing
$v_*$ with $G_j$ is $O(N^{-1}e^{CW})$ as in \eqref{obs-err}.
Take $W=c_0\log\lambda$ with $0<c_0\le1$ small enough that
$C c_0<1/32$. This proves \eqref{window-q}. Since
$S+W=O(\log\lambda)<\lambda T$ for large $\lambda$, the
comparison stays within the discrete lifespan and needs no bound
on the extended profile after $s=-D_0$.

On $[-S,0]$ the weighted integral error from \eqref{window-q}
is $O_\rho(\lambda^{-1/32}e^{\gamma\rho S})$, with
$e^{\gamma\rho S}\lesssim_\rho\lambda^{d_*}$. The missing
negative tail of the orbit is $O_\rho(e^{-\gamma(1-\rho)S})$
by \eqref{shift-asymptotic}. The error on $[0,W]$ costs
$O_\rho(\lambda^{-1/32})$ and both positive tails cost
$O_\rho(e^{-\gamma\rho W})$ by mass. All are negative powers
of $\lambda$, and we may take
$\sigma_0=\tfrac12\min(1/32-d_*,\gamma\rho c_0)>0$.
Finally substitute \eqref{shift-observable} in the orbit integral.
With $d=-\gamma^{-1}\log|\alpha|$, we have
$\ol\alpha e^{\gamma d}=\ol\alpha/|\alpha|$ and
$Z+i\nu=-\gamma\rho+i(\omega+\nu)(1+\rho)$. The factor
multiplying $I(\rho)$ is therefore
\[
 e^{2i\vartheta(\alpha)} e^{Zd}
    = \frac{\ol{\alpha}}{|\alpha|} e^{(Z+i\nu)d}
    = \frac{\ol{\alpha}}{|\alpha|}
         |\alpha|^{\rho-i(\omega+\nu)(1+\rho)/\gamma}.\qedhere
\]
\end{proof}

\subsection{Two blocks at each level}\label{sec:standard}
We begin the proof of Theorem~\ref{thm:standard}. Isotropic
heat smoothing preserves the signed quarter turn of $f$. To put
a controllable perturbation in data obtained by this smoothing,
we add a second block at every level of a new Fourier series.
Its contribution will cancel the main block's unstable initial
coefficient to within a summable error. At a resolution between
these blocks the perturbation at the last retained level survives.

Choose $\beta>1/2$ with $\sigma<\beta/(1+2\beta)$. Using the
constants in \eqref{initial-extra}, take an integer $B_*>200$
large enough that
\[
 (P+2)(H_0+5)/B_*<\theta_1/2 .
\]
Choose $\rho$ as in Sections~\ref{sec:chain} and \ref{sec:global},
requiring in addition $B_*^2\rho^{1+2\beta}<1$. The nonvanishing
in \eqref{cr-transform} permits all these choices. Constants
below may depend on these parameters. Keep
\eqref{parameters}--\eqref{centers} and insert a copy $J_{j'}$
of $\Z$ between $J_j$ and $J_{j+1}$ with
\begin{equation}\label{second-level}
 N_{j'}=N_j^{B_*},\qquad R_{j'}=\lceil N_{j'}^P\rceil,\qquad
 g_{j'}(k)=N_{j'}^{-1/2}g(k/N_{j'}),\qquad G_{j'}=g_{j'}\otimes g_{j'}.
\end{equation}
In the order $j_0,j_0',(j_0+1),(j_0+1)',\ldots$ the ratio of
an earlier logarithmic width to the next is either $1/B_*$
or $B_*\rho^{1+2\beta}<1/B_*$. Write $l^+$ for the successor
of $l$. The rates $\lambda_j$ and times $S_j,t_j$ refer only
to unprimed levels.

For now let $\zeta_j$, $j\ge j_0$, be arbitrary unit complex
numbers. Choose $z_j$ by the equation
\begin{equation}\label{cancel-seed}
 \zeta_j e^{-\kappa S_j}+
     \frac{2i p_*\,\epsilon_j\ol{z_j}}{\kappa-i\omega}=0 .
\end{equation}
As $p_*\ne0$ this determines $z_j$ uniquely, and
$|z_j|\asymp_\rho\lambda_j^{-d_*}$ by \eqref{quant-d} and
\eqref{center-rec}. Use the diagonal blocks
\begin{equation}\label{initial-pairs}
 A_j(0)=a_j\mathcal S_{N_j}
       \big[Q+\un(\zeta_j e^{-\kappa S_j})\big],
 \qquad A_{j'}(0)=a_j z_j G_{j'} 
\end{equation}
and the two kinds of links
\begin{equation}\label{two-links}
 X_{J_j J_{j+1}}(0)=d_j g_j\otimes g_{j+1},\qquad
 X_{J_j J_{j'}}(0)=a_j g_j\otimes g_{j'} .
\end{equation}
The reverse links are the negatives of the transposes, as in
\eqref{start-links}, and every other entry is zero.

Mapping all labels to their physical frequencies gives an
infinite series defining $f_*$. Write $F_n^0$ for the smooth
partial sum ending at $J_n$. Thus we keep both blocks of
every earlier level, retain the perturbation at $n$, and omit
$J_{n'}$. In each sum include a link exactly when both endpoints
are present. Apply the upper bound of Remark~\ref{rem:regularity}
at the two widths separately. Since $\log N_{j'}=B_*\log N_j$,
the contribution of a level, including its links to earlier
indices, has $\mathcal L^\sigma$ norm $O(a_j(\log N_j)^\sigma)$.
Hence for every choice of the phase sequence $F_n^0\to f_*$
in that space, with a tail bound independent of the choice.
Increasing $j_0$ makes the norm arbitrarily small.
On the main squares of Remark~\ref{rem:regularity} the main
perturbation costs $o(a_j)$, and no index after $j$ in the new
order can contribute. The earlier indices have the same
one-moment tail bound with the immediately preceding width.
This proves $f_*\ne0$.

\subsection{Comparisons in the enlarged order}
For the partial sum ending at $n$ the successor $n^+$ denotes
the step at which all labels have become ordinary. Thus
$X^{n^+}$ is the actual interaction solution, and there is
no primed block at $n$.
For $l$ in this finite order write $S^{>l}$ for the union of
all copies strictly after $l$ through $n$, and $A_l,B_l,C_l,Y_l$
for the blocks of $X^l$ in \eqref{eq:A}. At a primed index we
will use only the discrete estimates. We verify how the change
of order affects them.

Use $a_j$ as the size bound at both $j$ and $j'$. At either
index the initial row and column norms are $O(a_j)$ by
\eqref{initial-pairs}--\eqref{two-links}, and these bounds are
conserved at the respective steps. Summing over the later groups
bounds the prescribed submatrix by $O(a_j)$. Summing over all
blocks makes the initial free mass small. In the word estimate
\eqref{initial-words} use the immediately preceding width, since
it bounds the physical scale of every older coordinate and the
profiles at both types of index are uniformly Schwartz. The
ratio bound $1/B_*$ gives the strengthened initial exponent of
\eqref{initial-extra}. Thus the descending construction of
Section~\ref{sec:chain} and Proposition~\ref{prop:reduce} give
\begin{equation}\label{double-comparison}
 \sup_{[0,T]}\|X^{l^+}-\mathcal I_{N_l} X^l\|_2\le N_l^{-1/10}
\end{equation}
and the corresponding short-interval norm estimate. At either
index \eqref{current-short} costs $C a_j$, since its proof
requires only the row and column bounds and the short-interval
estimates. Consequently \eqref{diff-mass}, \eqref{diff-four} and
\eqref{diff-one} hold between successive steps with their
respective widths. The sums converge because the logarithmic
widths of the two blocks differ by a fixed factor. The ordinary
wave at the starting level is still zero. Telescoping therefore
gives \eqref{one-axis} at all main levels.

We also obtain the compactness conclusion of
Proposition~\ref{prop:global}. Indeed the summable differences
and the bound for the lowest remaining ordinary wave give
\eqref{global-spacetime} on each interval already constructed.
In \eqref{linear-small} the remainder outside the low ordinary
part is still estimated by the current row and column groups
and the four-moment tail. For $l=j,j'$ the term $a_j$ in
$\delta_I$ tends to zero, so its sum is $o(\log N_l)$.
This proves \eqref{global-loss} and gives exactly the word and
comparison recursions \eqref{word-upgrade}--\eqref{error-upgrade}.
The free mass estimate at each restart uses the sum of the
later group bounds, still $O(a_j)$. None of these steps requires
the two endpoints of a link to be consecutive. It follows that
$\Phi_t(F_n^0)$ is relatively compact in the topology of
Theorem~\ref{thm:standard}, uniformly in all phase choices.

For the main profiles we also need the small restricted link
estimates. If $l$ is unprimed, the two blocks between $S^{>l}$
and the ordinary indices start at zero. Indeed no link in
\eqref{two-links} joins a strictly earlier index to a strictly
later one across a main index. Thus \eqref{small-S} holds at
each main level. We do not use this initial condition at a
primed level.

At $j>j_0$ let $P_0$ select $S^{>j}$ and the nonzero ordinary
multiples of either $R_{j-1}$ or $R_{(j-1)'}$. At $j=j_0$ take
only $S^{>j}$. Put $P_1=\id-P_0$. For the $S^{>j}$ part of
\eqref{project-Y} use the prescribed bound and \eqref{small-S}.
For the ordinary part take $l=j-1$. Two applications of
\eqref{double-comparison}, using $\|\mathcal I_{N_{l'}}\|\le2$,
give
\[
 \|X^j-\mathcal I_{N_{l'}}\mathcal I_{N_l}X^l\|_2
        \lesssim N_l^{-1/10}.
\]
In $X^l$ the rows or columns from $J_l$ have norm $O(a_l)$.
Those from $J_{l'}$ have the same bound by splitting into the
prescribed submatrix, the $J_l$ rows or columns and the old
entries controlled by \eqref{small-S}. Other ordinary inputs
reaching the selected nonzero multiples have size at least $R_l$
in that coordinate, with negligible norm by \eqref{reg-mom}.
This proves \eqref{project-Y} since $a_l=\rho^{-\beta}a_j$.

In a $J_j$ row or column the only entries that can remain in
$P_1$ come from old labels or from zeros of $J_l,J_{l'}$.
At level $l$ the old links cost $O(a_l^2t)$ by \eqref{small-S}.
The zero label of $J_l$ costs $O(N_l^{-1/2+\eta})$ by
\eqref{reg-diff}. The zero label of $J_{l'}$ against $J_j$
is in the prescribed submatrix of $X^l$, so for that entry we
apply \eqref{reg-diff} at $l'$ itself. Together with the
two comparison errors this gives \eqref{restricted-links}.
For $j=j_0$ the ordinary and mixed ordinary parts vanish at
the first step. The link vector at a main level is now
\begin{equation}\label{new-b}
 b_0=-\ind_{j>j_0}d_{j-1}\widetilde g_{j-1}
       +\ind_{j<n}\big(d_j g_{j+1}+a_j g_{j'}\big).
\end{equation}
It has norm $O(a_j)$, and only the zero label of its first
term can belong to $P_1$, giving $\|P_1 b_0\|_2\lesssim a_j^2$.
This completes \eqref{project-links}. We have therefore verified
the hypotheses of Corollary~\ref{cor:vforcing} at all main levels.

\subsection{Cancellation at a completed level}
For $j<n$ measure the additional block in the time variable of
the main level by
\[
 H_{j'}^{\rm add}(\tau)=
     a_j^{-1}\la A_{j'}(\tau/\lambda_j),G_{j'}\ra
              \quad(0\le\tau\le\lambda_j T),
\]
and set it to zero thereafter. It is uniformly bounded by the
row mass. We show
\begin{equation}\label{added-freeze}
 H_{j'}^{\rm add}(\tau)=z_j+O_\rho(\lambda_j^{-2d_*})
 \qquad (0\le\tau\le C_1\log\lambda_j).
\end{equation}
Write $M=N_{j'}$, $a=a_j$, $\lambda=\lambda_j$.
Equation \eqref{eq:A-full} and the full-period estimate used in
Lemma~\ref{lem:quant} give in physical time
\[
 \|\dot A_{j'}\|_2\lesssim
     (\log M)\big(\|A_{j'}\|_2+M^{-4+\eta}\big)^3+a^2.
\]
Here the part above $M^2$ in $f_{M^2}^2$ costs
$O(M^{-4+\eta})$ by \eqref{reg-mom} at $j'$. For the matrix
products use the $O(a)$ row and column bounds and bounded full
mass. As long as $\|A_{j'}\|_2\le C a\lambda^{-d_*}$, integration
over the stated window gives
\[
 a^{-1}\|A_{j'}(t)-A_{j'}(0)\|_2
 \lesssim_{\rho,B_*,C}
   \big(\lambda^{-3d_*}+a/\lambda\big)\log\lambda
       = O_\rho(\lambda^{-2d_*}),
\]
since $a^2\log M=B_*\lambda/\coeff$. Take $C$ larger than
twice the initial constant. As $d_*>0$, the bound just obtained
improves the temporary one for large $j_0$. Continuity and
$\|G_{j'}\|_2^2=1+O(M^{-1})$ now give \eqref{added-freeze}.

The blocks between $J_{j'}$ and $J_{j+1}$ in $Y_j$ are prescribed
from $j'$ and start at zero. At $j'$ both indices are atoms but
only one belongs to $J_{j'}$, so \eqref{axial} applies without
the pure resonance correction. For example the restriction of
$XX^*X$ to these rows and columns has norm at most
$\|X_{J_{j'},\cdot}\|_2\|X\|_2^2=O(a_j)$. Each diagonal and
entrywise term has the same bound since its multiplier has size
at most $C\|X\|_2^2$. For the reverse block use the column bound.
Thus both norms are $O(a_j t)$.

The lower main coefficient now has to be extracted over two
steps. After \eqref{extract-one} at level $l$ the insertion at
$l'$ costs its comparison error, the test tail beyond $R_{l'}$
and the zero label contribution, as in \eqref{extract-all}.
The second-moment tail and the zero label estimates are summable
in the new order. Summing through all subsequent steps gives
\begin{equation}\label{extract-paired}
 \left|\la X^{n^+}(t),\widetilde G_j\ra
             -\la A_j(t),G_j\ra\right|\lesssim N_j^{-1/10}.
\end{equation}
The preliminary estimate on the lower level in
Section~\ref{sec:chain} still yields
$|H_{j-1}(\rho\tau)|\lesssim\lambda_j^{-1/2}$ when $j>j_0$.
Indeed the initial deviation is $O(e^{-\gamma S_{j-1}})$,
smaller than $\lambda_{j-1}^{-9/10}$, and \eqref{new-b} and
the mass of $Y_{j-1}$ give the same crude bound on the total
forcing in the unit ball about $Q$.

Insert \eqref{new-b} in \eqref{ext-force}. The cross terms in
the pairing with $Y_j$ involving an old index cost $O(a_j^4t)$
by \eqref{small-S}. Those between the two higher groups just
estimated cost $O(a_j^3t)$. The latter give $O(\epsilon_j t)$
after division by $a_j\lambda_j$, within \eqref{final-rem}
since $t\le C_1\log\lambda_j/\lambda_j$. The diagonal blocks
of the two higher groups are exactly $A_{j+1}$ and $A_{j'}$
by prescription. We recover \eqref{final-dyn}--\eqref{final-rem}
with input
\begin{equation}\label{two-inputs}
 F_j(\tau)=\ind_{j<n}
  \left(i\mu_j e^{i\omega(1+\rho^{-1})\tau}
                  \ol{H_{j+1}(\tau/\rho)}
       +2i\epsilon_j e^{i\omega\tau}\ol{H_{j'}^{\rm add}(\tau)}
  \right)G .
\end{equation}
The change in the two frozen projections is only through the
common coefficient $\|b_0\|_2^2$. Their sum still commutes with
the signed quarter turn. In particular the hypotheses of
Lemma~\ref{lem:quant} hold whenever $\alpha_j$ is in the
annulus, with the full discrete equation including the additional
links.

Define $\alpha_j$ by \eqref{alpha-def} using \eqref{two-inputs}.
At $n$ it equals $\zeta_n$, since the last main block has no
additional block. At every $j<n$ the initial contribution and
the second term of \eqref{two-inputs} together satisfy
\begin{align}
 &e^{\kappa S_j}\left(\zeta_j e^{-\kappa S_j}
  +2i p_*\epsilon_j\int_0^\infty e^{-(\kappa-i\omega)r}
                \ol{H_{j'}^{\rm add}(r)}\dd r\right)
 =O_\rho(\lambda_j^{-d_*}) .\label{cancellation}
\end{align}
In fact replacing $H_{j'}^{\rm add}$ by $z_j$ makes the left
side zero by \eqref{cancel-seed}, since the integral of
$e^{-(\kappa-i\omega)r}$ is $(\kappa-i\omega)^{-1}$.
By \eqref{added-freeze} the error in the integral through
$C_1\log\lambda_j$ is $O_\rho(\lambda_j^{-2d_*})$, and both
tails are $O_\rho(\lambda_j^{-\gamma C_1})$ by boundedness.
Multiplication by $\epsilon_j e^{\gamma S_j}
=O_\rho(\lambda_j^{d_*})$ gives \eqref{cancellation}.

\subsection{Specifying all phases in one infinite series}
Set
\[
 b_j=i\mu_j\rho p_* I(\rho)\exp(\kappa S_j+Z S_{j+1}),\qquad
 \Gamma=\frac{(\omega+\nu)(1+\rho)}{\gamma}.
\]
By \eqref{center-rec}, $|b_j|=1$. Suppose $\alpha_{j+1}$ is
in the annulus. In the first term of \eqref{two-inputs} change
variables as in \eqref{pass}, $s=r/\rho-S_{j+1}$, retaining
the complex phase. The coefficient of the integral before taking
out $I(\rho)$ is $b_j/I(\rho)$, of modulus $1/|I(\rho)|$.
Equations \eqref{pass-q} and \eqref{cancellation} give, with
$\delta_*=\min(d_*,\sigma_0)>0$,
\begin{equation}\label{phase-law}
 \alpha_j=b_j\frac{\ol{\alpha_{j+1}}}{|\alpha_{j+1}|}
       |\alpha_{j+1}|^{\rho-i\Gamma}
           +O_\rho(\lambda_j^{-\delta_*}) .
\end{equation}
The same strict inclusion as in Proposition~\ref{prop:all-alpha}
preserves the annulus for the entire descent. On this annulus
$z\mapsto\log|z|$ is Lipschitz. By \eqref{phase-law},
\[
 |\log|\alpha_j||\le \rho|\log|\alpha_{j+1}||
                         +C_\rho\lambda_j^{-\delta_*}.
\]
The terminal logarithm vanishes. Iterating the bound and summing
$\sum_{l=j}^{n-1}\rho^{l-j}\lambda_l^{-\delta_*}$ gives
$|\log|\alpha_j||\lesssim_\rho\lambda_j^{-\delta_*}$ uniformly
in $n$.

Set $\eta_{j_0}=1$, $\eta_{j+1}=b_j\ol{\eta_j}$ and write
$\zeta_n=\eta_n\xi_n^{(-1)^n}$ with $|\xi_n|=1$ at every index.
The phase contributed by $|\alpha_{j+1}|^{-i\Gamma}$ differs
from one by $O_\rho(\lambda_{j+1}^{-\delta_*})$ by the logarithm
bound. The remaining circle map $v\mapsto b_j\ol v$ is an
isometry, taking $\eta_{j+1}\xi_n^{(-1)^{j+1}}$ to
$\eta_j\xi_n^{(-1)^j}$. Thus the errors in the normalized
directions add. Including the modulus error gives
\begin{equation}\label{phase-predicted}
 \left|\alpha_j-\eta_j \xi_n^{(-1)^j}\right|
       \lesssim_\rho\sum_{l=j}^n\lambda_l^{-\delta_*}
       \lesssim_\rho\lambda_j^{-\delta_*} .
\end{equation}
This holds independently of all previous choices of phases.

Choose $D_1$ as in Section~\ref{sec:finish}, increasing it if
needed. At $t_j=(S_j-D_1)/\lambda_j$ set
\begin{equation}\label{new-scalar}
 P_{j,n}=
 \frac{e^{2it_j\|F_n^0\|_2^2+i\omega(S_j-D_1)}
       \Lambda_j(\Phi_{t_j}(F_n^0))}
      {a_j\eta_j h(-D_1)} .
\end{equation}
The denominator is nonzero. The two exponentials undo the mass
phase and the rotation of the main block. By
\eqref{extract-paired} and \eqref{window-q}, the numerator divided
by $a_j$ differs from $h_{\alpha_j}(-D_1)$ by
$O(N_j^{-1/10}/a_j+\lambda_j^{-1/32})$.
The function $\alpha\mapsto h_\alpha(-D_1)$ is Lipschitz on
the annulus by \eqref{shift-observable} and smoothness of $h$.
On the unit circle it is $\alpha h(-D_1)$. Hence
\eqref{phase-predicted} gives
\begin{equation}\label{new-direction}
 |P_{j,n}-\xi_n^{(-1)^j}|\le C_\rho\lambda_j^{-\delta_*}
 \qquad(n\ge j\ge j_0).
\end{equation}
Take $j_0$ so large that the right side is at most $1/4$.

We now choose the entire sequence $\xi_n$ recursively. Fix a
countable dense set of directions on the unit circle containing
$1,-1$. At even indices visit every direction in this set
infinitely often. At odd indices arrange that every pair of a
level $j\ge j_0$ and a direction in the set occurs infinitely
often, always at an index $n\ge j$. For example, enumerate the
pairs and in round $r$ assign the first $r$ pairs to successive
available odd indices, filling intervening indices arbitrarily
when they are too small for the current pair.

At step $n$ all earlier choices are fixed and $F_n^0$ involves
no future choices. For a prescribed pair at an odd step,
$P_{j,n}$ depends continuously on $\xi_n$ by continuous dependence
of the smooth flow. The straight segment joining $P_{j,n}$ to
$\xi_n^{(-1)^j}$ avoids zero by \eqref{new-direction}. It gives,
after normalization, a homotopy of circle maps, so
$P_{j,n}/|P_{j,n}|$ has degree $(-1)^j$. A circle map omitting
one point factors through a contractible arc and has degree zero.
Thus we may choose $\xi_n$ to realize the prescribed direction.
The resulting $\zeta_n$ determines $z_n$ by \eqref{cancel-seed}
for all later partial sums.

Along even indices with $\xi_n\to\xi$, take a further subsequence
converging on every compact time interval. In the limit of
\eqref{new-scalar} the mass is $\|f_*\|_2^2$ and the denominator
is common to all choices. For $\xi=1,-1$ the two normalized
values are at least $2-2/4$ apart by \eqref{new-direction}.
Undoing the normalization and using the uniform norm bound for
$\Lambda_j$ gives $L^2$ separation by at least $c a_j$ at every
$t_j$. For distinct $\xi,\xi'$ we have
$|\xi^{(-1)^j}-(\xi')^{(-1)^j}|=|\xi-\xi'|$, whereas the bound in
\eqref{new-direction} tends to zero with $j$. The two limits
therefore differ at every sufficiently late index $j$.
At a single fixed $j$ choose odd indices whose prescribed
directions tend to any chosen point on the circle. The normalized
scalar has modulus at least $3/4$, and compactness gives a limit
with the chosen direction at $t_j$. This yields continuum many
distinct values there.

\subsection{Passing from partial sums to the prescribed filters}
Set $L_n=2^{\lceil (P+10)\log_2 N_n\rceil}$. These dyadic
numbers are strictly increasing, and
$N_n^{P+10}\le L_n<2N_n^{P+10}$.
Write $N=N_n$ and $L'=N^{P+4}$. For each fixed multiplier
satisfying \eqref{filters} we claim
\begin{equation}\label{standard-data}
 \|\wh{M_{L_n} f_*}-\wh{F_n^0}\|_{f_{L'}^2}
       \lesssim_{m_0} N^{-2}.
\end{equation}
As in \eqref{heat-approx} it suffices to estimate the $\ell^2$
norm with weight $(1+|k|/L')^4$. For a retained block the
multiplier differs from one by at most $C|k|/L_n$.
Its physical scales are at most $R_n N_n\le2N^{P+1}$, so
up to five Schwartz moments in the scaled variables give the
factor
\[
 C_{m_0}\frac{R_nN_n}{L_n}\left(1+\frac{R_nN_n}{L'}\right)^4
 \lesssim_{m_0} N^{-9}.
\]
The block sizes are summable.

In an omitted block a nonzero label above $n$ gives
$|k|\ge R_{n'}\ge N^{PB_*}$. With $A=8$ in \eqref{filters},
the weighted multiplier there is bounded by
\[
 C_{m_0}(L_n/L')^4(L_n/R_{n'})^4=O_{m_0}(N^{-10}).
\]
Elsewhere it is bounded by $C_{m_0}(L_n/L')^4=O_{m_0}(N^{24})$,
and all labels above $n$ must be zero. In particular the zero
label in the largest index $l$ of the omitted block saves
$N_l^{-1/2}$ by Gaussian sampling, with $N_l\ge N^{B_*}$.
Summation costs $O_{m_0}(N^{24-B_*/2})$. These bounds apply
before summing the images of individual blocks, so they include
all coincident frequencies. This proves \eqref{standard-data}.
Pointwise convergence of the symbols to one and their uniform
boundedness also give $M_{L_n}f_*\to f_*$ in $\mathcal L^\sigma$
by dominated convergence.

Fix a positive integer $q$. On $[-qT,qT]$ and for all large $n$
use the same auxiliary paths through $X^n$ as for $F_n^0$.
In the last comparison take $M_{L_n}f_*$ as the initial value
for the actual flow. The discrepancy \eqref{standard-data}
is admissible in Proposition~\ref{prop:reduce}. In the proof
of \eqref{error-upgrade} the initial error contributes at most
$O_{m_0}(N^{-2+o(1)})$. Indeed \eqref{linear-small} uses
only $X^n$ for the reference path, and the terms of degree at
least two in the difference use the preceding bound $N^{-1/10}$
as in Section~\ref{sec:global}. The same restarts therefore work
through the $q$ segments in each time direction.

Comparing the two actual solutions to that one reference gives
a difference of $O(N^{-1/10})$ in $F_{L'}^2$ on each of
$O_q(\log N)$ short intervals. The argument of
\eqref{diff-mass}--\eqref{diff-four} gives, before restoration
of the mass phases, the bound
\[
 C_{q,m_0} N^{-1/10}
           \big((\log N)^\sigma+(\log N)^{1/4}\big)
\]
in the sum of the two norms on $[-qT,qT]$. The phases differ by
$O_{q,m_0}(N^{-2})$ by \eqref{standard-data}, and the waves
for $F_n^0$ are uniformly bounded there by the compactness already
proved. Consequently
\[
 \Phi_t(M_{L_n}f_*)-\Phi_t(F_n^0)\ \longrightarrow\ 0
 \quad\text{in }C_{\rm loc}(\R,\mathcal L^\sigma)
                  \cap L^4_{\rm loc}(\R\times\T^2).
\]
For each filter this holds along the full sequence. Thus each
subsequence chosen for $F_n^0$ works for every filter with the
very same limit. The constants of the filters need no common
upper bound. Section~\ref{sec:limits} identifies all the limits
as mass-conserving distributional solutions with data $f_*$.

\subsection{Dependence of the choices}
To finish the proof of Theorem~\ref{thm:standard}, we collect
the choices that must be made before the sequence of phases
is specified. Fix $\beta$ for the desired $\sigma$, the exponents
\eqref{technical-parameters}, and the small constants in
Lemma~\ref{lem:reg}, Proposition~\ref{prop:reduce} and the
restart argument. Then fix $B_*$. The preliminary estimate on
the preceding main level uses a Lipschitz constant for the
limiting equation on the unit ball about $Q$, independent of
$B_*$ and $\rho$. Thus we may impose all smallness conditions
on $\rho$ before using the size of $I(\rho)$, requiring only
$I(\rho)\ne0$.

With this $\rho$ the constants for the links, orbit comparison
and phase recursion are fixed. In particular $\delta_*>0$
is fixed, and the geometric factor in \eqref{phase-predicted}
is bounded by $(1-\rho^{\delta_*})^{-1}$ independently of $n$.
Choose $D_1$ and then $j_0$ sufficiently large for these estimates
and the required norm of the datum. The recursive phase choices
now determine a single infinite series. In the global estimates
only the lowest auxiliary index retained can depend on the
compact time interval. Raising that index leaves every term
of the initial datum and every smooth solution unchanged. Finally,
the filter constants enter only in errors tending to zero in
\eqref{standard-data} and the last comparison. This completes
the proof.

\appendix
\section{The short-time estimate for a finite frequency set}\label{sec:linear}

We give a proof of the estimate of Herr and Kwak
\cite[Theorem~1.2]{HK1} used in \eqref{hk-local}. We use
their decomposition by incidences on lines. Orthogonality
in time at a fixed frequency difference reduces the proof to
a weighted count of rectangles. The weight reflects the spacing
of the temporal frequencies.

Let $F(t,x)=\sum_k c_k e^{ik\cdot x-it|k|^2}$, where
$k\in\Z^2$ and the support has cardinality $n\ge1$. In this
appendix set $m=1+\lfloor\log_2 n\rfloor$. We prove
\begin{equation}\label{app:time}
 \|F\|_{L^4(I\times\T^2)}\lesssim\|c\|_{\ell^2},
 \qquad |I|\le m^{-1}.
\end{equation}
A bounded subdivision allows any fixed multiple of this length.

\subsection{Orthogonality at a fixed difference}
Apply Parseval in $x$ to $|F|^2$. The zero coefficient contributes
$|I|\|c\|_{\ell^2}^4$ to the fourth power. For $d\ne0$, write
$g_d=\gcd(|d_1|,|d_2|)$ and $v=d/g_d$. Up to a common factor of
modulus one the coefficient at $d$ is
\[
 \sum_{s\in\Z}e^{-2ig_dst}\sum_{k\cdot v=s}c_k\ol{c_{k-d}} .
\]
Cover $I$ starting at its left endpoint by consecutive full periods
of length $\pi/g_d$. Their total length is at most $|I|+\pi/g_d$.
Orthogonality over those periods reduces \eqref{app:time} to
bounding
\begin{equation}\label{app:rect}
 \sum_{d\ne0}\left(m^{-1}+\frac1{g_d}\right)
 \sum_s\left(\sum_{k\cdot v=s}|c_k|\,|c_{k-d}|\right)^2
 \lesssim\|c\|_{\ell^2}^4 .
\end{equation}
The diagonal terms in the square cost at most $2\|c\|_{\ell^2}^4$
after summation in $k,d$. In an off-diagonal term we have $k\ne l$
and $(k-l)\cdot d=0$. Thus $k,l,l-d,k-d$ are the four distinct
vertices of a rectangle in cyclic order. Number them $1,2,3,4$,
respectively.

\subsection{Discarding intersections of long lines}
We use the fact that the number $L$ of lines each containing at
least $K\ge2$ of $n_0$ points in the plane satisfies
\[
 L\lesssim n_0^2/K^3+n_0/K.
\]
To see it, join consecutive points on each line. The simple graph
so obtained has $E\ge L(K-1)$ edges. The number $X$ of pairs of
edges intersecting away from their endpoints is at most $L^2/2$,
since distinct lines intersect at most once and no edge has a
point of the set in its interior. Deleting at most one edge per
crossing pair gives $E-X\le3n_0$ by the planar graph bound.
Retain each vertex independently with probability $p$ and keep
the induced edges. Each crossing uses four distinct endpoints,
so expectation gives $p^2E-p^4X\le3pn_0$. For $E\ge6n_0$ take
$p=6n_0/E$ to get $E^3\lesssim n_0^2 X$, hence the first bound
for $L$. When $E<6n_0$ the edge lower bound gives the second.

Order the nonzero coefficients by decreasing modulus and group
ranks $2^j$ through $2^{j+1}-1$, allowing a shorter last group.
Write $u_j$ for $2^{j/2}$ times the largest modulus in group $j$.
Since every coefficient in the preceding group has at least this
modulus before multiplication by $2^{j/2}$,
$\sum_j u_j^2\le3\|c\|_{\ell^2}^2$. In each group remove points on
two distinct lines each containing at least $A2^{j/2}$ points
of that group, for a large fixed $A$. There are at most
$C A^{-1}2^{j/2}$ such lines and hence at most
$C A^{-2}2^j$ removed points. The removed coefficients together
have norm at most $C A^{-1}\|c\|_{\ell^2}\le\|c\|_{\ell^2}/2$.

It suffices to prove \eqref{app:rect} for the remaining sets $S_j$
with the original upper bounds $u_j 2^{-j/2}$, and right side
$C\|u\|_{\ell^2}^4$. Indeed we can reorder the removed coefficients
and repeat, keeping $m$ fixed at its original value. At each
iteration the number of groups is at most $m$, and the $L^4$
triangle inequality in \eqref{app:time} sums a geometric series
in the norms. Each point in $S_j$ now lies on at most one line
containing $A2^{j/2}$ or more points of $S_j$.

\subsection{Counting from an edge or a corner}
For an endpoint in $S_j$ of a segment with displacement $d$,
take the two lines through it parallel and perpendicular to $d$.
Let $r$ be the larger number of points of $S_j$ on these lines.
We distinguish the three cases
\[
 r\ge A2^{j/2},\qquad 2\le r<A2^{j/2},\qquad r=1,
\]
called long, intermediate and single, respectively. Split the
inner sum of \eqref{app:rect} by the two classes of its endpoints
before squaring. Cauchy--Schwarz costs at most nine, and in each
resulting square vertices $1,2$ have the same class, as do $3,4$.

If a long vertex occurs, each diagonal has a long endpoint. Given
the diagonal, choose that endpoint in at most two ways. Its unique
long line and the perpendicular through it determine the two
remaining vertices by orthogonal projection of the opposite
endpoint, up to order. Thus each ordered diagonal occurs a bounded
number of times. Apply Cauchy--Schwarz to the products of the
coefficients on the two diagonals and use $1/g_d\le1$. Their
total cost is $O(\|c\|_{\ell^2}^4)$ for the retained array.

In the other cases fix the four group indices $j_i$ and put
$J=\sum_i j_i$, $a_i=\lfloor\log_2 r_i\rfloor$. For a specified
edge, a third vertex $i$ adjacent to that edge has at most
$2^{a_i+1}$ choices. Indeed its line is known, and any admissible
choice bounds the number of points of $S_{j_i}$ on that line.
The last vertex is determined. For an intermediate vertex $i$
one can instead start from the vertex and its two lines. One
line contains between $2^{a_i}$ and $2^{a_i+1}$ points of its
group. The incidence bound times $2^{a_i+1}$, and
$2^{a_i}\le A2^{j_i/2}$, bound the number of these corners by
$C_A2^{2j_i-2a_i}$. Given the corner we may choose any two of the
other three vertices, say $k,l$, at cost at most $C2^{a_k+a_l}$.
At least one is adjacent to $i$. Choose it first on a known line,
after which the line of the second is also known. There are only
two assignments of the axes to the two neighbors.

\subsection{A side with two single endpoints}
Write $x=j_1-j_3$ and $y=j_2-j_4$. If all four vertices are
single, the four edge bounds have exponents $j_i+j_{i+1}$ in
cyclic order. Their minimum is $J/2-(|x|+|y|)/2$.

If exactly two vertices are intermediate, the splitting before
squaring puts them on the same side. We may call them $1,2$,
since we use $1/g_d\le1$ in this case. The edges $12,14,23$ give the
three exponents $j_1+j_2,j_1+j_4,j_2+j_3$ without specifying
$a_1,a_2$. For fixed $a_1,a_2$ there are two further estimates.
Start at corner $1$ or $2$ and choose the two single vertices.
The geometric mean of these bounds has exponent
$j_1+j_2-a_1-a_2$. Starting from edge $34$, choose either of the
other vertices. The geometric mean now has exponent
$j_3+j_4+(a_1+a_2)/2$. Combining the last two estimates with
weights $3/8,5/8$ gives the exponent
\[
 J/2-(x+y)/8-(a_1+a_2)/16 .
\]
Sum this bound in $a_1,a_2$ before taking the minimum with the
three unrestricted edge bounds. The latter have deviations from
$J/2$ equal to $(x+y)/2,(x-y)/2,(y-x)/2$. Since
$\max(|x+y|,|x-y|)=|x|+|y|$, the resulting count is at most
$C_A2^{J/2-(|x|+|y|)/8}$. In both cases multiply by
$2^{-J/2}\prod_i u_{j_i}$ and sum along the two diagonals. For
any $c_0>0$,
\[
 \sum_{j,k}2^{-c_0|j-k|}u_j u_k
 \le \Big(\sum_{l\in\Z}2^{-c_0|l|}\Big)\|u\|_{\ell^2}^2,
\]
which gives the required bound.

\subsection{Four intermediate vertices}
Let $A_0=\sum_i a_i$ and put
$D_a=\max_i a_i-\min_i a_i$, $D_j=\max_i j_i-\min_i j_i$. Start at corner $i$ and choose two
other vertices, omitting $l\ne i$. The twelve counting exponents
are
\[
 E_{il}=2j_i-3a_i+A_0-a_l\qquad(i\ne l).
\]
Their sum is $6J-9A_0+12A_0-3A_0=6J$, so their average
is $J/2$. Let $R$ be their range. Holding $i$ outside
two indices attaining the extremes of $a$ and varying $l$ gives
$D_a\le R$. Holding $l$ outside two extremal indices of $j$ gives
$2D_j\le R+3D_a\le4R$. Since the largest exponent is $R$ above
the least, the average is at least $R/12$ above the least. Thus
\[
 \min_{i\ne l}E_{il}\le J/2-R/12\le J/2-(D_a+D_j)/36 .
\]

For the sum weighted by $1/g_d$ we can improve $E_{13}$. Once
corner $1$ and vertex $2$ are fixed, vertex $4$ has at most
$2^{a_4+1}$ choices along a line. Each displacement $d$ is a
nonzero integer multiple of the primitive direction of this line,
and $g_d$ is the absolute value of the multiple. Each value occurs
at most twice, so the weighted cost is
$O(1+a_4)\lesssim 2^{a_4/2}$. Replacing $E_{13}$ by $E_{13}-a_4/2$
makes the average $J/2-a_4/24$. Averaging this new bound with the
previous minimum bound gives the weighted exponent
\[
 J/2-(D_a+D_j)/72-a_4/48 .
\]
For fixed $a_4$, either decay factor in $D_a$ sums uniformly over
the other three indices, since there are at most $(2D_a+1)^3$
choices at that range. Without $1/g_d$ there are $O_A(m)$
possible $a_4$, canceled by $m^{-1}$ in \eqref{app:rect}. With
$1/g_d$ the factor $2^{-a_4/48}$ is summable. Finally
$2D_j\ge|j_1-j_3|+|j_2-j_4|$, so after multiplication by
$2^{-J/2}\prod_i u_{j_i}$ the diagonal sums converge as before.
This proves \eqref{app:rect} for the retained sets. By the
orthogonality argument each retained part therefore satisfies
\eqref{app:time} with the norm before removal on the right.
The geometric sum over the successive parts proves \eqref{app:time}
for the original coefficients.

\section*{Acknowledgments and use of generative artificial intelligence.}
The author acknowledges the use of Codex (6.3 Astra) during the research process to explore mathematical ideas, discuss possible proof strategies, and assist with the drafting and editing of the manuscript. The author would like to thank Kwan Woo for his encouragement in starting this research.

\end{document}